\documentclass[11pt,reqno]{amsart}

\ifdefined\XeTeXrevision\else\ifdefined\luatexversion\else\usepackage[utf8]{inputenc}\fi\fi
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{array}
\usepackage{xurl}
\usepackage[unicode,hidelinks,pdfauthor={Changlong Du},pdfcreator={}]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\M}{\mathcal{M}}
\newcommand{\E}{\mathbb{E}}

\title[Twin primes and Goldbach's conjecture over $\mathbb{F}_q{[T]}$ in characteristic two]{Uniform twin primes and Goldbach's conjecture over $\mathbb{F}_q[T]$ in characteristic two}

\author[Changlong Du]{Changlong Du}
\address{Independent Researcher \textup{(ORCID: \texttt{0000-0002-2506-2270})}}
\email{duchanglong666@gmail.com}


\begin{document}
\hypersetup{pdftitle={Uniform twin primes and Goldbach's conjecture over F_q[T] in characteristic two}}
\ifdefined\XeTeXrevision\fi
\raggedbottom

\begin{abstract}
We prove both the Hardy--Littlewood twin-prime asymptotic and the strong binary Goldbach asymptotic over $\mathbb{F}_q[T]$ for every fixed even prime power $q = 2^a \ge 2$.
For twin primes, the asymptotic holds uniformly over all admissible nonzero shifts $h$ of degree less than $n$; for strong binary Goldbach, it counts representations $H = P + Q$ with monic irreducibles $P \in \mathcal{P}_n$ and $Q \in \mathcal{P}_{n-1}$, uniformly over all admissible monic $H \in \mathcal{M}_n$.
The proof splits into two parts.
First, for every fixed prime power $q \ge 2$ of arbitrary parity, a Gevrey-$G^2$ smooth half-edge collar and a stratified $L^2$ estimate reduce both problems to compact signed boxes below degree $(\frac{1}{2} - \delta)n$, using only Weil's Riemann hypothesis for curves and one-dimensional Kloosterman bounds.
Second, in characteristic two, Frobenius-kernel fibres of dimension near $n/2$ match this boundary and bound the compact box via long-axis cancellation, an odd- and even-degree low-diagonal argument, and a four-way Brun sieve.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

Let $\Fq$ be a finite field of order $q = p^a \ge 2$.
We denote by $\M_n$ the set of monic polynomials of degree $n$ in $\Fq[T]$, and by $\mathcal P_n \subset \M_n$ the subset of monic irreducibles.
For a nonzero polynomial $h \in \Fq[T]$ of degree less than $n$, we consider the twin-prime count
\[
N_n(q; h) \;:=\; \#\bigl\{P \in \mathcal P_n : P + h \in \mathcal P_n\bigr\}.
\]
The function-field analogue of the Hardy--Littlewood twin-prime conjecture predicts that as $n \to \infty$,
\[
N_n(q; h) \;\sim\; \mathfrak S_q(h)\,\frac{q^n}{n^2}.
\]
Here the singular series is the convergent Euler product
\begin{equation}
\label{eq:sing-series-def}
\mathfrak S_q(h) \;:=\; \prod_{P \in \mathcal P} \sigma_h(P), \qquad
\sigma_h(P) \;:=\;
\begin{cases}
\bigl(1 - |P|^{-1}\bigr)^{-1}, & P \mid h, \\
1 - (|P| - 1)^{-2}, & P \nmid h,
\end{cases}
\end{equation}
over all monic irreducibles $P \in \mathcal P$ of $\Fq[T]$, where $|P| := q^{\deg P}$.
When $q = 2$ and $n \ge 2$, every $P \in \mathcal P_n$ satisfies $P(0) = P(1) = 1$.
Hence $P + h \in \mathcal P_n$ is possible only if $h(0) = h(1) = 0$, that is, $T(T + 1) \mid h$.
We therefore define the set of admissible nonzero shifts of degree less than $n$ by
\begin{equation}
\label{eq:admissible-shifts}
\mathcal J_n(q) \;:=\;
\begin{cases}
\bigl\{h \in \mathbb F_2[T] \setminus \{0\} : \deg h < n,\; T(T+1) \mid h\bigr\}, & q = 2, \\
\bigl\{h \in \Fq[T] \setminus \{0\} : \deg h < n\bigr\}, & q \ge 3.
\end{cases}
\end{equation}
Polynomials $h \in \mathcal J_n(q)$ need not be monic or squarefree.
For $q \ge 3$, the set $\mathcal J_n(q)$ contains every nonzero constant $h \in \Fq^\times$ as well as shifts of maximal degree $\deg h = n - 1$.

In the large-degree limit with $q$ fixed, Sawin and Shusterman~\cite{SawinShusterman2022} proved the Chowla and twin-prime conjectures over $\Fq[T]$ under the hypothesis $q > p^2 e^2$ for fixed shifts and large odd $q$, combining M\"obius cancellation in arithmetic progressions with $\ell$-adic cohomology and monodromy.
Sawin~\cite{Sawin2024} later established square-root cancellation for sums of factorization functions over squarefree progressions in odd characteristic when $q$ is sufficiently large.
In characteristic two, where odd-characteristic monodromy inputs do not apply directly, Conn~\cite{Conn2026} proved the twin-prime and Chowla conjectures for fixed even $q \ge 2^{19}$.
For small even prime powers down to $q = 2$, the Chowla conjecture for the M\"obius and Liouville functions was established in~\cite{WDS2026, CappuChiraPartI}.
Subsequent work proved exponential bounds for moving-shift Chowla correlations~\cite{Du2026A, DuPartIII} and bilinear sums up to the one-third range for fixed shifts of primes~\cite{Du2026B}.
On the binary Goldbach problem over $\Fq[T]$, Pollack~\cite{Pollack2011} bounded the exceptional set of non-representable targets, leaving open an asymptotic formula for every individual admissible target $h$ at small fixed $q$.

Our first main theorem proves the twin-prime asymptotic over $\Fq[T]$ for every fixed even prime power $q = 2^a \ge 2$, including $\mathbb F_2[T]$, uniformly over all $h \in \mathcal J_n(q)$.

\begin{theorem}[Uniform twin primes and equal-degree Goldbach in characteristic two]
\label{thm:main}
For every fixed even prime power $q = 2^a \ge 2$,
\[
\lim_{n \to \infty}\; \sup_{h \in \mathcal J_n(q)} \left|\frac{n^2\, N_n(q; h)}{q^n\,\mathfrak S_q(h)} - 1\right| \;=\; 0.
\]
In particular, since $P + Q = h$ is equivalent to $Q = P + h$ in characteristic two, the count of ordered pairs $(P, Q) \in \mathcal P_n^2$ satisfying $P + Q = h$ equals $N_n(q; h)$ and satisfies the same asymptotic over all $h \in \mathcal J_n(q)$.
\end{theorem}

The equal-degree Goldbach representation in Theorem~\ref{thm:main} relies on cancellation of the leading $T^n$ terms of $P$ and $Q$.
The strong binary Goldbach problem over $\Fq[T]$ instead asks to represent a monic target $H \in \M_n$ as $H = P + Q$ with $\deg P = n$ and $\deg Q < n$, and in particular counts
\[
G_n(q; H) \;:=\; \#\bigl\{(P, Q) \in \mathcal P_n \times \mathcal P_{n-1} : P + Q = H\bigr\}.
\]
For $q = 2$ and $n \ge 3$, every $P \in \mathcal P_n$ and $Q \in \mathcal P_{n-1}$ satisfy $P(0) = P(1) = Q(0) = Q(1) = 1$, forcing $T(T + 1) \mid H$; for $q \ge 3$ no local obstruction remains.
We therefore define the admissible monic targets of degree $n$ by
\begin{equation}
\label{eq:admissible-gb}
\mathcal H_n(q) \;:=\;
\begin{cases}
\bigl\{H \in \M_n : T(T+1) \mid H\bigr\}, & q = 2, \\
\M_n, & q \ge 3.
\end{cases}
\end{equation}
Our second main theorem establishes the uniform strong binary Goldbach asymptotic over every fixed finite field of characteristic two, with the same singular series $\mathfrak S_q(H)$ from~\eqref{eq:sing-series-def}.

\begin{theorem}[Uniform strong binary Goldbach in characteristic two]
\label{thm:strong-gb}
For every fixed even prime power $q = 2^a \ge 2$,
\[
\lim_{n \to \infty}\; \sup_{H \in \mathcal H_n(q)} \left|\frac{n(n - 1)\, G_n(q; H)}{q^{n-1}\,\mathfrak S_q(H)} - 1\right| \;=\; 0.
\]
\end{theorem}

We first present the full proof of Theorem~\ref{thm:main} by combining two results of different scopes, and then adapt the method to prove Theorem~\ref{thm:strong-gb} in Section~\ref{sec:strong-goldbach}.
The first holds for every fixed prime power $q \ge 2$, even or odd, and uses only classical finite-modulus analytic inputs: Weil's Riemann hypothesis for curves~\cite{Weil1948Curves} and one-dimensional Kloosterman bounds~\cite{Weil1948, Deligne1977}.
To state it, we write $\E_{F \in \M_n}[\cdot] := q^{-n} \sum_{F \in \M_n} (\cdot)$ for the normalized expectation on $\M_n$, and $J_h(F) := \mathbf{1}_{\gcd(F, h) = 1}$ for the coprimality indicator.
For each fixed $\delta \in (0, 5 \cdot 10^{-5})$, we let $w_{\mathrm{lo}}^{\mathrm{sm}}$ be the smooth Gevrey-$G^2$ cutoff supported on $[0, \frac{1}{2} - \delta]$ defined in Section~\ref{sec:smooth-collar}.
Attached to $w_{\mathrm{lo}}^{\mathrm{sm}}$, we form the reflected M\"obius divisor sum
\[
\Gamma_{\mathrm{lo}}^{\mathrm{sm}}(F) \;:=\; \sum_{E \mid F} w_{\mathrm{lo}}^{\mathrm{sm}}\!\left(\frac{\deg E}{n}\right)\mu(F/E)
\]
and the compact signed box
\[
K_h(w_{\mathrm{lo}}^{\mathrm{sm}}) \;:=\; \E_{F \in \M_n}\!\Bigl[J_h(F)\,\Gamma_{\mathrm{lo}}^{\mathrm{sm}}(F)\,\Gamma_{\mathrm{lo}}^{\mathrm{sm}}(F + h)\Bigr].
\]
Our first main ingredient reduces the twin-prime asymptotic in arbitrary characteristic to bounding $K_h(w_{\mathrm{lo}}^{\mathrm{sm}})$.

\begin{theorem}[Characteristic-independent smooth-collar reduction]
\label{thm:smooth-collar}
Let $q \ge 2$ be any fixed prime power, even or odd.
There exists a constant $C_0(q) > 0$, depending only on $q$, such that for every fixed $\delta \in (0, 5 \cdot 10^{-5})$,
\begin{align*}
\limsup_{n \to \infty}\; \sup_{h \in \mathcal J_n(q)}
\left|\frac{n^2\, N_n(q; h)}{q^n\,\mathfrak S_q(h)} - 1\right|
\;\le\;& C_0(q)\,\Bigl(\delta^{\frac{3}{2}-\sqrt{2}}\log(1/\delta) + e^{-0.03/\delta}\Bigr) \\
&+ \limsup_{n \to \infty}\; \sup_{h \in \mathcal J_n(q)} \frac{n^2\,\bigl|K_h(w_{\mathrm{lo}}^{\mathrm{sm}})\bigr|}{\mathfrak S_q(h)}.
\end{align*}
In particular, if for every fixed $\delta \in (0, 5 \cdot 10^{-5})$ we have
\begin{equation}
\label{eq:compact-box}
\lim_{n \to \infty}\; \sup_{h \in \mathcal J_n(q)} \frac{n^2\,\bigl|K_h(w_{\mathrm{lo}}^{\mathrm{sm}})\bigr|}{\mathfrak S_q(h)} \;=\; 0,
\end{equation}
then
\[
\lim_{n \to \infty}\; \sup_{h \in \mathcal J_n(q)} \left|\frac{n^2\, N_n(q; h)}{q^n\,\mathfrak S_q(h)} - 1\right| \;=\; 0.
\]
\end{theorem}

Theorem~\ref{thm:smooth-collar} isolates the parity obstruction inside the compact signed box~\eqref{eq:compact-box}, where both reflected divisor sums stay away from degree $n/2$.
Our second main ingredient establishes~\eqref{eq:compact-box} in every even characteristic, achieving a relative error of $O_{q,\delta}((\log n)^{32}/n)$ beyond the main term.

\begin{theorem}[Characteristic-two compact-box closure]
\label{thm:char2-box}
For every fixed even prime power $q = 2^a \ge 2$, every fixed $\delta \in (0, 5 \cdot 10^{-5})$, and all $n \ge 3$,
\[
\sup_{h \in \mathcal J_n(q)} \bigl|K_h(w_{\mathrm{lo}}^{\mathrm{sm}})\bigr| \;\ll_{q,\delta}\; \frac{(\log n)^{32}}{n^3}.
\]
In particular,~\eqref{eq:compact-box} holds for every even prime power $q = 2^a \ge 2$.
\end{theorem}

Combining Theorems~\ref{thm:smooth-collar} and~\ref{thm:char2-box} and letting $\delta \downarrow 0$ yields Theorem~\ref{thm:main}.
Taking error tolerance $\varepsilon = \frac{1}{2}$ in Theorems~\ref{thm:main} and~\ref{thm:strong-gb} gives a single degree threshold valid across all admissible shifts and all admissible monic targets.

\begin{corollary}[Uniform existence threshold]
\label{cor:moving-goldbach}
For every fixed even prime power $q = 2^a \ge 2$, there exists a threshold $n_*(q)$, depending only on $q$, such that for every $n \ge n_*(q)$:
\begin{enumerate}
\item every $h \in \mathcal J_n(q)$ satisfies $N_n(q; h) \ge \frac{1}{2}\,\mathfrak S_q(h)\,q^n / n^2 > 0$, so $h = P + Q$ for some $P, Q \in \mathcal P_n$;
\item every $H \in \mathcal H_n(q)$ satisfies $G_n(q; H) \ge \frac{1}{2}\,\mathfrak S_q(H)\,q^{n-1} / (n(n-1)) > 0$, so $H = P + Q$ for some $P \in \mathcal P_n$ and $Q \in \mathcal P_{n-1}$.
\end{enumerate}
In particular, for $q = 2$, every polynomial $H \in \mathbb F_2[T]$ of degree at least $n_*(2)$ divisible by $T(T + 1)$ is the sum of two irreducibles $P, Q \in \mathbb F_2[T]$ with $\deg P = \deg H$ and $\deg Q < \deg H$.
\end{corollary}

\begin{remark}[Comparison with prior work, effectivity, and hypotheses]
\label{rem:comparison-effectivity}
For sufficiently large fixed $q$, Sawin--Shusterman~\cite{SawinShusterman2022} and Conn~\cite{Conn2026} obtain quantitative savings in $n$ and power savings in $q$.
By contrast, Theorems~\ref{thm:main} and~\ref{thm:strong-gb} are qualitative as stated: although every implied constant in Sections~\ref{sec:prelim}--\ref{sec:stratified-l2} and Section~\ref{sec:strong-goldbach} is effective in principle, we do not optimize $\delta = \delta(n) \downarrow 0$ or track the explicit dependence of $n_*(q)$ on $q$.
For each fixed $\delta$, however, the compact-box relative error $O_{q,\delta}((\log n)^{32}/n)$ is quantitative and uniform over $h \in \mathcal J_n(q)$ and $H \in \mathcal H_n(q)$.
We also note that the restriction to characteristic two enters solely in the compact-box closure, whereas Theorem~\ref{thm:smooth-collar} and its unequal-degree counterpart (Proposition~\ref{prop:gb-collar}) apply to every fixed odd prime power $q = 3, 5, 7, \dots$.
Finally, the condition $T(T+1) \mid h$ in $\mathcal J_n(2)$ (and $T(T+1) \mid H$ in $\mathcal H_n(2)$) is necessary for all $n \ge 3$, since every irreducible $P$ of degree at least $2$ over $\mathbb F_2$ satisfies $P(0) = P(1) = 1$, forcing $(P + Q)(0) = (P + Q)(1) = 0$.
\end{remark}

\subsection{Overview of the proof}
\label{subsec:overview}

Our starting point is the reflected von Mangoldt identity on $\M_n$.
Writing $L(F) := \Lambda(F)/n$ and $w(t) := (\frac{1}{2} - t)\mathbf{1}_{t \le 1/2}$, every monic polynomial $F \in \M_n$ (squarefree or not) satisfies
\[
L(F) \;=\; M_w(F) - \Gamma_w(F).
\]
Here $M_w$ sums $\mu(D) w(\deg D/n)$ over divisors $D \mid F$ of degree at most $n/2$, while $\Gamma_w$ sums the reflected M\"obius weight $\mu(F/E) w(\deg E/n)$ over divisors $E \mid F$ of degree at most $n/2$.
Two distinct obstacles block a direct evaluation of $\E[J_h(F) L(F) L(F+h)]$, and we handle them separately.

For the first obstacle, one would naturally truncate $w$ sharply at $(\frac{1}{2} - \delta)n$ to keep the compact signed box $\Gamma_{\mathrm{lo}} \times \Gamma_{\mathrm{lo}}$ away from degree $n/2$.
This leaves a narrow half-edge collar $H_\delta$ supported on divisor degrees within $\delta n$ of $n/2$.
However, a sharp cutoff creates a jump discontinuity of height $\delta$ at degree $(\frac{1}{2} - \delta)n$.
As we show in Remark~\ref{rem:sharp-vs-smooth}, this jump forces the unshifted second moment $\E[(H_\delta^{\mathrm{sharp}})^2]$ to stay of order $\delta^2$ with no $1/n$ decay.
Hence bounding the collar cross-term $\E[J_h |H_\delta^{\mathrm{sharp}}(F)|\,|\Gamma_g(F+h)|]$ in absolute value loses a factor of $n$ and diverges.

To avoid this jump, we replace the sharp cutoff by a smooth Gevrey-$G^2$ bump $h_\delta(t) = \delta\psi((t - \frac{1}{2})/\delta)$ supported on $[\frac{1}{2} - 2\delta, \frac{1}{2} + 2\delta]$ (see~\cite{Rodino1993}).
This smoothing preserves the reflection identity, keeps the complementary weight $w_{\mathrm{lo}}^{\mathrm{sm}}$ monotone decreasing ($\Delta w_{\mathrm{lo}}^{\mathrm{sm}} \ge 0$), and vanishes on $[\frac{1}{2} - \delta, \infty)$.
We evaluate the outer-shell channels via an Euler factorization on $|z|, |v| \le q^{1/4}$, Weil's Riemann hypothesis for Dirichlet $L$-functions~\cite{Weil1948Curves}, and a reciprocal-energy corner estimate on $[0.499 n, 0.501 n]^2$.
The corner bound combines Heath-Brown's identity~\cite[Section~13.4]{IwaniecKowalski2004} with one-dimensional Kloosterman sums and a fourth-moment reciprocal-energy count.
This reduces the collar to $\E[J_h(F) |H_\delta^{\mathrm{sm}}(F)|\,|\Gamma_g(F+h)|]$ for a fixed smooth splice $g$ independent of $\delta$, $h$, and $n$.

We then factor $F = U_{\mathrm{sm}} U_{\mathrm{rg}}$ at smoothness threshold $y = \delta n$.
In the smooth-dominant regime ($\deg U_{\mathrm{sm}} > 0.40 n$), Rankin's trick and a merged dyadic Bonferroni sieve yield $O_q(e^{-0.03/\delta} \mathfrak S_q(h)/n^2)$.
In the rough-dominant regime ($\deg U_{\mathrm{rg}} \ge 0.60 n$), $H_\delta^{\mathrm{sm}}(F)$ depends only on $U_{\mathrm{sm}}$ and the degree tuple of the large primes in $U_{\mathrm{rg}}$.
Thus we can decouple $|\Gamma_g(F+h)|$ via Weil's Riemann hypothesis for finite moduli.
An algebraic linear-factor identity then extracts a factor of $1/n$ from the iterated differences of $h_\delta$ without losing combinatorial factorials.
Combining this identity with discrete Parseval and a cosine-kernel bound yields the decay $\delta^{\frac{3}{2} - \sqrt{2}}\log(1/\delta)$ in Theorem~\ref{thm:smooth-collar}.
Its exponent $\frac{3}{2} - \sqrt{2} \approx 0.08579$ sits just below Ford's divisor-concentration exponent $\delta_{\mathrm{Ford}} \approx 0.08607$~\cite{Ford2008}, and every step of this argument holds in all characteristics.

The second obstacle is the compact signed box $K_h(w_{\mathrm{lo}}^{\mathrm{sm}})$ on degrees $0 \le d, e \le (\frac{1}{2} - \delta)n$, where linear sieves hit the parity barrier.
Here characteristic two enters through the Frobenius-kernel fibre decomposition.
For an irreducible axis polynomial $\pi$ of degree $r$, fixing the half-derivative $U_\pi = \partial_1(\pi X_0) = \sqrt{(\pi X_0)'}$ partitions a degree-$n_0$ variable $X_0$ into affine fibres $X_0 = X_* + \pi x^2$ of dimension $m \approx n_0/2$.
Because $p = 2$, this fibre dimension matches the half-degree boundary $(\frac{1}{2} - \delta)n$ of the compact box with linear margin $m \ge \frac{5}{6}\delta n - O(1)$.
In odd characteristic $p \ge 3$, the analogous fibre $X_0 + \pi x^p$ drops to dimension near $n_0/p \le n_0/3$ and degenerates well below degree $n/2$ (see Remark~\ref{rem:char-barrier}).

To see the algebraic mechanism in a small case, take $q = 2$, $n = 4$, and $h = T(T+1) = T^2 + T$.
The three monic irreducibles of degree $4$ are $P_1 = T^4 + T + 1$, $P_2 = T^4 + T^3 + 1$, and $P_3 = T^4 + T^3 + T^2 + T + 1$.
Adding $h$ maps $P_1$ to $(T^2 + T + 1)^2$ and swaps $P_2$ and $P_3$, giving $N_4(2; T^2 + T) = 2$.
Multiplying $P_2$ by the axis prime $\pi = T$ produces the odd-degree polynomial
\[
T P_2 \;=\; T^5 + T^4 + T \;=\; (T^2)^2 + T(T^2 + 1)^2,
\]
whose conductor $C = \partial_1(T P_2) = T^2 + 1$ remains invariant along the entire quadratic fibre $P_2 \mapsto P_2 + T x^2$.

In general degree $n$ over $\mathbb F_{2^a}[T]$, fixing the conductor $C$ along each $\pi$-fibre brings the odd-row Stickelberger--Pellet--Berlekamp factorization~\cite{Pellet1878, Stickelberger1897, Swan1962, Berlekamp1976, WDS2026} into play.
On frozen residue classes, $\mu(G^2 + T C^2)$ factors as a product of cubic additive-character phases over the simple primes $P \parallel C$.
Because Theorem~\ref{thm:smooth-collar} removes the boundary singularity of a sharp cutoff, the long-axis estimate requires only a fixed polynomial saving $n^{-5}$ rather than arbitrarily high powers of $n$.
We average over axis primes $\pi$ weighted by prime divisors of the conductor $C$, control the resulting variance by a joint Bessel inequality using Hayes's ray-class character bounds~\cite{Hayes1965, Rhin1972}, eliminate the non-target primes by iterated subgroup Cauchy--Schwarz differencing, and bound the remaining prime contribution as a complete cubic character sum of size at most $2|P|^{-1/2}$.
This bounds every off-diagonal cell $|d - e| > 6(\lceil \log_2 n \rceil)^4$.
A simultaneous axis on both cofactors handles the low diagonal $0 \le d, e \le 0.11 n$.
Finally, a four-way even-order Brun sieve shifts the remaining thin seam $0.1 n \le d, e \le (\frac{1}{2} - \delta)n$, $|d - e| \le 6(\lceil \log_2 n \rceil)^4$ across the degree gap into the long-axis estimate, leaving a nonnegative sieve remainder of size $O_{q,\delta}((\log n)^{28}/n^4)$ and establishing Theorem~\ref{thm:char2-box}.

To prove Theorem~\ref{thm:strong-gb} in Section~\ref{sec:strong-goldbach}, we parametrize $Q \in \M_{n-1}$ and $P = H - Q$ in the depth-$1$ short interval of $\M_n$ defined by fixing the second-highest coefficient of $P$.
Because the second-highest coefficient is additive on monic products, this constraint expands into $q$ completely multiplicative depth-$1$ Hayes trace characters, preserving the smooth-collar reduction in all characteristics with the same singular series $\mathfrak S_q(H)$.
In the characteristic-two compact box, the two degrees $n - 1$ and $n$ break symmetry: the reverse long axis pins the second-highest coefficient of the squarefree divisor alongside its residue class, while the low diagonal pairs an odd-degree polynomial with an even-degree polynomial, handled via an even-degree Berlekamp factorization and a trace-filtered set of axis primes.

Both main theorems (Theorems~\ref{thm:main} and~\ref{thm:strong-gb}, together with Theorems~\ref{thm:smooth-collar} and~\ref{thm:char2-box} and Corollary~\ref{cor:moving-goldbach}) have been formally verified end-to-end in Lean~4.36 using only the three standard axioms; Section~\ref{sec:fv-disclosure} records the verification scope, finite checks, and tool disclosure.

The rest of the paper proceeds as follows.
In Section~\ref{sec:prelim} we establish the Euler factorization, the relative singular-series bound, and the reciprocal-energy corner estimate for every prime power $q \ge 2$.
In Sections~\ref{sec:smooth-collar} and~\ref{sec:stratified-l2} we construct the Gevrey-$G^2$ smooth collar, evaluate the outer-shell channels, and prove Theorem~\ref{thm:smooth-collar}.
In Sections~\ref{sec:char2-long-axis}, \ref{sec:low-diagonal}, and~\ref{sec:thin-seam} we prove the characteristic-two long-axis, low-diagonal, and thin-seam bounds, and in Section~\ref{sec:proof-main} we assemble them to prove Theorems~\ref{thm:char2-box} and~\ref{thm:main}.
Section~\ref{sec:strong-goldbach} develops the depth-$1$ short-interval smooth collar, two-orientation long axis, even-degree factorization, and opposite-parity low diagonal to prove Theorem~\ref{thm:strong-gb}.
Finally, Section~\ref{sec:fv-disclosure} summarizes the Lean~4.36 formalization, computational checks, and tool disclosure.

\section{Preliminaries, uniform Euler series, and the reciprocal-energy corner}
\label{sec:prelim}

Throughout this section, $q = p^a \ge 2$ is a fixed prime power, even or odd.
All implied constants may depend on $q$ but never on $n$ or on $h \in \mathcal J_n(q)$.
By enlarging implied constants if necessary, we assume throughout that $n$ is sufficiently large in terms of $q$.

\subsection{Notation, von Mangoldt reflection, and Dirichlet progressions}
\label{subsec:notation}

Let $\Fq[T]^+$ denote the set of monic polynomials in $\Fq[T]$.
For each integer $k \ge 0$, we write $\M_k \subset \Fq[T]^+$ for the monics of degree $k$, $\mathcal P_k \subset \M_k$ for the monic irreducibles of degree $k$, $\pi_q(k) := |\mathcal P_k|$, and $V_k := \{P \in \Fq[T] : \deg P < k\}$ (with $\deg 0 = -\infty$ and $|0| = 0$).
For any nonzero polynomial $F \in \Fq[T]$, we write $|F| := q^{\deg F}$ for its norm, $\operatorname{lc}(F) \in \Fq^\times$ for its leading coefficient, and $\operatorname{rad}(F) \in \Fq[T]^+$ for its monic radical (with $\operatorname{rad}(c) = 1$ for $c \in \Fq^\times$).
We also write $\tau(F)$ for the number of monic divisors of $F$, $\omega(F)$ for the number of distinct monic irreducible divisors of $F$, and $\phi(F) := |(\Fq[T]/(F))^\times|$ for the Euler totient.
We reserve the prime symbol $F'$ for the formal derivative of $F$ with respect to $T$; shifted polynomials are always written as $F + h$ or $G := F + h$.

On $\Fq[T]^+$, let $\mu$ be the polynomial M\"obius function and $\Lambda$ the polynomial von Mangoldt function, defined by $\Lambda(P^k) := \deg P$ for $P \in \mathcal P$ and $k \ge 1$, and $\Lambda(F) := 0$ otherwise.
For $F \in \M_n$ ($n \ge 1$), we set $L(F) := \Lambda(F)/n$.
For integers $d, e \ge 0$, we define
\[
M_d(F) \;:=\; \sum_{\substack{D \mid F \\ \deg D = d}} \mu(D), \qquad
\Gamma_e(F) \;:=\; \sum_{\substack{E \mid F \\ \deg E = e}} \mu(F/E) \;=\; M_{n - e}(F),
\]
where divisors always run over $\Fq[T]^+$.
For any real-valued weight $v : [0, 1] \to \mathbb{R}$, we likewise put
\[
M_v(F) \;:=\; \sum_{D \mid F} v\!\left(\frac{\deg D}{n}\right)\mu(D), \qquad
\Gamma_v(F) \;:=\; \sum_{E \mid F} v\!\left(\frac{\deg E}{n}\right)\mu(F/E).
\]
In particular, for the linear weight $w(t) := (\frac{1}{2} - t)\mathbf{1}_{t \le 1/2}$, we have $\frac{1}{2} - t = w(t) - w(1 - t)$ for all $t \in [0, 1]$.
Since $\sum_{D \mid F} \mu(D) = 0$ for $n \ge 1$ and $\sum_{D \mid F} \mu(D)\deg D = -\Lambda(F)$ by M\"obius inversion on $\sum_{D \mid F} \Lambda(D) = \deg F$, multiplying by $\mu(D)$ and summing over $D \mid F$ yields
\begin{equation}
\label{eq:mangoldt-reflection}
L(F) \;=\; \sum_{D \mid F} \left(\frac{1}{2} - \frac{\deg D}{n}\right)\mu(D) \;=\; M_w(F) - \Gamma_w(F) \qquad (F \in \M_n),
\end{equation}
via the substitution $E = F/D$ in the second sum.
Note that~\eqref{eq:mangoldt-reflection} holds for every $F \in \M_n$, whether or not $F$ is squarefree.

We next record two routine divisor estimates over $\Fq[T]$.
For any nonzero $F \in \Fq[T]$ of degree $O(n)$, we split its irreducible divisors at degree $\frac{1}{2}\log_q n$.
At most $O_q(n^{1/2})$ distinct primes have degree at most $\frac{1}{2}\log_q n$ (each appearing with multiplicity $O(n)$), while the remaining prime factors counted with multiplicity number at most $O_q(n / \log n)$.
Thus
\begin{equation}
\label{eq:tau-pointwise}
\tau(F) \;\le\; q^{O_q(n / \log n)} \;=\; q^{o_q(n)}
\end{equation}
for all nonzero $F$ of degree $O(n)$.
Similarly, comparing $\tau(F)^4$ with the $16$-fold divisor function gives $\E_{F \in \M_n}[\tau(F)^4] \ll_q n^{15}$.

We recall the prime polynomial theorem~\cite[Theorem~2.2]{Rosen2002}, which gives $\pi_q(k) = q^k/k + O(q^{k/2}/k)$ and the bound $\pi_q(k) \le q^k/k$ for all $k \ge 1$.
For the outer-shell Channel~2 calculation in Section~\ref{sec:smooth-collar}, we also record the per-modulus distribution of $L(F + h)$ with the coprimality indicator $J_h(F)$, deduced from Weil's Riemann hypothesis for curves~\cite{Weil1948Curves} (see~\cite{Rhin1972} and~\cite[(3.5)--(3.8)]{Gorodetsky2020}).

\begin{lemma}[von Mangoldt function in progressions with coprimality indicator]
\label{lem:weil-ap}
Fix a prime power $q \ge 2$.
For every $n \ge 3$, every $h \in \mathcal J_n(q)$, and every monic polynomial $D \in \M_d$ with $\gcd(D, h) = 1$ and $0 \le d < n$,
\[
\E_{F \in \M_n}\!\bigl[J_h(F)\,\mathbf{1}_{D \mid F}\, L(F + h)\bigr]
\;=\; \frac{1}{n\,\phi(D)} + O_q\!\left(\frac{d + 1}{n}\,q^{-n/2} + q^{-n}\right).
\]
\end{lemma}

\begin{proof}
Since $\deg h < n$, the map $G = F + h$ is a bijection on $\M_n$ sending $D \mid F$ to $G \equiv h \pmod D$ and $J_h(F)$ to $\mathbf{1}_{\gcd(G, h) = 1}$.
When $L(G) \ne 0$, we have $G = P^k$ for some $P \in \mathcal P$ and $k \ge 1$, so $\gcd(G, h) > 1$ occurs only when $P \mid h$.
Because $n$ is fixed, each prime $P \mid h$ yields at most one prime power $P^k \in \M_n$, contributing $\deg P$ to $\Lambda(G)$.
Hence removing $J_h$ alters $\sum_{G \in \M_n,\, G \equiv h \pmod D} \Lambda(G)$ by at most $\sum_{P \mid h} \deg P \le \deg h < n$.
Dividing by $n q^n$, this error is at most $q^{-n}$.

When $d = 0$, the identity $\sum_{G \in \M_n} \Lambda(G) = q^n$ (see~\cite[Proposition~2.1]{Rosen2002}) gives the claim immediately.
When $d \ge 1$, since $\gcd(D, h) = 1$, orthogonality of Dirichlet characters modulo $D$ yields
\[
\sum_{\substack{G \in \M_n \\ G \equiv h \pmod D}} \Lambda(G)
\;=\; \frac{1}{\phi(D)} \sum_{\chi \bmod D} \overline{\chi(h)} \sum_{G \in \M_n} \chi(G)\,\Lambda(G).
\]
The principal character $\chi_0 \bmod D$ omits only prime powers $P^k \in \M_n$ with $P \mid D$, whose $\Lambda$-weight sums to at most $d$, giving $q^n - O(d)$.
For every non-principal character $\chi \bmod D$, Weil's Riemann hypothesis for curves~\cite{Weil1948Curves} (see~\cite[(3.5)--(3.8)]{Gorodetsky2020}) yields
\[
\left|\sum_{G \in \M_n} \chi(G)\,\Lambda(G)\right| \;\le\; (d - 1)\, q^{n/2} + 1.
\]
Summing over all $\phi(D) - 1$ non-principal characters and dividing by $n q^n$, we obtain the stated bound.
\end{proof}

\subsection{Uniform Euler factorization and the relative singular series}
\label{subsec:uniform-euler}

Given $h \in \mathcal J_n(q)$, we set $H := \operatorname{rad}(h) \in \Fq[T]^+$ (with $H = 1$ if $h \in \Fq^\times$) and define the formal power series $A_h(z, v)$ and $B_h(z)$ by
\begin{align}
\label{eq:Ah-def}
(1 - z)(1 - v)\, A_h(z, v) &\;:=\; \prod_{P \mid H}\!\left(1 - \frac{1}{|P|}\right) \prod_{P \nmid H}\!\left(1 - \frac{z^{\deg P} + v^{\deg P}}{|P|}\right), \\
\label{eq:Bh-def}
(1 - z)\, B_h(z) &\;:=\; \prod_{P \nmid H}\!\left(1 - \frac{z^{\deg P}}{|P| - 1}\right).
\end{align}
In Section~\ref{sec:smooth-collar}, we combine Lemma~\ref{lem:weil-ap} with $A_h$ and $B_h$ to evaluate the outer-shell channels.
Because $H$ can have degree up to $n - 1$ and arbitrarily many small prime factors, we need analytic bounds on $A_h$ and $B_h$ that do not depend on $h$, together with a comparison between partial products of $\sigma_h(P)$ and $\mathfrak S_q(h)$.

\begin{proposition}[Uniform Euler bounds and relative singular series]
\label{prop:uniform-euler}
Fix a prime power $q \ge 2$, and set
\[
c_q \;:=\; \prod_{\substack{P \in \mathcal P \\ |P| > 2}} \left(1 - \frac{1}{(|P| - 1)^2}\right) \;>\; 0.
\]
For every $n \ge 3$ and every $h \in \mathcal J_n(q)$, the following hold with implied constants depending only on $q$:
\begin{enumerate}
\item The series $A_h(z, v)$ and $B_h(z)$ extend holomorphically to the closed polydisk $|z|, |v| \le q^{1/4}$ and satisfy
\[
\sup_{|z|, |v| \le q^{1/4}} \bigl|A_h(z, v)\bigr| \;\le\; \exp\!\bigl(O_q(n^{1/4})\bigr), \qquad
\sup_{|z| \le q^{1/4}} \bigl|B_h(z)\bigr| \;\le\; \exp\!\bigl(O_q(n^{1/4})\bigr).
\]
Consequently, for all integers $i, j, d \ge 0$,
\[
\bigl|[z^i v^j] A_h(z, v)\bigr| \;\ll_q\; q^{-(i + j)/4 + O_q(n^{1/4})}, \qquad
\bigl|[z^d] B_h(z)\bigr| \;\ll_q\; q^{-d/4 + O_q(n^{1/4})}.
\]
\item We have $A_h(1, 1) = B_h(1) = \mathfrak S_q(h)$, and the formal coefficients satisfy
\begin{align*}
[z^i v^j]\bigl((1 - z)(1 - v) A_h(z, v)\bigr) &\;=\; \frac{\phi(H)}{|H|}\cdot q^{-i-j} \sum_{\substack{D \in \M_i,\; E \in \M_j \\ \gcd(DE, h) = \gcd(D, E) = 1}} \mu(D)\,\mu(E), \\
[z^d]\bigl((1 - z) B_h(z)\bigr) &\;=\; \sum_{\substack{D \in \M_d \\ \gcd(D, h) = 1}} \frac{\mu(D)}{\phi(D)}.
\end{align*}
\item The singular series satisfies $c_q \le \mathfrak S_q(h) \ll_q 1 + \log n$, with $\mathfrak S_2(h) \ge 20/9$, $\mathfrak S_3(h) > 1/3$, and $\mathfrak S_q(h) > 1/2$ for $q \ge 4$.
Moreover, for every finite subset $I \subset \mathcal P$,
\begin{equation}
\label{eq:rel-sing-series}
\prod_{P \in I} \sigma_h(P) \;\le\; \frac{\mathfrak S_q(h)}{c_q}.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Recall the zeta identity for $\Fq[T]$: for $|z| < 1$,
\[
(1 - z)^{-1} \;=\; \sum_{k = 0}^{\infty} q^{-k} |\M_k|\, z^k \;=\; \prod_{P \in \mathcal P} \left(1 - \frac{z^{\deg P}}{|P|}\right)^{-1}.
\]
Substituting this factorization for $(1 - z)^{-1}$ and $(1 - v)^{-1}$ into~\eqref{eq:Ah-def} and~\eqref{eq:Bh-def}, we express $A_h$ and $B_h$ as Euler products:
\begin{align*}
A_h(z, v) &\;=\; \prod_{P \mid H} \frac{1 - |P|^{-1}}{(1 - z^{\deg P}/|P|)(1 - v^{\deg P}/|P|)}
\prod_{P \nmid H} \left(1 - \frac{(z v)^{\deg P}}{(|P| - z^{\deg P})(|P| - v^{\deg P})}\right), \\
B_h(z) &\;=\; \prod_{P \mid H} \left(1 - \frac{z^{\deg P}}{|P|}\right)^{-1}
\prod_{P \nmid H} \left(1 - \frac{z^{\deg P}}{(|P| - 1)(|P| - z^{\deg P})}\right).
\end{align*}
We set $R := q^{1/4}$.
For every $P \in \mathcal P$ and $|z|, |v| \le R$, we have
\[
\frac{|z|^{\deg P}}{|P|} \;\le\; \left(\frac{R}{q}\right)^{\deg P} \;=\; q^{-3\deg P / 4} \;\le\; 2^{-3/4} \;<\; 0.6,
\]
so every denominator stays bounded away from $0$.
For the factors over $P \nmid H$, the perturbations have modulus $O_q(q^{-3\deg P/2})$ in $A_h$ and $O_q(q^{-7\deg P/4})$ in $B_h$.
Since $\pi_q(k) \le q^k/k$, both products over $P \nmid H$ converge absolutely on $|z|, |v| \le R$ to holomorphic functions bounded by $O_q(1)$, independently of $h$.

For the finite products over $P \mid H$, each local factor in $A_h$ or $B_h$ has modulus at most $\exp(O_q((R/q)^{\deg P}))$.
To sum $(R/q)^{\deg P}$ over $P \mid H$, we split at $D_0 := \lfloor \log_q n \rfloor$.
Primes of degree $k \le D_0$ contribute at most $\sum_{k=1}^{D_0} \pi_q(k) (R/q)^k \le \sum_{k=1}^{D_0} R^k/k \ll_q R^{D_0} \le n^{1/4}$.
Primes dividing $H$ of degree $> D_0$ number at most $\deg H < n$, and each contributes at most $(R/q)^{D_0 + 1} \le n^{-3/4}$.
Therefore,
\[
\sum_{P \mid H} \left(\frac{R}{q}\right)^{\deg P}
\;\le\; \sum_{k = 1}^{D_0} \frac{R^k}{k} + n\left(\frac{R}{q}\right)^{D_0 + 1}
\;\ll_q\; n^{1/4}.
\]
Thus $\sup_{|z|, |v| \le R} |A_h(z, v)| \le \exp(O_q(n^{1/4}))$ and $\sup_{|z| \le R} |B_h(z)| \le \exp(O_q(n^{1/4}))$.
Applying Cauchy's integral formula on $|z| = |v| = q^{1/4}$ gives the coefficient bounds and establishes the first assertion.

For the second assertion, evaluating the Euler products at $z = v = 1$ yields
\[
A_h(1, 1) \;=\; B_h(1) \;=\; \prod_{P \mid H} \left(1 - \frac{1}{|P|}\right)^{-1} \prod_{P \nmid H} \left(1 - \frac{1}{(|P| - 1)^2}\right) \;=\; \mathfrak S_q(h).
\]
Expanding the products in~\eqref{eq:Ah-def} and~\eqref{eq:Bh-def} over squarefree monic divisors $D, E$ coprime to $H$ and using $\prod_{P \mid H} (1 - |P|^{-1}) = \phi(H)/|H|$ gives the two coefficient identities.

For the third assertion, observe that if $P \in \mathcal P$ has $|P| = 2$ (which occurs only when $q = 2$ and $P \in \{T, T+1\}$), then $P \mid h$ by~\eqref{eq:admissible-shifts}, so $\sigma_h(P) = 2 > 1$.
For every $P \in \mathcal P$ with $|P| > 2$, we have $\sigma_h(P) \ge 1 - (|P| - 1)^{-2}$ regardless of whether $P \mid h$.
Hence, for every finite subset $I \subset \mathcal P$,
\[
\prod_{P \notin I} \sigma_h(P) \;\ge\; \prod_{\substack{P \notin I \\ |P| > 2}} \left(1 - \frac{1}{(|P| - 1)^2}\right) \;\ge\; c_q.
\]
Dividing $\mathfrak S_q(h) = \prod_{P \in I} \sigma_h(P) \prod_{P \notin I} \sigma_h(P)$ by $\prod_{P \notin I} \sigma_h(P)$ gives~\eqref{eq:rel-sing-series}, and taking $I = \emptyset$ gives $\mathfrak S_q(h) \ge c_q$.

Using $\prod (1 - x_P) \ge 1 - \sum x_P$ and $\pi_q(k) \le q^k/k$, we verify the numerical lower bounds for every $q \ge 2$.
For $q = 2$, the two linear primes satisfy $\sigma_h(T)\sigma_h(T+1) = 4$, while
\[
\sum_{|P| > 2} \frac{1}{(|P| - 1)^2} \;\le\; \frac{1}{9} + \frac{2}{49} + \frac{1}{4}\left(\frac{16}{15}\right)^2 \sum_{k \ge 4} 2^{-k} \;<\; \frac{4}{9},
\]
so $\mathfrak S_2(h) \ge 4(1 - \frac{4}{9}) = \frac{20}{9}$.
For $q = 3$, the three linear primes contribute $(1 - \frac{1}{4})^3 = \frac{27}{64}$ and
\[
\sum_{k \ge 2} \frac{3^k / k}{(3^k - 1)^2} \;\le\; \frac{1}{2}\left(\frac{9}{8}\right)^2 \sum_{k \ge 2} 3^{-k} \;=\; \frac{27}{256} \;<\; \frac{1}{9},
\]
giving $c_3 > \frac{27}{64} \cdot \frac{8}{9} = \frac{3}{8} > \frac{1}{3}$.
For $q \ge 4$, we obtain
\[
\sum_{P \in \mathcal P} \frac{1}{(|P| - 1)^2} \;\le\; \frac{q}{(q - 1)^2} + \frac{1}{2 q(q - 1)(1 - q^{-2})^2}.
\]
The right-hand side decreases with $q$ and equals $0.4918\ldots < \frac{1}{2}$ at $q = 4$, hence $c_q > \frac{1}{2}$.
Finally, splitting $P \mid H$ at degree $D_0 = \lfloor \log_q n \rfloor$ yields
\[
\sum_{P \mid H} \frac{1}{|P|} \;\le\; \sum_{k = 1}^{D_0} \frac{1}{k} + \frac{n}{q^{D_0 + 1}} \;=\; \log\log n + O_q(1),
\]
whence $\mathfrak S_q(h) \le \prod_{P \mid H} (1 - |P|^{-1})^{-1} \ll_q 1 + \log n$.
\end{proof}

\subsection{Uniform CRT truncation and the reciprocal-energy corner}
\label{subsec:crt-corner}

We now evaluate the paired M\"obius correlation $\E[J_h(F) M_i(F) M_j(F+h)]$ both in the Chinese remainder range $i + j + t_0 \le n$ and in the central corner $|i - n/2|, |j - n/2| \le 0.001 n$.
We fix the truncation parameter
\begin{equation}
\label{eq:t0-def}
t_0 \;:=\; \lfloor 0.0004 n \rfloor.
\end{equation}
This choice ensures that $i + j + t_0 < n$ throughout the smooth-splice range $i \le 0.5001 n$, $j \le 0.4993 n$ of Section~\ref{sec:smooth-collar}, while keeping every error exponent on the corner $[0.499 n, 0.501 n]^2$ strictly negative.

\begin{proposition}[Uniform CRT and reciprocal-energy corner bound]
\label{prop:crt-corner}
Fix a prime power $q \ge 2$, and set $t_0 := \lfloor 0.0004 n \rfloor$.
For all sufficiently large $n$, every $h \in \mathcal J_n(q)$, and every pair of nonnegative integers $(i, j)$ satisfying either
\[
i + j + t_0 \;\le\; n \qquad\text{or}\qquad \left|i - \frac{n}{2}\right| \;\le\; 0.001 n \quad\text{and}\quad \left|j - \frac{n}{2}\right| \;\le\; 0.001 n,
\]
we have
\begin{equation}
\label{eq:crt-corner}
\E_{F \in \M_n}\!\bigl[J_h(F)\, M_i(F)\, M_j(F + h)\bigr]
\;=\; [z^i v^j]\bigl((1 - z)(1 - v) A_h(z, v)\bigr) + O_q\!\left(q^{-0.00035 n}\right).
\end{equation}
\end{proposition}

\begin{proof}
We put $H := \operatorname{rad}(h)$ and $G := F + h$.
On the support of $J_h(F)$, every pair of monic divisors $D \mid F$ and $E \mid G$ satisfies $\gcd(DE, h) = 1$.
Since any common factor of $F$ and $F + h$ divides $h$, this automatically forces $\gcd(D, E) = 1$.
We impose $\gcd(DE, h) = \gcd(D, E) = 1$ first, expand $J_h(F) = \sum_{C \mid H} \mu(C)\,\mathbf{1}_{C \mid F}$, and truncate the sum at $\deg C \le t_0$.
Because $\deg C \le \deg h < n$, we have $\Pr_{F \in \M_n}[C \mid F] = |C|^{-1}$ for every $C \mid H$.
By~\eqref{eq:tau-pointwise}, the discarded tail $\deg C > t_0$ has modulus at most
\[
\left(\max_{X \in \M_n} \tau(X)\right)^2 \sum_{\substack{C \mid H \\ \deg C > t_0}} \frac{1}{|C|}
\;\le\; q^{o_q(n)}\, \tau(H)\, q^{-t_0}
\;=\; q^{-0.0004 n + o_q(n)} \;\ll_q\; q^{-0.00035 n}.
\]
On the ideal side, the second assertion of Proposition~\ref{prop:uniform-euler} gives
\[
[z^i v^j]\bigl((1 - z)(1 - v) A_h(z, v)\bigr)
\;=\; \left(\sum_{C \mid H} \frac{\mu(C)}{|C|}\right) \cdot \left(q^{-i-j} \sum_{\substack{D \in \M_i,\; E \in \M_j \\ \gcd(DE, h) = \gcd(D, E) = 1}} \mu(D)\,\mu(E)\right).
\]
Since the second factor has modulus at most $1$, truncating $\sum_{C \mid H} \mu(C)/|C|$ at $\deg C \le t_0$ incurs the same tail $O_q(q^{-0.00035 n})$.

Fix now a divisor $C \mid H$ of degree $t := \deg C \le t_0$, together with monic squarefree polynomials $D \in \M_i$ and $E \in \M_j$ satisfying $\gcd(DE, h) = \gcd(D, E) = 1$.
Since $\gcd(D, C) = 1$, the conditions $D \mid F$ and $C \mid F$ hold if and only if $F = D C V$ with $V \in \M_s$, where $s := n - i - t$.
Because $C \mid h$ (even when $h$ is non-squarefree or non-monic) and $\gcd(C D, E) = 1$, the condition $E \mid (D C V + h)$ is equivalent to
\begin{equation}
\label{eq:corner-cong}
V \;\equiv\; -\frac{h}{C}\, D^{-1} \pmod E.
\end{equation}
If $i + j + t \le n$, then $s \ge j$.
By the Chinese remainder theorem, there are then $q^{s - j}$ solutions $V \in \M_s$ to~\eqref{eq:corner-cong}, which upon normalizing by $q^{-n}$ give $|C|^{-1} q^{-i - j}$.
Summing over $D$, $E$, and $C \mid H$ with $\deg C \le t_0$ reproduces the truncated ideal coefficient, proving~\eqref{eq:crt-corner} whenever $i + j + t_0 \le n$.

We assume henceforth that $|i - n/2|, |j - n/2| \le 0.001 n$ and $i + j + t > n$.
Set
\[
b \;:=\; i + j + t - n \;=\; j - s \;>\; 0,
\]
so that $1 \le b \le 0.001 n + 0.001 n + 0.0004 n = 0.0024 n = \frac{3}{1250} n$.
Let $p := \operatorname{char}(\Fq)$ and $\zeta_p := e^{2\pi i / p}$.
For any monic $E \in \M_j$ and $x \in \Fq[T]$, we define the additive character modulo $E$ by
\[
e_E(x) \;:=\; \zeta_p^{\operatorname{Tr}_{\Fq/\mathbb F_p}([T^{-1}](x/E))},
\]
where $[T^{-1}](x/E) \in \Fq$ is the coefficient of $T^{-1}$ in the Laurent expansion of $x/E$ at $\infty$, and $\operatorname{Tr}_{\Fq/\mathbb F_p} : \Fq \to \mathbb F_p$ is the absolute trace.
Because $\operatorname{Tr}_{\Fq/\mathbb F_p}$ is nonzero (hence surjective onto $\mathbb F_p$, even when $p \mid a$ so that $\operatorname{Tr}_{\Fq/\mathbb F_p}(1) = 0$), the pairing $(x, y) \mapsto e_E(x y)$ on $\Fq[T]/(E)$ is non-degenerate.
Indeed, for any nonzero $x \in V_j$, we choose $c \in \Fq$ with $\operatorname{Tr}_{\Fq/\mathbb F_p}(c\,\operatorname{lc}(x)) \ne 0$ and put $y := c T^{j - 1 - \deg x}$; then $[T^{-1}](x y / E) = c\,\operatorname{lc}(x)$, so $e_E(x y) \ne 1$.
By the same argument, the annihilator of $V_s \subset \Fq[T]/(E)$ consists precisely of those $\eta \in V_j$ with $\deg \eta < j - s = b$.
Since $\M_s = T^s + V_s$, orthogonality of characters yields
\[
\#\bigl\{V \in \M_s : V \equiv -(h/C) D^{-1} \pmod E\bigr\}
\;=\; q^{-b} \sum_{\eta \in V_b} e_E(-\eta T^s)\, e_E\!\left(-\frac{\eta(h/C)}{D}\right).
\]
The zero frequency $\eta = 0$ contributes $q^{-b} = q^{s - j}$, which after normalizing by $q^{-n}$ again matches the ideal main term $|C|^{-1} q^{-i - j}$.

It remains to bound the contribution of each nonzero $\eta \in V_b \setminus \{0\}$ for each fixed $C \mid H$ with $\deg C = t \le t_0$.
Normalizing by $q^{-n} \cdot q^{-b} = q^{-i - j - t}$, the contribution of $(C, \eta)$ has modulus at most $|C|^{-1} \mathcal S(C, \eta)$, where
\begin{equation}
\label{eq:eta-avg}
\mathcal S(C, \eta) \;:=\; q^{-j} \sum_{\substack{E \in \M_j \\ \gcd(E, h) = 1}} \mu^2(E) \cdot q^{-i} \left|\sum_{\substack{D \in \M_i \\ \gcd(D, E h) = 1}} \mu(D)\, e_E\!\left(-\frac{\eta(h/C)}{D}\right)\right|.
\end{equation}
We decompose $\mu$ at degree $i$ via Heath-Brown's identity~\cite[Section~13.4]{IwaniecKowalski2004} at order $2$.
Setting $m := \mu \mathbf{1}_{\deg \le \lfloor i/2 \rfloor}$, the convolution $\delta - 1 * m$ vanishes on degrees at most $i/2$, so $\mu * (\delta - 1 * m)^2$ vanishes at degree $i$.
Hence
\[
\mu(D) \;=\; 2 m(D) - (m * m * 1)(D) \;=\; -(m * m * 1)(D) \qquad (\deg D = i).
\]
Expanding $D = D_1 D_2 Z$ with $\deg D_1, \deg D_2 \le \lfloor i/2 \rfloor$ and $Z$ unrestricted gives $O(n^2)$ degree triples $(d_1, d_2, v)$ summing to $i$.
Each triple satisfies either $v \ge \frac{3}{4} i$ or $v < \frac{3}{4} i$.
In the second case, every factor has degree less than $\frac{3}{4} i$ and the two smallest sum to at least $\frac{1}{4} i$, so grouping the three factors yields a bilinear product $D = U V$ with $u, v \in [\frac{1}{4} i, \frac{3}{4} i]$.
We treat the two cases in turn.

Suppose first that $v \ge \frac{3}{4} i$.
We fix $(d_1, d_2, v)$ and fix $U := D_1 D_2$ of degree $u = i - v$ with $\gcd(U, E h) = 1$, carrying weight $|\alpha(U)| \le \tau(U) = q^{o_q(n)}$.
In the inner sum over $Z \in \M_v$ with $\gcd(Z, E h) = 1$, we remove $\gcd(Z, h) = 1$ by M\"obius inversion:
\[
\sum_{\substack{Z \in \M_v \\ \gcd(Z, E h) = 1}} e_E\!\left(-\frac{\eta(h/C)}{U Z}\right)
\;=\; \sum_{\substack{S \mid H \\ \deg S \le v}} \mu(S) \sum_{\substack{W \in \M_{v - \deg S} \\ \gcd(W, E) = 1}} e_E\!\left(-\frac{\eta(h/C)}{U S W}\right).
\]
Since $\gcd(S, E) = 1$ for every $S \mid H$, we complete the sum over $W \in \M_{v - \deg S}$ modulo $E$ alone.
The monic box $\M_{v - \deg S}$ has discrete Fourier $\ell^1$-norm modulo $E$ at most $\max(1, q^{v - \deg S - j}) \le \max(1, q^{v - j})$, representing either one incomplete box or $q^{v - \deg S - j}$ full periods.
Because $E$ is squarefree, for each frequency $\alpha \in V_j$, the Chinese remainder theorem factors the completed sum into a product over primes $P \mid E$ of one-dimensional Kloosterman sums
\[
\operatorname{Kl}_P(\alpha_P, \beta_P) \;:=\; \sum_{\xi \in (\Fq[T]/(P))^\times} e_P\bigl(\alpha_P \xi + \beta_P \xi^{-1}\bigr).
\]
When $P \nmid \eta$, we have $\gcd(E, h U S) = 1$ and therefore $\beta_P \not\equiv 0 \pmod P$.
If $\alpha_P \not\equiv 0 \pmod P$, Weil's Kloosterman bound~\cite{Weil1948, Deligne1977} (see~\cite[Chapter~5]{LidlNiederreiter1997}) gives $|\operatorname{Kl}_P(\alpha_P, \beta_P)| \le 2 |P|^{1/2}$; if $\alpha_P \equiv 0 \pmod P$, then $\operatorname{Kl}_P(0, \beta_P) = -1$ has modulus $1 \le 2 |P|^{1/2}$.
When $P \mid \eta$, we use the trivial bound $|\operatorname{Kl}_P(\alpha_P, 0)| \le |P|$.
Multiplying over $P \mid E$ bounds every completed sum by $2^{\omega(E)} q^{j/2 + \deg\gcd(E, \eta)/2} \le 2^{\omega(E)} q^{(j + b)/2}$.
Summing over at most $\tau(H) = q^{o_q(n)}$ divisors $S \mid H$ and dividing by $q^v$ yields
\[
q^{-v} \max(1, q^{v - j})\, q^{(j + b)/2 + o_q(n)} \;=\; q^{j/2 + b/2 - \min(v, j) + o_q(n)}.
\]
Since $j \in [0.499 n, 0.501 n]$, $v \ge \frac{3}{4} i \ge 0.37425 n$, and $b \le 0.0024 n$, we have $\min(v, j) \ge 0.37425 n$.
Therefore,
\[
\frac{j}{2} + \frac{b}{2} - \min(v, j) \;\le\; 0.2505 n + 0.0012 n - 0.37425 n \;=\; -0.12255 n.
\]
Summing over all $q^b \le q^{0.0024 n}$ nonzero frequencies $\eta \in V_b$, we obtain a net exponent of at most
\[
-0.12255 n + 0.0024 n \;=\; -0.12015 n \;=\; -\frac{2403}{20000}\, n \;<\; -0.12 n.
\]

Suppose now that $D = U V$ with $u, v \in [\frac{1}{4} i, \frac{3}{4} i]$ and $u + v = i$.
We absorb $\gcd(U, h) = \gcd(V, h) = 1$ into the separated weights $\alpha(U)$ and $\beta(V)$, which satisfy $|\alpha(U)|, |\beta(V)| \le q^{o_q(n)}$.
For each fixed squarefree $E \in \M_j$ with $\gcd(E, h) = 1$ and fixed $\eta \in V_b \setminus \{0\}$, we set $R := E / \gcd(E, \eta)$ and $\eta_1 := \eta / \gcd(E, \eta)$.
Then $\gcd(\eta_1 (h/C), R) = 1$, and $e_E(-\eta(h/C)/(U V)) = e_R(-\eta_1 (h/C)/(U V))$.
Moreover,
\[
\deg R \;=\; j - \deg\gcd(E, \eta) \;\ge\; j - b \;\ge\; 0.499 n - 0.0024 n \;=\; 0.4966 n,
\]
whereas $v \le \frac{3}{4} i \le 0.37575 n$.
Thus
\[
\deg R - v \;\ge\; 0.4966 n - 0.37575 n \;=\; 0.12085 n \;=\; \frac{2417}{20000}\, n \;>\; 0,
\]
and hence the map $V \mapsto V^{-1} \bmod R$ is injective on $\{V \in \M_v : \gcd(V, R) = 1\}$.
Write
\[
T_E \;:=\; \sum_{\substack{U \in \M_u,\; V \in \M_v \\ \gcd(U V, E) = 1}} \alpha(U)\,\beta(V)\, e_R\!\left(-\frac{\eta_1 (h/C)}{U V}\right).
\]
Applying H\"older's inequality in $V$, we obtain
\[
|T_E|^4 \;\le\; \left(\sum_{V \in \M_v} |\beta(V)|^{4/3}\right)^3
\sum_{\substack{V \in \M_v \\ \gcd(V, R) = 1}} \left|\sum_{\substack{U \in \M_u \\ \gcd(U, E) = 1}} \alpha(U)\, e_R\!\left(-\frac{\eta_1 (h/C)}{U V}\right)\right|^4.
\]
By injectivity of $V \mapsto V^{-1} \bmod R$, we extend $V^{-1}$ to all residue classes $\xi \in \Fq[T]/(R)$ and expand the fourth power by orthogonality of $e_R$.
Because $-\eta_1 (h/C)$ is invertible modulo $R$, it cancels from the congruence, giving
\begin{align*}
\left(\frac{|T_E|}{q^i}\right)^4
&\;\le\; q^{j - v - 4u + o_q(n)}\,
\#\bigl\{(U_1, U_2, U_3, U_4) \in \M_u^4 : \\
&\qquad\qquad\qquad \gcd(U_r, R) = 1,\; U_1^{-1} + U_2^{-1} \equiv U_3^{-1} + U_4^{-1} \pmod R\bigr\},
\end{align*}
since $|R| \le |E| = q^j$ and $i = u + v$.

We split the quadruples $(U_1, U_2, U_3, U_4) \in \M_u^4$ according to whether $U_1^{-1} + U_2^{-1} = U_3^{-1} + U_4^{-1}$ holds in $\Fq(T)$.
If $U_1^{-1} + U_2^{-1} = 0$ in $\Fq(T)$, then $U_1 + U_2 = 0$; among monics of degree $u$, this forces $U_2 = U_1$ and $U_4 = U_3$ in characteristic $2$ (giving $q^{2u}$ solutions), and has no solutions in odd characteristic.
If instead $U_1^{-1} + U_2^{-1} = r_0 / s_0 \ne 0$ in reduced form (with $r_0, s_0 \in \Fq[T]$ nonzero and $\deg s_0 \le 2u$), then $U_3^{-1} + U_4^{-1} = r_0 / s_0$ rearranges to
\[
(r_0 U_3 - s_0)(r_0 U_4 - s_0) \;=\; s_0^2.
\]
Once $(U_1, U_2)$ is fixed, $r_0$ and $s_0$ are determined, and $s_0^2$ has at most $(q - 1)\tau(s_0^2) = q^{o_q(n)}$ factorizations in $\Fq[T]$, each fixing $(U_3, U_4)$ since $r_0 \ne 0$.
Therefore, at most $q^{2u + o_q(n)}$ quadruples satisfy the rational identity, contributing $q^{j - v - 2u + o_q(n)} = q^{j - i - u + o_q(n)}$ for every $E \in \M_j$.

For every remaining quadruple, the cleared numerator
\[
N(U_1, U_2, U_3, U_4) \;:=\; U_3 U_4(U_1 + U_2) - U_1 U_2(U_3 + U_4)
\]
is a nonzero polynomial of degree at most $3u \le 2n$.
The congruence modulo $R$ forces $R \mid N$, and since $E = R \gcd(E, \eta)$, we deduce $E \mid \eta N$.
Because $\eta N \ne 0$ has degree $O(n)$, each off-diagonal quadruple determines at most $\tau(\eta N) = q^{o_q(n)}$ possible moduli $E \in \M_j$.
Averaging over $E \in \M_j$ therefore bounds the off-diagonal contribution by
\[
q^{-j} \cdot q^{j - v - 4u + o_q(n)} \cdot q^{4u + o_q(n)} \;=\; q^{-v + o_q(n)}.
\]

Combining both parts and applying H\"older's inequality over $E \in \M_j$, we bound the balanced contribution to $\mathcal S(C, \eta)$ by $q^{\frac{1}{4}\max(j - i - u,\, -v) + o_q(n)}$.
Since $j - i \le 0.002 n$ and $u, v \ge \frac{1}{4} i \ge 0.12475 n$, we have
\[
\max(j - i - u,\, -v) \;\le\; 0.002 n - 0.12475 n \;=\; -0.12275 n,
\]
whose fourth root has exponent $-0.0306875 n$.
Summing over at most $q^{0.0024 n}$ nonzero frequencies $\eta \in V_b$ yields a net exponent of at most
\[
-0.0306875 n + 0.0024 n \;=\; -0.0282875 n \;=\; -\frac{2263}{80000}\, n \;<\; -0.028 n.
\]

Finally, summing both cases over $O(n^2)$ degree triples and over $C \mid H$ with $\deg C \le t_0$ (using $\sum_{C \mid H} |C|^{-1} \le q^{o_q(n)}$) bounds the nonzero-frequency error in the corner by $O_q(q^{-0.028 n})$.
This error is absorbed into $O_q(q^{-0.00035 n})$, proving~\eqref{eq:crt-corner}.
\end{proof}

\begin{remark}[Characteristic-$2$ versus odd-characteristic conventions]
\label{rem:char-conventions}
Propositions~\ref{prop:uniform-euler} and~\ref{prop:crt-corner} hold in every characteristic $p = \operatorname{char}(\Fq)$.
In characteristic $2$, the sign in~\eqref{eq:corner-cong} disappears ($-h = h$), the additive character simplifies to $e_E(x) = (-1)^{\operatorname{Tr}_{\Fq/\mathbb F_2}([T^{-1}](x/E))}$, and the zero-sum rational diagonal $U_1 + U_2 = 0$ contributes $q^{2u}$ pairs $U_1 = U_2$, $U_3 = U_4$.
In odd characteristic, the signs in~\eqref{eq:corner-cong} and in $(r_0 U_3 - s_0)(r_0 U_4 - s_0) = s_0^2$ are retained, while the zero-sum diagonal $U_1 + U_2 = 0$ is empty because monic polynomials of equal degree have leading sum $2 T^u \ne 0$.
\end{remark}

\section{The smooth half-edge collar and stratified decomposition}
\label{sec:smooth-collar}

We begin by constructing the smooth half-edge cutoff and recording its monotonicity, symmetry, and Gevrey-$G^2$ Fourier decay. Throughout Sections~\ref{sec:smooth-collar} and~\ref{sec:stratified-l2}, $q \ge 2$ is a fixed prime power of arbitrary parity, and all implied constants are independent of the shift $h \in \mathcal J_n(q)$ as $n \to \infty$. By enlarging implied constants if necessary, we assume throughout that $n$ is sufficiently large in terms of $q$ and the fixed collar width $\delta \in (0, 5 \cdot 10^{-5})$.

\subsection{The Gevrey-$G^2$ smooth collar}
\label{subsec:gevrey-collar}

Define the transition function $s : \mathbb{R} \to [0, 1]$ by
\begin{equation}
\label{eq:gevrey-transition}
s(x) \;:=\;
\begin{cases}
0, & x \le 0, \\
\dfrac{e^{-1/x}}{e^{-1/x} + e^{-1/(1-x)}}, & 0 < x < 1, \\
1, & x \ge 1.
\end{cases}
\end{equation}
From $s$, we form the odd compactly supported bump function $\psi \in C_c^\infty([-2, 2])$ by setting
\begin{equation}
\label{eq:odd-bump}
\psi(u) \;:=\; -u\, s(2 - |u|) \qquad (u \in \mathbb{R}).
\end{equation}
For each fixed $\delta \in (0, 5 \cdot 10^{-5})$, we define the smooth collar weight $h_\delta$ and the complementary low-degree weight $w_{\mathrm{lo}}^{\mathrm{sm}}$ by
\begin{equation}
\label{eq:smooth-weights}
h_\delta(t) \;:=\; \delta\,\psi\!\left(\frac{t - 1/2}{\delta}\right), \qquad w_{\mathrm{lo}}^{\mathrm{sm}}(t) \;:=\; \bigl((1/2 - t) - h_\delta(t)\bigr)\mathbf{1}_{t \le 1/2}.
\end{equation}
Recall the normalized von Mangoldt function $L(F) := \Lambda(F)/n$ on $\M_n$ and the divisor sums
\[
M_d(F) \;:=\; \sum_{\substack{D \mid F \\ \deg D = d}} \mu(D), \qquad \Gamma_e(F) \;:=\; \sum_{\substack{E \mid F \\ \deg E = e}} \mu(F/E),
\]
where divisors run over monic polynomials in $\Fq[T]$. Associated to the weights~\eqref{eq:smooth-weights}, we set
\begin{align*}
M_{\mathrm{lo}}^{\mathrm{sm}}(F) &\;:=\; \sum_{D \mid F} w_{\mathrm{lo}}^{\mathrm{sm}}\!\left(\frac{\deg D}{n}\right)\mu(D), \qquad
\Gamma_{\mathrm{lo}}^{\mathrm{sm}}(F) \;:=\; \sum_{E \mid F} w_{\mathrm{lo}}^{\mathrm{sm}}\!\left(\frac{\deg E}{n}\right)\mu(F/E), \\
H_\delta^{\mathrm{sm}}(F) &\;:=\; \sum_{D \mid F} h_\delta\!\left(\frac{\deg D}{n}\right)\mu(D), \qquad
L_{\mathrm{lo}}^{\mathrm{sm}}(F) \;:=\; M_{\mathrm{lo}}^{\mathrm{sm}}(F) - \Gamma_{\mathrm{lo}}^{\mathrm{sm}}(F).
\end{align*}
For any function $v : [0, \infty) \to \mathbb{R}$, we write $\Delta v(i) := v(i/n) - v((i+1)/n)$ for its discrete forward difference at scale $1/n$, and we use the Fourier transform convention $\widehat{\psi}(\xi) := \int_{-\infty}^{\infty} \psi(u) e^{-2\pi i \xi u}\, du$.

The next lemma gathers the analytic properties of $\psi$, $h_\delta$, and $w_{\mathrm{lo}}^{\mathrm{sm}}$ needed for both the outer-shell summation by parts and the stratified $L^2$ bound of Section~\ref{sec:stratified-l2}.

\begin{lemma}[Properties of the smooth collar weights]
\label{lem:gevrey-collar}
Let $0 < \delta < 5 \cdot 10^{-5}$ and $n \ge 1$.
\begin{enumerate}
\item The weight $w_{\mathrm{lo}}^{\mathrm{sm}}$ lies in $C^\infty([0, \infty))$, equals $\frac{1}{2} - t$ on $[0, \frac{1}{2} - 2\delta]$, vanishes identically on $[\frac{1}{2} - \delta, \infty)$, and satisfies $0 \le w_{\mathrm{lo}}^{\mathrm{sm}}(t) \le \frac{1}{2} - t \le \frac{1}{2}$ for all $t \in [0, \frac{1}{2}]$.
\item For every $t \in [0, 1]$, we have $w_{\mathrm{lo}}^{\mathrm{sm}}(t) - w_{\mathrm{lo}}^{\mathrm{sm}}(1-t) + h_\delta(t) = \frac{1}{2} - t$. Consequently, for every monic polynomial $F \in \M_n$,
\begin{equation}
\label{eq:smooth-mangoldt-id}
L(F) \;=\; M_{\mathrm{lo}}^{\mathrm{sm}}(F) - \Gamma_{\mathrm{lo}}^{\mathrm{sm}}(F) + H_\delta^{\mathrm{sm}}(F) \;=\; L_{\mathrm{lo}}^{\mathrm{sm}}(F) + H_\delta^{\mathrm{sm}}(F).
\end{equation}
Moreover, if $F \in \M_n$ is squarefree, then
\[
H_\delta^{\mathrm{sm}}(F) \;=\; \frac{1 - \mu(F)}{2}\, H_\delta^{\mathrm{sm}}(F).
\]
In particular, $H_\delta^{\mathrm{sm}}(F) = 0$ whenever $F$ is squarefree with an even number of irreducible factors.
\item The discrete differences of $w_{\mathrm{lo}}^{\mathrm{sm}}$ satisfy $\Delta w_{\mathrm{lo}}^{\mathrm{sm}}(i) = \frac{1}{n}$ for all integers $0 \le i \le \lfloor (\frac{1}{2} - 2\delta)n \rfloor - 1$, and
\begin{equation}
\label{eq:strict-monotonicity}
0 \;\le\; n\,\Delta w_{\mathrm{lo}}^{\mathrm{sm}}(i) \;<\; 4 \qquad \text{for all } i \ge 0.
\end{equation}
\item The bump $\psi$ lies in the Gevrey class $G^2(\mathbb{R})$ (see~\cite{Rodino1993}), and its Fourier transform satisfies
\begin{equation}
\label{eq:gevrey-fourier}
\bigl|\widehat{\psi}(\xi)\bigr| \;\le\; C_\psi\, e^{-c_1 |\xi|^{1/2}} \qquad (\xi \in \mathbb{R})
\end{equation}
with absolute constants $C_\psi := 120 e^2$ and $c_1 := e^{-1}\sqrt{2\pi/5} > 0.41$.
\end{enumerate}
\end{lemma}

\begin{proof}
The first assertion follows directly from~\eqref{eq:gevrey-transition}--\eqref{eq:smooth-weights}. Indeed, for $t \le \frac{1}{2}$ we set $x := 2 - (\frac{1}{2} - t)/\delta$, so that
\begin{equation}
\label{eq:wlo-transition}
w_{\mathrm{lo}}^{\mathrm{sm}}(t) \;=\; \left(\frac{1}{2} - t\right)\bigl(1 - s(x)\bigr).
\end{equation}
When $t \le \frac{1}{2} - 2\delta$ we have $x \le 0$ and $s(x) = 0$, whereas when $\frac{1}{2} - \delta \le t \le \frac{1}{2}$ we have $x \ge 1$ and $s(x) = 1$. Since $0 \le s(x) \le 1$ everywhere and all derivatives of $s$ vanish at $0$ and $1$, $w_{\mathrm{lo}}^{\mathrm{sm}}$ is smooth on $[0, \infty)$ and satisfies $0 \le w_{\mathrm{lo}}^{\mathrm{sm}}(t) \le \frac{1}{2} - t$.

For the second assertion, the pointwise identity is immediate from~\eqref{eq:smooth-weights} when $t \le \frac{1}{2}$ (where $w_{\mathrm{lo}}^{\mathrm{sm}}(1-t) = 0$ for $t < \frac{1}{2}$ and all terms vanish at $t = \frac{1}{2}$). For $t > \frac{1}{2}$, we have $w_{\mathrm{lo}}^{\mathrm{sm}}(t) = 0$ and $h_\delta(1 - t) = -h_\delta(t)$ because $\psi$ is odd, hence
\[
-w_{\mathrm{lo}}^{\mathrm{sm}}(1-t) + h_\delta(t) \;=\; -\bigl((t - 1/2) - h_\delta(1-t)\bigr) + h_\delta(t) \;=\; \frac{1}{2} - t.
\]
Multiplying by $\mu(D)$ and summing over monic divisors $D \mid F$ gives~\eqref{eq:smooth-mangoldt-id}, since $\sum_{D \mid F} (\frac{1}{2} - \frac{\deg D}{n})\mu(D) = \Lambda(F)/n$ for every $F \in \M_n$ and the substitution $E = F/D$ maps $\sum_{D \mid F} w_{\mathrm{lo}}^{\mathrm{sm}}(1 - \frac{\deg D}{n})\mu(D)$ identically to $\Gamma_{\mathrm{lo}}^{\mathrm{sm}}(F)$ whether or not $F$ is squarefree. When $F$ is squarefree, pairing $D$ with $F/D$ yields $\mu(F/D) = \mu(F)\mu(D)$ and $h_\delta(1 - \frac{\deg D}{n}) = -h_\delta(\frac{\deg D}{n})$, so $H_\delta^{\mathrm{sm}}(F) = -\mu(F) H_\delta^{\mathrm{sm}}(F)$.

For the third assertion, the formula $\Delta w_{\mathrm{lo}}^{\mathrm{sm}}(i) = 1/n$ on $0 \le i \le \lfloor (\frac{1}{2} - 2\delta)n \rfloor - 1$ follows from the first part. By the mean value theorem, \eqref{eq:strict-monotonicity} follows once we show that $0 \le -(w_{\mathrm{lo}}^{\mathrm{sm}})'(t) < 4$ for all $t \ge 0$. Outside $(\frac{1}{2} - 2\delta, \frac{1}{2} - \delta)$ the derivative is either $-1$ or $0$. On $(\frac{1}{2} - 2\delta, \frac{1}{2} - \delta)$, we write $x = 2 - (\frac{1}{2} - t)/\delta \in (0, 1)$, so $dx/dt = 1/\delta$ and $\frac{1}{2} - t = \delta(2 - x)$. Differentiating~\eqref{eq:wlo-transition} gives
\[
-(w_{\mathrm{lo}}^{\mathrm{sm}})'(t) \;=\; \bigl(1 - s(x)\bigr) + (2 - x)\, s'(x).
\]
We put $v := 1 - 2x \in (-1, 1)$ and $u := \frac{2v}{1 - v^2}$. Then $s(x) = (1 + e^{2u})^{-1}$, so $1 - s(x) = (1 + e^{-2u})^{-1}$ and
\[
s'(x) \;=\; s(x)\bigl(1 - s(x)\bigr)\left(\frac{1}{x^2} + \frac{1}{(1-x)^2}\right) \;=\; \frac{2(1+v^2)}{(1-v^2)^2 \cosh^2 u} \;>\; 0.
\]
Thus $-(w_{\mathrm{lo}}^{\mathrm{sm}})'(t) > 0$. Since $\cosh^2 u \ge 1 + u^2$, we have $(1 - v^2)^2 \cosh^2 u \ge (1 - v^2)^2 + 4v^2 = (1 + v^2)^2$, whence $s'(x) \le \frac{2}{1 + v^2}$ and $(2 - x) s'(x) \le \frac{3 + v}{1 + v^2}$. If $v \le 0$, then $1 - s(x) \le \frac{1}{2}$ and $\frac{3+v}{1+v^2} \le 3$, giving sum at most $\frac{7}{2} < 4$. If $v \ge \frac{1}{3}$, then $3 + v \le 3(1 + v^2)$, so $(1 - s(x)) + \frac{3+v}{1+v^2} < 1 + 3 = 4$. Finally, if $0 < v < \frac{1}{3}$, then $u < \frac{3}{4}$ and $e^{2u} < e^{3/2} < 5$, whence $1 - s(x) < \frac{5}{6}$. Meanwhile,
\[
\frac{3 + v}{1 + v^2} \;=\; 3 + \frac{v(1 - 3v)}{1 + v^2} \;\le\; 3 + \frac{1}{12} \;=\; \frac{37}{12},
\]
and thus the sum is less than $\frac{5}{6} + \frac{37}{12} = \frac{47}{12} < 4$.

For the final assertion, we apply Cauchy's integral formula to the holomorphic extension $s(z) = e^{-1/z}/(e^{-1/z} + e^{-1/(1-z)})$. Fix $x \in (0, \frac{1}{2}]$ and consider the closed disk $|z - x| \le x/16$. On this disk, we have $\operatorname{Re}(z) \ge \frac{15}{16} x$ and $|z| \le \frac{17}{16} x$, so
\[
\operatorname{Re}\!\left(\frac{1}{z}\right) \;\ge\; \frac{15/16}{(17/16)^2 x} \;=\; \frac{240}{289 x} \;>\; \frac{4}{5 x}, \qquad \bigl|e^{-1/z}\bigr| \;\le\; e^{-4/(5x)}.
\]
We verify that the denominator satisfies $|e^{-1/z} + e^{-1/(1-z)}| > 0.1$ on this disk. When $x \le \frac{1}{8}$, we have $|e^{-1/z}| \le e^{-32/5} < 0.002$, whereas $|(1-z)^{-1} - (1-x)^{-1}| \le \frac{x/16}{(7/8 - 1/128)(7/8)} < 0.02$ implies $|e^{-1/(1-z)}| \ge e^{-8/7 - 0.02} > 0.31$, giving modulus exceeding $0.30$. When $\frac{1}{8} < x \le \frac{1}{2}$, we have $|\operatorname{Im}(1/z)| \le \frac{x/16}{(15x/16)^2} < \frac{128}{225} < \frac{\pi}{3}$, so $\operatorname{Re}(e^{-1/z}) > 0$. In the same range, $|(1-z)^{-1} - (1-x)^{-1}| \le \frac{1/32}{(15/32)(1/2)} = \frac{2}{15} < \frac{\pi}{3}$, so $\operatorname{Re}(e^{-1/(1-z)}) \ge e^{-2 - 2/15}\cos(2/15) > 0.11$. By Cauchy's estimate on $|z - x| = x/16$, every integer $k \ge 0$ satisfies
\[
\bigl|s^{(k)}(x)\bigr| \;\le\; \frac{k!}{(x/16)^k} \cdot \frac{e^{-4/(5x)}}{0.1} \;=\; 10 \cdot 16^k k!\, x^{-k} e^{-4/(5x)} \;\le\; 10 \cdot 20^k (k!)^2,
\]
where the last inequality uses $\sup_{t > 0} t^k e^{-4t/5} = (\frac{5k}{4e})^k \le (\frac{5}{4})^k k!$. By the reflection $s(x) = 1 - s(1-x)$, the same derivative bound holds for all $x \in \mathbb{R}$. Differentiating $\psi(u) = -u\,s(2 - u)$ on $(1, 2)$ and using oddness then yields $|\psi^{(k)}(u)| \le 30 \cdot 20^k (k!)^2$ for all $u \in \mathbb{R}$ and $k \ge 0$. Integrating by parts $k$ times on $[-2, 2]$ gives, for every $\xi \ne 0$,
\[
\bigl|\widehat{\psi}(\xi)\bigr| \;\le\; \frac{4}{(2\pi |\xi|)^k} \sup_{|u| \le 2} \bigl|\psi^{(k)}(u)\bigr| \;\le\; 120 \left(\frac{10 k^2}{\pi |\xi|}\right)^k,
\]
using $k! \le k^k$. Choosing $k := \lfloor (\frac{\pi |\xi|}{10 e^2})^{1/2} \rfloor \ge 0$ makes $\frac{10 k^2}{\pi |\xi|} \le e^{-2}$ when $k \ge 1$. Hence $|\widehat{\psi}(\xi)| \le 120 e^{-2k} \le 120 e^2 e^{-c_1 |\xi|^{1/2}}$ for all $\xi \in \mathbb{R}$, including the range $k = 0$ where $|\widehat{\psi}(\xi)| \le \int_{-2}^2 |\psi(u)|\, du \le 4 < 120$.
\end{proof}

\begin{remark}[Sharp versus smooth cutoff in $L^2$]
\label{rem:sharp-vs-smooth}
The smoothing in~\eqref{eq:smooth-weights} is essential to control the half-edge collar in $L^1$ or $L^2$. Consider the unshifted second moment of $\sum_{d=0}^{n_0} v_d M_d(F)$ for $n_0 := \lfloor n/2 \rfloor$ and a real sequence $(v_d)_{0 \le d \le n_0}$. Since $d + e \le n$, the monic Euler product gives $\E[M_d M_e] = [x^d y^e]\frac{(1-x)(1-y)}{1-xy} A_2(x, y)$ with $A_2(1, 1) = 1$, whose leading quadratic form telescopes identically as
\[
\sum_{0 \le d, e \le n_0} v_d v_e\, [x^d y^e]\frac{(1-x)(1-y)}{1-xy} \;=\; \sum_{k=0}^{n_0 - 1} (v_k - v_{k+1})^2 + v_{n_0}^2.
\]
For the sharp cutoff $v_k^{\mathrm{sharp}} := (\frac{1}{2} - \frac{k}{n})\mathbf{1}_{(\frac{1}{2}-\delta)n \le k \le n_0}$, the jump discontinuity of height $\delta$ at $k = \lceil(\frac{1}{2} - \delta)n\rceil$ forces this quadratic form to equal $\delta^2 + O(\delta/n)$, so the sharp collar $H_\delta^{\mathrm{sharp}}$ has $\E[(H_\delta^{\mathrm{sharp}})^2] = \Theta_q(\delta^2)$ with no $1/n$ decay. Consequently, $n^2\,\E[J_h |H_\delta^{\mathrm{sharp}}(F)|\,|\Gamma_g(F+h)|]$ grows linearly with $n$ and cannot be bounded by absolute values. By contrast, the smooth cutoff $h_\delta$ removes the jump while keeping $|h_\delta'(t)| = O_\psi(1)$ on support width $4\delta$, which drops $\E[(H_\delta^{\mathrm{sm}})^2]$ by a full factor of $n$ to $\Theta_{q,\psi}(\delta/n)$. In the stratified $L^2$ argument of Section~\ref{sec:stratified-l2}, the pointwise $L^2$ norm $\frac{1}{n}\sum_{m \in \mathbb{Z}} |h_\delta(m/n)|^2 \asymp_\psi \delta^3$ scales like the width $\delta$ times the squared amplitude $\delta^2$, and Lemma~\ref{lem:linear-factor} supplies the extra factor $1/n$, giving an $L^2$ energy of order $\delta^3/n$.
\end{remark}

\subsection{Smooth outer-shell decomposition and fixed-splice reduction}
\label{subsec:outer-shell}

We now reduce the evaluation of $\E[J_h(F) L(F) L(F+h)]$ to the compact signed box $\E[J_h(F)\Gamma_{\mathrm{lo}}^{\mathrm{sm}}(F)\Gamma_{\mathrm{lo}}^{\mathrm{sm}}(F+h)]$ and a single smooth-collar absolute moment. Fix once and for all a smooth splice function $g \in C_c^\infty((-1, 0.4993))$, independent of $\delta$, $h$, and $n$, by setting
\begin{equation}
\label{eq:fixed-splice}
g(t) \;:=\; \left(\frac{1}{2} - t\right) s(t + 1)\, s\!\left(\frac{0.4993 - t}{0.0002}\right) \qquad (t \in \mathbb{R}),
\end{equation}
where $s$ is the Gevrey transition~\eqref{eq:gevrey-transition}. Notice that $g(t) = \frac{1}{2} - t$ for all $t \in [0, 0.4991]$ and $g(t) = 0$ for all $t \notin (-1, 0.4993)$. Extending $g$ smoothly to $t < 0$ ensures that the reflected function
\begin{equation}
\label{eq:reflected-splice}
f(u) \;:=\; g(1 - u) \;\in\; C_c^\infty\bigl((0.5007, 2)\bigr)
\end{equation}
is smooth and compactly supported on $\mathbb{R}$, so its Fourier transform $\widehat{f}$ belongs to the Schwartz class. For any weight $v : [0, 1] \to \mathbb{R}$, we write $M_v(Y) := \sum_{D \mid Y} v(\frac{\deg D}{n})\mu(D)$ and $\Gamma_v(Y) := \sum_{E \mid Y} v(\frac{\deg E}{n})\mu(Y/E) = \sum_{D \mid Y} v(1 - \frac{\deg D}{n})\mu(D)$. In particular, with $w(t) := (\frac{1}{2} - t)\mathbf{1}_{t \le 1/2}$ we have $L(Y) = M_w(Y) - \Gamma_w(Y)$, and splitting $w = g + (w - g)$ on $[0, 1]$ gives
\begin{equation}
\label{eq:splice-split}
L(Y) \;=\; M_g(Y) - \Gamma_g(Y) + M_{w-g}(Y) - \Gamma_{w-g}(Y) \qquad (Y \in \M_n),
\end{equation}
where $w - g$ is supported on $[0.4991, 0.5]$.

We align the Chinese remainder truncation parameter from Section~\ref{sec:prelim} at
\[
t_0 \;:=\; \lfloor 0.0004 n \rfloor,
\]
so that both the CRT truncation error and the reciprocal-energy corner estimate on $[0.499 n, 0.501 n]^2$ hold with error $O_q(q^{-0.00035 n})$ for all $h \in \mathcal J_n(q)$ (Proposition~\ref{prop:crt-corner}).

\begin{proposition}[Smooth outer-shell reduction]
\label{prop:outer-shell}
Fix a prime power $q \ge 2$ and $\delta \in (0, 5 \cdot 10^{-5})$. For all sufficiently large $n \ge n_0(q, \delta)$ and all $h \in \mathcal J_n(q)$,
\begin{align}
\label{eq:outer-shell-reduction}
\E\bigl[J_h(F) L(F) L(F+h)\bigr] \;=\;& \frac{\mathfrak S_q(h)}{n^2} + \E\bigl[J_h(F)\Gamma_{\mathrm{lo}}^{\mathrm{sm}}(F)\Gamma_{\mathrm{lo}}^{\mathrm{sm}}(F+h)\bigr] \nonumber \\
&- \E\bigl[J_h(F) H_\delta^{\mathrm{sm}}(F) \Gamma_g(F+h)\bigr] - \E\bigl[J_{-h}(F) H_\delta^{\mathrm{sm}}(F) \Gamma_g(F-h)\bigr] \nonumber \\
&+ O_{q, g, \psi}\!\left(q^{-\delta n}\right).
\end{align}
\end{proposition}

\begin{proof}
Using the identity $L = L_{\mathrm{lo}}^{\mathrm{sm}} + H_\delta^{\mathrm{sm}}$ from~\eqref{eq:smooth-mangoldt-id}, we expand
\begin{align*}
L(F) L(F+h) \;=\;& L_{\mathrm{lo}}^{\mathrm{sm}}(F) L_{\mathrm{lo}}^{\mathrm{sm}}(F+h) + H_\delta^{\mathrm{sm}}(F) L(F+h) \\
&+ L(F) H_\delta^{\mathrm{sm}}(F+h) - H_\delta^{\mathrm{sm}}(F) H_\delta^{\mathrm{sm}}(F+h).
\end{align*}
Since $\deg h < n$, the map $G = F + h$ is a bijection on $\M_n$ satisfying $J_h(G - h) = J_{-h}(G)$ and $-h \in \mathcal J_n(q)$. Thus
\[
\E\bigl[J_h(F) L(F) H_\delta^{\mathrm{sm}}(F+h)\bigr] \;=\; \E\bigl[J_{-h}(G) H_\delta^{\mathrm{sm}}(G) L(G - h)\bigr].
\]
We evaluate the outer-shell channels of $L_{\mathrm{lo}}^{\mathrm{sm}}(F) L_{\mathrm{lo}}^{\mathrm{sm}}(F+h)$ and the collar terms in turn.

We first consider $\E[J_h(F) M_{\mathrm{lo}}^{\mathrm{sm}}(F) M_{\mathrm{lo}}^{\mathrm{sm}}(F+h)]$. Every pair $(i, j)$ in its support satisfies $i, j < (\frac{1}{2} - \delta)n$. Whenever $i + j + t_0 > n$, we have $i > n - j - t_0 > 0.4996 n > 0.499 n$ and likewise $j > 0.499 n$, so $(i, j)$ lies in the corner $[0.499 n, 0.501 n]^2$. Summing the per-pair error from Proposition~\ref{prop:crt-corner} over all $O(n^2)$ pairs $(i, j)$ shows that both the corner pairs and the CRT truncation errors on $i + j + t_0 \le n$ contribute $O_q(n^2 q^{-0.00035 n})$. On $i + j + t_0 \le n$, the CRT main term replaces $\E[J_h(F) M_i(F) M_j(F+h)]$ by $[z^i v^j](1 - z)(1 - v) A_h(z, v)$, where $A_h(1, 1) = \mathfrak S_q(h)$ and $|[z^i v^j] A_h(z, v)| \ll_q q^{-(i+j)/4 + o_q(n)}$ (Proposition~\ref{prop:uniform-euler}). Writing $a_{i, j} := [z^i v^j] A_h(z, v)$ and applying two-dimensional summation by parts yields
\[
\sum_{i, j \ge 0} w_{\mathrm{lo}}^{\mathrm{sm}}\!\left(\frac{i}{n}\right) w_{\mathrm{lo}}^{\mathrm{sm}}\!\left(\frac{j}{n}\right) [z^i v^j]\bigl((1 - z)(1 - v) A_h(z, v)\bigr) \;=\; \sum_{i, j \ge 0} \Delta w_{\mathrm{lo}}^{\mathrm{sm}}(i)\,\Delta w_{\mathrm{lo}}^{\mathrm{sm}}(j)\, a_{i, j}.
\]
By Lemma~\ref{lem:gevrey-collar}, we have $\Delta w_{\mathrm{lo}}^{\mathrm{sm}}(i) = 1/n$ identically for $0 \le i \le K_{\mathrm{lin}} := \lfloor (\frac{1}{2} - 2\delta)n \rfloor - 1$, while $0 \le \Delta w_{\mathrm{lo}}^{\mathrm{sm}}(i) < 4/n$ for all $i \ge 0$. Since $\max(i, j) > K_{\mathrm{lin}} \ge 0.4998 n - 2$ implies $|a_{i, j}| \ll_q q^{-0.12 n}$, we obtain
\begin{equation}
\label{eq:ch1-eval}
\E\bigl[J_h(F) M_{\mathrm{lo}}^{\mathrm{sm}}(F) M_{\mathrm{lo}}^{\mathrm{sm}}(F+h)\bigr] \;=\; \frac{\mathfrak S_q(h)}{n^2} + O_q\!\left(n^2 q^{-0.00035 n}\right).
\end{equation}

We next consider $\E[J_h(F) M_{\mathrm{lo}}^{\mathrm{sm}}(F) L(F+h)]$. Every divisor $D \mid F$ contributing to $M_{\mathrm{lo}}^{\mathrm{sm}}(F)$ has degree $d < (\frac{1}{2} - \delta)n$ and is coprime to $h$ on the support of $J_h(F)$. Applying Lemma~\ref{lem:weil-ap} to each such $D$ and summing the error term $O_q(\frac{d+1}{n} q^{-n/2} + q^{-n})$ over all monic squarefree $D$ of degree $d < (\frac{1}{2} - \delta)n$ (weighted by $0 \le w_{\mathrm{lo}}^{\mathrm{sm}}(d/n) \le \frac{1}{2}$) gives $O_q(q^{-\delta n})$. For the main term, the coefficients $b_d := \sum_{\deg D = d,\, (D, h) = 1} \mu(D)/\phi(D)$ have generating function $\sum_{d \ge 0} b_d z^d = (1 - z) B_h(z)$ with $B_h(1) = \mathfrak S_q(h)$ and $|[z^d] B_h(z)| \ll_q q^{-d/4 + o_q(n)}$ (Proposition~\ref{prop:uniform-euler}). One-dimensional summation by parts and Lemma~\ref{lem:gevrey-collar} therefore yield
\begin{equation}
\label{eq:ch2-eval}
\E\bigl[J_h(F) M_{\mathrm{lo}}^{\mathrm{sm}}(F) L(F+h)\bigr] \;=\; \frac{1}{n}\sum_{d \ge 0} \Delta w_{\mathrm{lo}}^{\mathrm{sm}}(d)\,[z^d] B_h(z) + O_q\!\left(q^{-\delta n}\right) \;=\; \frac{\mathfrak S_q(h)}{n^2} + O_q\!\left(q^{-\delta n}\right).
\end{equation}

To evaluate $\E[J_h(F) M_{\mathrm{lo}}^{\mathrm{sm}}(F)\Gamma_{\mathrm{lo}}^{\mathrm{sm}}(F+h)]$, we substitute $\Gamma_{\mathrm{lo}}^{\mathrm{sm}}(F+h) = M_{\mathrm{lo}}^{\mathrm{sm}}(F+h) - L(F+h) + H_\delta^{\mathrm{sm}}(F+h)$ from~\eqref{eq:smooth-mangoldt-id}. By~\eqref{eq:ch1-eval} and~\eqref{eq:ch2-eval}, the first two terms cancel up to $O_q(q^{-\delta n})$ (since $\delta < 5 \cdot 10^{-5} < 0.00035$), leaving $\E[J_h(F) M_{\mathrm{lo}}^{\mathrm{sm}}(F) H_\delta^{\mathrm{sm}}(F+h)]$. In this remainder, we have $i < (\frac{1}{2} - \delta)n$ and $j \in [(\frac{1}{2} - 2\delta)n, (\frac{1}{2} + 2\delta)n] \subset [0.4999 n, 0.5001 n]$. If $i + j + t_0 > n$, then $i > (1 - 0.5001 - 0.0004)n = 0.4995 n > 0.499 n$, so $(i, j)$ falls inside the corner $[0.499 n, 0.501 n]^2$; summing Proposition~\ref{prop:crt-corner} over all $O(n^2)$ pairs gives $O_q(n^2 q^{-0.00035 n})$. On the CRT range $i + j + t_0 \le n$, two-dimensional summation by parts produces $\sum_{i, j \ge 0} \Delta w_{\mathrm{lo}}^{\mathrm{sm}}(i)\,\Delta h_\delta(j)\, a_{i, j}$. Because $h_\delta(t)$ vanishes for $t \le \frac{1}{2} - 2\delta$, we have $\Delta h_\delta(j) = 0$ whenever $j < 0.4999 n - 1$, while $|\Delta h_\delta(j)| \ll_\psi 1/n$ everywhere. Hence there is no main term and the CRT sum is $O_{q,\psi}(q^{-0.12 n})$. Consequently,
\[
\E\bigl[J_h(F) M_{\mathrm{lo}}^{\mathrm{sm}}(F) \Gamma_{\mathrm{lo}}^{\mathrm{sm}}(F+h)\bigr] \;=\; O_{q,\psi}\!\left(q^{-\delta n}\right),
\]
and the same estimate holds for $\E[J_h(F)\Gamma_{\mathrm{lo}}^{\mathrm{sm}}(F) M_{\mathrm{lo}}^{\mathrm{sm}}(F+h)]$ after substituting $G = F + h$ and applying the bound to $-h \in \mathcal J_n(q)$.

It remains to treat the collar terms. For $\E[J_h(F) H_\delta^{\mathrm{sm}}(F) H_\delta^{\mathrm{sm}}(F+h)]$, every pair $(i, j)$ in its support satisfies $i, j \in [0.4999 n, 0.5001 n] \subset [0.499 n, 0.501 n]$, so summing Proposition~\ref{prop:crt-corner} over all $O(n^2)$ pairs gives $O_{q,\psi}(n^2 q^{-0.00035 n})$. For $\E[J_h(F) H_\delta^{\mathrm{sm}}(F) L(F+h)]$, we insert the splice decomposition~\eqref{eq:splice-split} at $Y = F + h$. In $\E[J_h(F) H_\delta^{\mathrm{sm}}(F) M_g(F+h)]$, every index pair satisfies $i \le (\frac{1}{2} + 2\delta)n < 0.5001 n$ and $j \le 0.4993 n$. Since $t_0 \le 0.0004 n$, we have
\[
i + j + t_0 \;<\; (0.5001 + 0.4993 + 0.0004)n \;=\; 0.9998 n \;<\; n,
\]
leaving a CRT margin exceeding $0.0002 n$. Hence the CRT truncation applies to every pair $(i, j)$, and two-dimensional summation by parts against $\Delta h_\delta(i)\,\Delta g(j)$ yields $O_{q,g,\psi}(n^2 q^{-0.00035 n})$ because $\Delta h_\delta(i) = 0$ for $i < 0.4999 n - 1$. In $\E[J_h(F) H_\delta^{\mathrm{sm}}(F) M_{w-g}(F+h)]$, the indices lie in $[0.4999 n, 0.5001 n] \times [0.4991 n, 0.5 n]$. In $\E[J_h(F) H_\delta^{\mathrm{sm}}(F) \Gamma_{w-g}(F+h)]$, rewriting $\Gamma_{w-g}(F+h) = \sum_{D \mid F+h} (w - g)(1 - \frac{\deg D}{n})\mu(D)$ places the divisor degree $j = \deg D$ in $[0.5 n, 0.5009 n]$. Both expectations therefore lie inside the corner $[0.499 n, 0.501 n]^2$ and contribute $O_{q,g,\psi}(n^2 q^{-0.00035 n})$. Applying the same argument to $\E[J_{-h}(G) H_\delta^{\mathrm{sm}}(G) L(G - h)]$ and noting $n^2 q^{-0.00035 n} \ll_{q,\delta} q^{-\delta n}$ for $n \ge n_0(q, \delta)$ (as $\delta < 5 \cdot 10^{-5} < 0.00035$) completes the proof of~\eqref{eq:outer-shell-reduction}.
\end{proof}

\subsection{Smooth-rough factorization and the smooth-dominant regime}
\label{subsec:case2}

In view of Proposition~\ref{prop:outer-shell}, our core task is to bound
\begin{equation}
\label{eq:collar-target}
\mathcal C(n, h; \delta) \;:=\; \E_{F \in \M_n}\!\Bigl[J_h(F)\,\bigl|H_\delta^{\mathrm{sm}}(F)\bigr|\,\bigl|\Gamma_g(F+h)\bigr|\Bigr]
\end{equation}
for all $h \in \mathcal J_n(q)$. We set the smoothness threshold $y := \delta n$. Every monic polynomial $F \in \M_n$ factors uniquely as $F = U_{\mathrm{sm}} U_{\mathrm{rg}}$, where every irreducible divisor of $U_{\mathrm{sm}}$ has degree less than $y$ and every irreducible divisor of $U_{\mathrm{rg}}$ has degree at least $y$. Denote by $\operatorname{sfh}(F) := \prod_{P^a \parallel F,\, a \ge 2} P^a$ the squarefull part of $F$, and define the exceptional set
\[
\mathcal E_{\mathrm{exc}} \;:=\; \bigl\{F \in \M_n : \exists P \in \mathcal P,\ \deg P \ge y,\ P^2 \mid F\bigr\} \;\cup\; \bigl\{F \in \M_n : \deg(\operatorname{sfh}(F)) > y\bigr\}.
\]
We discard $\mathcal E_{\mathrm{exc}}$ at exponential cost in $\delta n$. Indeed, the first subset has density at most $\sum_{d \ge y} \sum_{P \in \mathcal P_d} q^{-2d} \le \sum_{d \ge y} q^{-d} \ll_q q^{-y}$. For the second subset, every squarefull monic polynomial $S$ of degree $s$ factors uniquely as $S = A^2 B^3$ with $B$ squarefree, so there are at most $\sum_{0 \le b \le s/3} q^{(s-b)/2} \ll_q q^{s/2}$ squarefull monics of degree $s$, giving density
\[
q^{-n}\,\#\bigl\{F \in \M_n : \deg(\operatorname{sfh}(F)) > y\bigr\} \;\ll_q\; \sum_{s > y} q^{-s/2} \;\ll_q\; q^{-y/2}.
\]
Since $|h_\delta(t)| < 1$ and $|g(t)| \le \frac{1}{2}$ on $[0, 1]$, we have $|H_\delta^{\mathrm{sm}}(F)| \le \tau(F)$ and $|\Gamma_g(F+h)| \le \tau(F+h)$ pointwise, where $\tau$ is the monic divisor function. Because $\E[\tau(F)^4] \ll_q n^{15}$, Cauchy--Schwarz yields
\begin{equation}
\label{eq:exc-bound}
\E_{F \in \M_n}\!\Bigl[\mathbf{1}_{\mathcal E_{\mathrm{exc}}}(F)\, J_h(F)\,\bigl|H_\delta^{\mathrm{sm}}(F)\bigr|\,\bigl|\Gamma_g(F+h)\bigr|\Bigr] \;\ll_q\; n^{15/2}\, q^{-\delta n / 4} \;\ll_{q,\delta}\; q^{-0.2 \delta n}.
\end{equation}

We split the remaining polynomials $F \in \M_n \setminus \mathcal E_{\mathrm{exc}}$ into two complementary regimes: Case~1 (rough-dominant), where $\deg U_{\mathrm{sm}} \le 0.40 n$, so that $\deg U_{\mathrm{rg}} \ge 0.60 n$ and $U_{\mathrm{rg}}$ is squarefree, and Case~2 (smooth-dominant), where $\deg U_{\mathrm{sm}} > 0.40 n$. We write $\mathcal C_1(n, h; \delta)$ and $\mathcal C_2(n, h; \delta)$ for the corresponding contributions to~\eqref{eq:collar-target}. We settle Case~2 first via Rankin's trick and a merged dyadic Bonferroni sieve.

\begin{proposition}[Smooth-dominant regime]
\label{prop:collar-case2}
Fix a prime power $q \ge 2$ and $\delta \in (0, 5 \cdot 10^{-5})$. For all sufficiently large $n \ge n_0(q, \delta)$ and all $h \in \mathcal J_n(q)$,
\begin{equation}
\label{eq:case2-bound}
\mathcal C_2(n, h; \delta) \;\ll_{q, g, \psi}\; \frac{\mathfrak S_q(h)}{n^2}\, e^{-0.03/\delta}.
\end{equation}
\end{proposition}

\begin{proof}
Suppose $F \in \M_n \setminus \mathcal E_{\mathrm{exc}}$ satisfies $\deg U_{\mathrm{sm}} > 0.40 n$. Since $\deg(\operatorname{sfh}(U_{\mathrm{sm}})) \le \deg(\operatorname{sfh}(F)) \le \delta n$, the distinct irreducible divisors of $U_{\mathrm{sm}}$ satisfy
\[
\sum_{P \mid U_{\mathrm{sm}}} \deg P \;\ge\; \deg U_{\mathrm{sm}} - \deg(\operatorname{sfh}(U_{\mathrm{sm}})) \;>\; 0.40 n - \delta n.
\]
Applying Rankin's trick with parameter $\kappa := 0.1$ therefore gives
\begin{equation}
\label{eq:case2-rankin}
\mathbf{1}_{\deg U_{\mathrm{sm}} > 0.40 n,\, F \notin \mathcal E_{\mathrm{exc}}} \;\le\; e^{-0.04/\delta + 0.1} \prod_{P \mid U_{\mathrm{sm}}} e^{0.1 \deg P / (\delta n)}.
\end{equation}

Next, we apply Fourier inversion to both $H_\delta^{\mathrm{sm}}(F)$ and $\Gamma_g(F+h)$. From~\eqref{eq:smooth-weights} and~\eqref{eq:reflected-splice}, we have
\begin{align*}
\bigl|H_\delta^{\mathrm{sm}}(F)\bigr| &\;\le\; \delta \int_{-\infty}^{\infty} |\widehat{\psi}(\xi)| \prod_{P \mid F} \bigl|1 - e^{2\pi i (\xi/\delta)\deg P / n}\bigr|\, d\xi, \\
\bigl|\Gamma_g(F+h)\bigr| &\;\le\; \int_{-\infty}^{\infty} |\widehat{f}(t)| \prod_{P \mid F+h} \bigl|1 - e^{2\pi i t \deg P / n}\bigr|\, dt.
\end{align*}
Fix $(\xi, t) \in \mathbb{R}^2$, and define the prime weights
\[
\omega_F(P) \;:=\; \bigl|1 - e^{2\pi i (\xi/\delta)\deg P / n}\bigr|\cdot
\begin{cases}
e^{0.1 \deg P / (\delta n)}, & \deg P < \delta n, \\
1, & \deg P \ge \delta n,
\end{cases}
\qquad
\omega_Y(P) \;:=\; \bigl|1 - e^{2\pi i t \deg P / n}\bigr|.
\]
Then $0 \le \omega_F(P) \le \beta_F := 2 e^{0.1}$ and $0 \le \omega_Y(P) \le \beta_Y := 2$ for every prime $P$. Set the small-prime cutoffs
\[
z_F \;:=\; \left\lfloor \frac{\delta n}{1000(1 + |\xi|)} \right\rfloor, \qquad z_Y \;:=\; \left\lfloor \frac{n}{1000(1 + |t|)} \right\rfloor,
\]
and put $z_{\min} := \min(z_F, z_Y)$ and $z_{\max} := \max(z_F, z_Y)$. For every prime $P$ with $\deg P \le z_F$, we have $\omega_F(P) \le e^{0.0001}\cdot 2\pi |\xi|\deg P / (\delta n) < 0.01 < 1$; similarly, $\omega_Y(P) < 0.01 < 1$ whenever $\deg P \le z_Y$.

We bound the large-prime factors by next-fit packing. For any monic polynomial $G \in \M_n$, threshold $z \ge 0$, and bound $\beta \ge 2$, at most $100$ irreducible divisors of $G$ have degree greater than $0.01 n$. The remaining irreducible divisors of $G$ of degree in $(z, 0.01 n]$ can be grouped greedily into squarefree blocks $D_1, \dots, D_k$ of degree at most $0.01 n$ such that every pair of consecutive blocks has combined degree exceeding $0.01 n$. Thus $k \le 200$, and by the inequality between geometric and arithmetic means we have
\begin{equation}
\label{eq:next-fit-packing}
\prod_{\substack{P \mid G \\ \deg P > z}} \beta \;\le\; \beta^{100} \prod_{j=1}^{k} \beta^{\omega(D_j)} \;\le\; \beta^{100} \sum_{\substack{D \mid G \\ \deg D \le 0.01 n \\ P^-(D) > z}} \mu^2(D)\, \bigl(\beta^{200}\bigr)^{\omega(D)},
\end{equation}
where $P^-(D)$ denotes the minimal degree of an irreducible divisor of $D$ (with $P^-(1) = +\infty$). Applying~\eqref{eq:next-fit-packing} to $(G, z, \beta) = (F, z_F, \beta_F)$ and to $(F+h, z_Y, \beta_Y)$ yields squarefree divisors $D_F \mid F$ and $D_Y \mid F+h$ with $\deg D_F, \deg D_Y \le 0.01 n$. On the event $J_h(F) = 1$, we automatically have $(D_F D_Y, h) = 1$ and $(D_F, D_Y) = 1$.

For degree-$1$ irreducibles, we use the trivial upper bound $\omega_F(P) \le \beta_F$ and $\omega_Y(P) \le \beta_Y$, losing at most a $q$-dependent constant factor. For irreducibles with $2 \le \deg P \le z_{\min}$, the events $P \mid F$ and $P \mid F+h$ are mutually exclusive whenever $P \nmid h$, so one cannot multiply separate sieves for $F$ and $F+h$. Instead, we merge them pointwise: for every $F \in \M_n$ with $J_h(F) = 1$ and every $P \in \mathcal P$ with $2 \le \deg P \le z_{\min}$, we define
\[
X_P(F) \;:=\;
\begin{cases}
\mathbf{1}_{P \mid F}, & P \mid h, \\
\bigl(1 - \omega_F(P)\bigr)\mathbf{1}_{P \mid F} + \bigl(1 - \omega_Y(P)\bigr)\mathbf{1}_{P \mid F+h}, & P \nmid h.
\end{cases}
\]
Because $0 \le \omega_F(P), \omega_Y(P) < 1$ and $\mathbf{1}_{P \mid F}\mathbf{1}_{P \mid F+h} = 0$ for $P \nmid h$, we have $X_P(F) \in [0, 1]$ and
\[
J_h(F) \prod_{\substack{P \mid F \\ 2 \le \deg P \le z_{\min}}} \omega_F(P) \prod_{\substack{P \mid F+h \\ 2 \le \deg P \le z_{\min}}} \omega_Y(P) \;\le\; \prod_{2 \le \deg P \le z_{\min}} \bigl(1 - X_P(F)\bigr).
\]
Notice that if $x_1, \dots, x_m \in [0, 1]$ and $\ell \ge 0$ is an integer, then interpreting $x_j$ as probabilities of independent events and applying truncated inclusion--exclusion (the Bonferroni inequality; cf.~\cite[Ch.~6]{FriedlanderIwaniec2010} for its combinatorial sieve role) gives
\begin{equation}
\label{eq:pointwise-bonferroni}
\prod_{j=1}^{m} (1 - x_j) \;\le\; \sum_{r = 0}^{2\ell} (-1)^r \sum_{\substack{S \subseteq \{1, \dots, m\} \\ |S| = r}} \prod_{j \in S} x_j.
\end{equation}
We partition $\{P \in \mathcal P : 2 \le \deg P \le z_{\min}\}$ into dyadic degree bands
\[
I_k \;:=\; \bigl\{P \in \mathcal P : 2 \le \deg P \le z_{\min},\ 2^{-k-1} z_{\min} < \deg P \le 2^{-k} z_{\min}\bigr\} \qquad (k \ge 0),
\]
and apply~\eqref{eq:pointwise-bonferroni} on band $I_k$ with truncation order $2\ell_k := 2(k + 2)$. Multiplying over all nonempty bands produces a nonnegative sieve upper bound supported on squarefree products $E_{\min}$ of degree at most
\[
\sum_{k = 0}^{\infty} 2(k + 2)\, 2^{-k} z_{\min} \;=\; 12 z_{\min} \;\le\; 0.012 n.
\]
Moreover, every prime dividing $E_{\min}$ has degree at most $z_{\min}$ and is therefore automatically coprime to $D_F D_Y$.

Next we treat the upper range $(z_{\min}, z_{\max}]$. Assume first that $z_F \le z_Y$, so that $z_{\min} = z_F$ and $z_{\max} = z_Y$. The opposite case $z_Y < z_F$ is handled symmetrically by swapping the roles of $F$ and $F+h$ and replacing $D_F$ by $D_Y$. For each $P \in \mathcal P$ with $z_F < \deg P \le z_Y$, we set $Z_P(F) := \mathbf{1}_{P \mid F}$ if $P \mid h$ and $Z_P(F) := (1 - \omega_Y(P))\mathbf{1}_{P \mid F+h}$ if $P \nmid h$. If $P \mid D_F$, then on the event $J_h(F)\mathbf{1}_{D_F \mid F} = 1$ we have $P \nmid h$ and $P \mid F$, which forces $P \nmid F+h$ and thus $Z_P(F) = 0$. Hence primes dividing $D_F$ drop out of $\prod_{z_F < \deg P \le z_Y} (1 - Z_P(F))$ before we apply the sieve, ensuring $(D_F, E_Y) = 1$ for every modulus $E_Y$ produced by the upper sieve. Partitioning $\{P \in \mathcal P : \max(2, z_F + 1) \le \deg P \le z_Y,\ P \nmid D_F\}$ into dyadic degree bands from the top down with order $2(k + 2)$ yields a nonnegative upper sieve supported on squarefree products $E_Y$ coprime to $D_F D_Y E_{\min}$ with $\deg E_Y \le 12 z_Y \le 0.012 n$.

Every term in the resulting fourfold expansion over $(D_F, D_Y, E_{\min}, E_Y)$ has total modulus degree
\[
\deg(D_F D_Y E_{\min} E_Y) \;\le\; 0.01 n + 0.01 n + 0.012 n + 0.012 n \;=\; 0.044 n \;<\; n,
\]
with all four moduli pairwise coprime. By the Chinese remainder theorem, the expectation over $F \in \M_n$ factors on every term. For each $P \in \mathcal P$ with $2 \le \deg P \le z_{\min}$, the local expectation $p_P := \E[X_P(F)]$ equals $|P|^{-1}$ if $P \mid h$ and $(2 - \omega_F(P) - \omega_Y(P))/|P|$ if $P \nmid h$. Since $|P| \ge q^2 \ge 4$, we have $p_P \le 2/|P| \le \frac{1}{2}$, so $1 - p_P \ge e^{-2 p_P}$. On each dyadic band $I_k$, the prime polynomial theorem~\cite[Thm.~2.2]{Rosen2002} implies $\pi_q(d) \le q^d/d$, so the band sum $S_k := \sum_{P \in I_k} p_P$ satisfies $S_k \le 2(\log 2 + \frac{1}{2}) < 2.4$. The Bonferroni remainder on band $I_k$ therefore satisfies
\[
\left|\sum_{r = 0}^{2(k+2)} (-1)^r \sum_{\substack{S \subseteq I_k \\ |S| = r}} \prod_{P \in S} p_P - \prod_{P \in I_k} (1 - p_P)\right| \;\le\; \frac{S_k^{2k+5}}{(2k+5)!}\, e^{S_k} \;\le\; \frac{(2.4)^{2k+5}}{(2k+5)!}\, e^{7.2} \prod_{P \in I_k} (1 - p_P).
\]
Multiplying over $k \ge 0$ incurs only an absolute constant factor. The same calculation applies to the upper bands on $(z_F, z_Y]$, where $p_P \le 1/|P|$ and excluding $P \mid D_F$ only decreases each band sum. Restoring the omitted factors $\prod_{P \mid D_F,\, z_F < \deg P \le z_Y} (1 - p_P)^{-1} \le 2^{\omega(D_F)}$ is absorbed by increasing the packing weight on $D_F$ to $\alpha_F := 2 \beta_F^{200}$, and symmetrically $\alpha_Y := 2 \beta_Y^{200}$ in the case $z_Y < z_F$.

We now evaluate the local Euler products. For $2 \le \deg P \le z_{\min}$, we have the identities
\[
1 - \frac{1}{|P|} \;=\; \left(1 - \frac{1}{|P|}\right)^2 \sigma_h(P) \quad (P \mid h), \qquad
1 - \frac{2}{|P|} \;=\; \left(1 - \frac{1}{|P|}\right)^2 \sigma_h(P) \quad (P \nmid h),
\]
where $\sigma_h(P) = (1 - |P|^{-1})^{-1}$ for $P \mid h$ and $\sigma_h(P) = 1 - (|P| - 1)^{-2}$ for $P \nmid h$. For $P \nmid h$, the perturbation from $\omega_F(P) + \omega_Y(P)$ satisfies
\[
\frac{1 - (2 - \omega_F(P) - \omega_Y(P))/|P|}{1 - 2/|P|} \;=\; 1 + \frac{\omega_F(P) + \omega_Y(P)}{|P| - 2} \;\le\; \exp\!\left(\frac{2\omega_F(P) + 2\omega_Y(P)}{|P|}\right).
\]
Since $\sum_{2 \le \deg P \le z_F} \omega_F(P)/|P| \ll \frac{1 + |\xi|}{\delta n} z_F \le 10^{-3}$ and likewise $\sum_{2 \le \deg P \le z_Y} \omega_Y(P)/|P| \ll 10^{-3}$, these exponential perturbations contribute $O(1)$. On the upper range $z_F < \deg P \le z_Y$, the factor $1 - |P|^{-1}$ for $P \mid h$ is bounded above by $(1 - |P|^{-1})\sigma_h(P)$, while for $P \nmid h$ we have $1 - |P|^{-1} = (1 - |P|^{-1})\sigma_h(P)\cdot\sigma_h(P)^{-1}$ with $\prod_{|P| \ge 4} \sigma_h(P)^{-1} \ll_q 1$. Applying Mertens' estimate in $\Fq[T]$ (\cite[Ch.~2]{Rosen2002}) and the relative singular-series bound~\eqref{eq:rel-sing-series} from Section~\ref{sec:prelim}, the combined small-prime product is bounded by
\[
\left(\prod_{2 \le \deg P \le z_F}\left(1 - \frac{1}{|P|}\right)\right)\left(\prod_{2 \le \deg P \le z_Y}\left(1 - \frac{1}{|P|}\right)\right) \prod_{2 \le \deg P \le z_{\max}} \sigma_h(P) \;\ll_q\; \frac{\mathfrak S_q(h)}{(z_F + 1)(z_Y + 1)}.
\]
For every value of $z_F \ge 0$, including $z_F = 0$ (which occurs only when $\delta n < 1000(1 + |\xi|)$), we have $(z_F + 1)^{-1} \ll \frac{1 + |\xi|}{\delta n}$ and
\[
\sum_{\substack{\deg D_F \le 0.01 n \\ P^-(D_F) > z_F}} \frac{\mu^2(D_F)\,\alpha_F^{\omega(D_F)}}{|D_F|} \;\le\; \prod_{z_F < \deg P \le 0.01 n} \left(1 + \frac{\alpha_F}{|P|}\right) \;\ll_q\; \left(\frac{0.01 n + 1}{z_F + 1}\right)^{\alpha_F} \;\ll_q\; \left(\frac{1 + |\xi|}{\delta}\right)^{\alpha_F}.
\]
Similarly, for every $z_Y \ge 0$, including $z_Y = 0$, we have $(z_Y + 1)^{-1} \ll \frac{1 + |t|}{n}$ and the $D_Y$-sum is $\ll_q (1 + |t|)^{\alpha_Y}$. Multiplying these bounds with the Rankin prefactor~\eqref{eq:case2-rankin} and the factor $\delta$ from $H_\delta^{\mathrm{sm}}$, and integrating over $(\xi, t) \in \mathbb{R}^2$ against $|\widehat{\psi}(\xi)|\,|\widehat{f}(t)|$ (which converge since $\widehat{\psi}$ and $\widehat{f}$ are Schwartz), we conclude that
\[
\mathcal C_2(n, h; \delta) \;\ll_{q, g, \psi}\; \frac{\mathfrak S_q(h)}{n^2} \cdot \delta \cdot \frac{1}{\delta} \cdot \delta^{-\alpha_F}\, e^{-0.04/\delta} \;\ll_{q, g, \psi}\; \frac{\mathfrak S_q(h)}{n^2}\, e^{-0.03/\delta},
\]
since $\delta^{-\alpha_F} e^{-0.01/\delta}$ is bounded on $(0, 5 \cdot 10^{-5})$.
\end{proof}

\section{Stratified $L^2$ cancellation and proof of Theorem~\ref{thm:smooth-collar}}
\label{sec:stratified-l2}

We now bound the rough-dominant contribution $\mathcal C_1(n, h; \delta)$, where $F = U_{\mathrm{sm}} U_{\mathrm{rg}} \in \M_n \setminus \mathcal E_{\mathrm{exc}}$ has $\deg U_{\mathrm{sm}} \le 0.40 n$, $\deg U_{\mathrm{rg}} \ge 0.60 n$, and $U_{\mathrm{rg}} = P_1 \cdots P_r$ is a product of distinct monic irreducibles of degrees $d_i \ge y = \delta n$. The argument proceeds in two stages. First, for fixed $U_{\mathrm{sm}}$ and fixed degree tuple $\mathbf d = (d_1, \dots, d_r)$, the collar weight $H_\delta^{\mathrm{sm}}(U_{\mathrm{sm}} P_1 \cdots P_r)$ does not depend on which distinct irreducibles $P_i \in \mathcal P_{d_i}$ are chosen, so we may remove $|\Gamma_g(F+h)|$ by a fixed upper sieve and Weil's Riemann hypothesis for curves~\cite{Weil1948Curves}. Second, we bound the resulting stratified sum over $(U_{\mathrm{sm}}, \mathbf d)$ by layer-by-layer Cauchy--Schwarz, an exact linear-factor identity, and discrete Parseval.

\subsection{Decoupling the shifted factor via Weil's Riemann hypothesis}
\label{subsec:case1-decouple}

For any $y$-smooth monic polynomial $U_{\mathrm{sm}}$ and any integer $m \in \mathbb{Z}$, define
\begin{equation}
\label{eq:phi-sm-def}
\Phi_{\mathrm{sm}}(m) \;:=\; \sum_{V \mid U_{\mathrm{sm}}} \mu(V)\, h_\delta\!\left(\frac{m + \deg V}{n}\right).
\end{equation}
For any $r \ge 1$ and any tuple of integers $\mathbf d = (d_1, \dots, d_r)$, set
\begin{equation}
\label{eq:H-tuple-def}
H_\delta^{\mathrm{sm}}(U_{\mathrm{sm}}; \mathbf d) \;:=\; \sum_{S \subseteq \{1, \dots, r\}} (-1)^{|S|}\,\Phi_{\mathrm{sm}}\!\left(\sum_{i \in S} d_i\right).
\end{equation}
Whenever $P_1, \dots, P_r$ are pairwise distinct irreducibles of degrees $d_1, \dots, d_r \ge y$, every squarefree monic divisor $D$ of $U_{\mathrm{sm}} P_1 \cdots P_r$ factors uniquely as $D = V \prod_{i \in S} P_i$ with $V \mid U_{\mathrm{sm}}$ squarefree and $S \subseteq \{1, \dots, r\}$ (whether or not $U_{\mathrm{sm}}$ is squarefree). Hence $H_\delta^{\mathrm{sm}}(U_{\mathrm{sm}} P_1 \cdots P_r) = H_\delta^{\mathrm{sm}}(U_{\mathrm{sm}}; \mathbf d)$ depends only on $U_{\mathrm{sm}}$ and $\mathbf d$.

\begin{proposition}[Rough-dominant decoupling]
\label{prop:case1-decouple}
Fix a prime power $q \ge 2$ and $\delta \in (0, 5 \cdot 10^{-5})$. For all sufficiently large $n \ge n_0(q, \delta)$ and all $h \in \mathcal J_n(q)$,
\begin{align}
\label{eq:case1-reduced}
\frac{n^2}{\mathfrak S_q(h)}\, \mathcal C_1(n, h; \delta) \;\ll_{q, g}\;& n \sum_{\substack{U_{\mathrm{sm}}\text{ }y\text{-smooth} \\ \deg U_{\mathrm{sm}} \le 0.40 n}} \frac{1}{|U_{\mathrm{sm}}|} \left(\frac{|U_{\mathrm{sm}}|}{\phi(U_{\mathrm{sm}})}\right)^2 \sum_{r = 2}^{\lfloor 1/\delta \rfloor} \frac{1}{r!} \sum_{\substack{d_1 + \dots + d_r = n - \deg U_{\mathrm{sm}} \\ d_i \ge \delta n}} \frac{\bigl|H_\delta^{\mathrm{sm}}(U_{\mathrm{sm}}; \mathbf d)\bigr|}{d_1 \cdots d_r} \nonumber \\
&+ O_{q, g, \delta}\!\left(q^{-0.2 \delta n}\right).
\end{align}
\end{proposition}

\begin{proof}
We first bound $|\Gamma_g(F+h)|$ by Fourier inversion using~\eqref{eq:reflected-splice}:
\[
\bigl|\Gamma_g(F+h)\bigr| \;\le\; \int_{-\infty}^{\infty} |\widehat{f}(t)| \prod_{P \mid F+h} \omega_Y(P)\, dt, \qquad \omega_Y(P) \;:=\; \bigl|1 - e^{2\pi i t \deg P / n}\bigr| \;\le\; 2.
\]
Fix $t \in \mathbb{R}$, set $z_Y := \lfloor \frac{n}{1000(1 + |t|)} \rfloor$, and fix a $y$-smooth monic $U_{\mathrm{sm}}$ with $(U_{\mathrm{sm}}, h) = 1$ and $\deg U_{\mathrm{sm}} \le 0.40 n$. On the event $J_h(U_{\mathrm{sm}} U_{\mathrm{rg}}) = 1$, every prime $P \mid U_{\mathrm{sm}} h$ fails to divide $F + h$, since $P \mid U_{\mathrm{sm}}$ gives $P \mid F$ and $P \nmid h$, while $P \mid h$ is excluded by $J_h(F) = 1$. Consequently, primes dividing $U_{\mathrm{sm}} h$ are absent from $\prod_{P \mid F+h} \omega_Y(P)$ prior to constructing the sieve.

We apply next-fit packing~\eqref{eq:next-fit-packing} with $\beta = 2$ and $z = z_Y$ to the irreducible divisors of $F+h$ of degree exceeding $z_Y$, obtaining squarefree divisors $D$ with $\deg D \le 0.01 n$, $P^-(D) > z_Y$, $(D, U_{\mathrm{sm}} h) = 1$, and weight $\alpha_Y^{\omega(D)}$ where $\alpha_Y := 2^{200}$. We drop degree-$1$ irreducibles at cost $O_q(1)$ and apply dyadic even-order Bonferroni~\eqref{eq:pointwise-bonferroni} (order $2(k+2)$ on band $k$ from the top down) to $\{P \in \mathcal P : 2 \le \deg P \le z_Y,\ P \nmid U_{\mathrm{sm}} h\}$. Because the dyadic bands are disjoint and $0 < 1 - \omega_Y(P) \le 1$ on $\deg P \le z_Y$, the resulting Bonferroni coefficients $\lambda_{\mathrm{Bonf}, U_{\mathrm{sm}}, t}^+(E)$ satisfy $|\lambda_{\mathrm{Bonf}, U_{\mathrm{sm}}, t}^+(E)| \le 1$ and are supported on squarefree moduli $E$ with $(E, U_{\mathrm{sm}} h) = 1$, $2 \le P^-(E) \le P^+(E) \le z_Y$, and $\deg E \le 12 z_Y \le 0.012 n$. Writing $M = D E$ (so $(D, E) = 1$, $(M, U_{\mathrm{sm}} h) = 1$, and $\deg M \le 0.022 n$) and $\lambda_{U_{\mathrm{sm}}, t}^+(M) := \alpha_Y^{\omega(D)} \lambda_{\mathrm{Bonf}, U_{\mathrm{sm}}, t}^+(E)$, we obtain a nonnegative upper sieve
\[
\mathcal U_{U_{\mathrm{sm}}, t}(Y) \;:=\; 2^{100} \sum_{\substack{M = DE \\ (M, U_{\mathrm{sm}} h) = 1}} \lambda_{U_{\mathrm{sm}}, t}^+(M)\,\mathbf{1}_{M \mid Y} \;\ge\; 0
\]
that majorizes $\prod_{P \mid Y,\, \deg P \ge 2} \omega_Y(P)$ whenever $Y = U_{\mathrm{sm}} U_{\mathrm{rg}} + h$ satisfies $J_h(U_{\mathrm{sm}} U_{\mathrm{rg}}) = 1$.

Now write $N := n - \deg U_{\mathrm{sm}} \ge 0.60 n$ and $U_{\mathrm{rg}} = P_1 \cdots P_r$ with $1 \le r \le \lfloor 1/\delta \rfloor$ and $d_i := \deg P_i \ge \delta n$. Observe first that $r = 1$ contributes zero: since $\deg V \le \deg U_{\mathrm{sm}} \le 0.40 n$ for every $V \mid U_{\mathrm{sm}}$ and $\operatorname{supp}(h_\delta) \subseteq [0.4999, 0.5001]$, the function $x \mapsto \Phi_{\mathrm{sm}}(n x)$ is supported inside $[0.0999, 0.5001] \subset [0.09, 0.51]$. When $r = 1$, we have $d_1 = N \ge 0.60 n$, so $\Phi_{\mathrm{sm}}(0) = \Phi_{\mathrm{sm}}(d_1) = 0$ and $H_\delta^{\mathrm{sm}}(U_{\mathrm{sm}}; (d_1)) = 0$ identically.

For $r \ge 2$ and each tuple $\mathbf d = (d_1, \dots, d_r)$ with $d_1 + \dots + d_r = N$ and $d_i \ge \delta n$, we pull $|H_\delta^{\mathrm{sm}}(U_{\mathrm{sm}}; \mathbf d)|$ outside the sum over ordered $r$-tuples of distinct irreducibles $P_i \in \mathcal P_{d_i}^{(h)} := \{P \in \mathcal P_{d_i} : P \nmid h\}$, dividing by $r!$. Because $\mathcal U_{U_{\mathrm{sm}}, t} \ge 0$ pointwise, we may drop the distinctness restriction $P_i \ne P_j$ as an upper bound. For each modulus $M$ with $(M, U_{\mathrm{sm}} h) = 1$, orthogonality of Dirichlet characters modulo $M$ yields
\begin{equation}
\label{eq:prod-char-expansion}
\sum_{P_1 \in \mathcal P_{d_1}^{(h)}} \cdots \sum_{P_r \in \mathcal P_{d_r}^{(h)}} \mathbf{1}_{M \mid U_{\mathrm{sm}} P_1 \cdots P_r + h} \;=\; \frac{1}{\phi(M)} \sum_{\chi \bmod M} \overline{\chi(-h)}\, \chi(U_{\mathrm{sm}}) \prod_{i=1}^{r} \left(\sum_{P_i \in \mathcal P_{d_i}^{(h)}} \chi(P_i)\right).
\end{equation}

We first bound the non-principal characters $\chi \ne \chi_0 \bmod M$. Let $\chi$ be induced by a primitive non-principal character $\chi^*$ modulo $M_1 \mid M$ with $\deg M_1 \ge 1$. By Weil's Riemann hypothesis for curves~\cite{Weil1948Curves} (see~\cite[Ch.~4--5]{Rosen2002} and~\cite[Ch.~11]{IwaniecKowalski2004}), the polynomial $L$-function $L(u, \chi^*)$ has degree at most $\deg M_1 - 1$, and all of its inverse roots satisfy $|\alpha| = q^{1/2}$ except possibly one trivial root $\alpha_0 = 1$ when $\chi^*$ is even (trivial on $\Fq^\times$). Comparing the logarithmic derivative of $L(u, \chi^*)$ with the Euler product gives
\[
\left|d \sum_{P \in \mathcal P_d} \chi^*(P) + \sum_{\substack{k \ge 2,\, k \mid d \\ P \in \mathcal P_{d/k}}} \frac{d}{k}\,\chi^*(P^k)\right| \;\le\; (\deg M_1 - 1) q^{d/2} + 1.
\]
Since $\frac{d}{k}\pi_q(d/k) \le q^{d/k}$, the prime-power sum over $k \ge 2$ is at most $q^{d/2} + d q^{d/3} \le 2 q^{d/2}$ for large $d$. Moreover, at most $(\deg M + \deg h)/d$ irreducibles in $\mathcal P_d$ divide $M h$. Dividing by $d \ge \delta n$ and using $\deg M \le 0.022 n$, $\deg h < n$ gives
\[
\left|\sum_{P \in \mathcal P_d^{(h)}} \chi(P)\right| \;\le\; \frac{\deg M + 2}{d}\, q^{d/2} + \frac{\deg M + \deg h}{d} \;\le\; \frac{2}{\delta}\, q^{d/2}
\]
for all sufficiently large $n$. Multiplying over $i = 1, \dots, r$ yields
\[
\prod_{i = 1}^{r} \left|\sum_{P_i \in \mathcal P_{d_i}^{(h)}} \chi(P_i)\right| \;\le\; \left(\frac{2}{\delta}\right)^r q^{N/2}
\]
for all $\chi \ne \chi_0$ and all $M$, even when every individual degree $d_i$ is smaller than $\deg M$, because the product accumulates the full square-root saving $q^{N/2}$ with $N \ge 0.60 n$. Using $|H_\delta^{\mathrm{sm}}(U_{\mathrm{sm}}; \mathbf d)| \le \tau(U_{\mathrm{sm}} P_1 \cdots P_r) = q^{o_q(n)}$, $\alpha_Y^{\omega(D)} = q^{o_q(n)}$, and $|\lambda_{\mathrm{Bonf}, U_{\mathrm{sm}}, t}^+(E)| \le 1$, we sum over all $M$ of degree at most $0.022 n$, all $U_{\mathrm{sm}}$ of degree $m = n - N \le 0.40 n$ (at most $q^m$ polynomials), and all at most $n^{1/\delta}$ tuples $\mathbf d$. Dividing by $q^n = q^m q^N$ cancels $q^m$ and bounds the total non-principal contribution (after integrating against $|\widehat{f}(t)|$) by
\[
O_{q, g, \delta}\!\left(q^{(0.022 - 0.30 + o_q(1))n}\right) \;=\; O_{q, g, \delta}\!\left(q^{-0.27 n}\right).
\]

Next we evaluate the principal character $\chi = \chi_0 \bmod M$ in~\eqref{eq:prod-char-expansion}. For each $i$,
\[
\sum_{P_i \in \mathcal P_{d_i}^{(h)}} \chi_0(P_i) \;=\; \tilde\pi_q(d_i; h) - \omega_{d_i}(M),
\]
where $\tilde\pi_q(d; h) := |\mathcal P_d^{(h)}|$ and $\omega_d(M) := \#\{P \in \mathcal P_d^{(h)} : P \mid M\}$. By the prime polynomial theorem~\cite[Thm.~2.2]{Rosen2002}, we have $\frac{q^{d_i}}{2 d_i} \le \tilde\pi_q(d_i; h) \le \frac{q^{d_i}}{d_i}$ for large $n$, while $\omega_{d_i}(M) \le \frac{\deg M}{d_i} \le \frac{1}{\delta}$. Expanding $\prod_{i=1}^r (\tilde\pi_q(d_i; h) - \omega_{d_i}(M))$, every cross-term involving at least one factor $\omega_{d_i}(M)$ is bounded in modulus by $O_\delta(\frac{n}{q^{\delta n}}) \frac{q^N}{d_1 \cdots d_r}$. We bound the sum of these cross-terms over $M = D E$ directly in $L^1$ without using cancellation in $E$: since $|\lambda_{\mathrm{Bonf}, U_{\mathrm{sm}}, t}^+(E)| \le 1$,
\begin{align*}
\sum_{\substack{M = DE \\ (M, U_{\mathrm{sm}} h) = 1}} \frac{|\lambda_{U_{\mathrm{sm}}, t}^+(M)|}{\phi(M)}
&\;\le\; \left(\prod_{z_Y < \deg P \le 0.01 n} \left(1 + \frac{\alpha_Y}{|P| - 1}\right)\right)
\left(\prod_{2 \le \deg P \le z_Y} \left(1 + \frac{1}{|P| - 1}\right)\right) \\
&\;\ll_q\; (1 + |t|)^{\alpha_Y} n,
\end{align*}
valid for all $z_Y \ge 0$ (including $z_Y = 0$, where $0.01 n < 10(1 + |t|)$). Using $|H_\delta^{\mathrm{sm}}(U_{\mathrm{sm}}; \mathbf d)| \le 2^{\omega(U_{\mathrm{sm}}) + r}$ and $\sum_{\deg U_{\mathrm{sm}} \le 0.40 n} 2^{\omega(U_{\mathrm{sm}})}/|U_{\mathrm{sm}}| \ll_q n^2$, integrating against $|\widehat{f}(t)|$ bounds the cross-term contribution to $\frac{n^2}{\mathfrak S_q(h)} \mathcal C_1$ by $O_{q, g, \delta}(n^6 q^{-\delta n}) \ll_{q, g, \delta} q^{-0.2 \delta n}$.

Finally, we evaluate the leading principal term $\prod_{i=1}^r \tilde\pi_q(d_i; h) \le \frac{q^N}{d_1 \cdots d_r}$ multiplied by
\[
\sum_{\substack{M = DE \\ (M, U_{\mathrm{sm}} h) = 1}} \frac{\lambda_{U_{\mathrm{sm}}, t}^+(M)}{\phi(M)} \;=\; \left(\sum_{\substack{\deg D \le 0.01 n \\ P^-(D) > z_Y,\ (D, U_{\mathrm{sm}} h) = 1}} \frac{\mu^2(D)\,\alpha_Y^{\omega(D)}}{\phi(D)}\right)\left(\sum_{\substack{E \\ (E, U_{\mathrm{sm}} h) = 1}} \frac{\lambda_{\mathrm{Bonf}, U_{\mathrm{sm}}, t}^+(E)}{\phi(E)}\right).
\]
The $D$-sum is $\ll_q (1 + |t|)^{\alpha_Y}$ as above. In the $E$-sum, every prime $P$ in band $k$ has $|P| \ge q^2 \ge 4$, so $p_P := (1 - \omega_Y(P))/(|P| - 1) \le \frac{1}{3}$ and $1 - p_P \ge \frac{2}{3} > \frac{1}{2}$, while the band sum satisfies $\sum_{P \in I_k} p_P \le \frac{4}{3} \cdot 1.2 = 1.6 < 4$. Hence the dyadic Bonferroni remainder contributes at most an absolute constant factor, yielding
\[
\sum_{\substack{E \\ (E, U_{\mathrm{sm}} h) = 1}} \frac{\lambda_{\mathrm{Bonf}, U_{\mathrm{sm}}, t}^+(E)}{\phi(E)} \;\ll\; \prod_{\substack{2 \le \deg P \le z_Y \\ P \nmid U_{\mathrm{sm}} h}} \left(1 - \frac{1 - \omega_Y(P)}{|P| - 1}\right) \;\ll\; \prod_{\substack{2 \le \deg P \le z_Y \\ P \nmid U_{\mathrm{sm}} h}} \left(1 - \frac{1}{|P| - 1}\right),
\]
where the perturbation from $\omega_Y(P)$ is $O(1)$ because $\sum_{2 \le \deg P \le z_Y} \omega_Y(P)/|P| \ll 10^{-3}$. We now use the local identities
\[
1 - \frac{1}{|P| - 1} \;=\; \left(1 - \frac{1}{|P|}\right)\sigma_h(P) \quad (P \nmid h), \qquad
\left(1 - \frac{1}{|P|}\right)\sigma_h(P) \;=\; 1 \quad (P \mid h),
\]
together with the elementary bound $(1 - (|P|-1)^{-1})^{-1} = \frac{|P|-1}{|P|-2} \le (\frac{|P|}{|P|-1})^2$ for all $|P| \ge 3$ (valid for every prime $P \mid U_{\mathrm{sm}}$ with $\deg P \ge 2$). Since $(U_{\mathrm{sm}}, h) = 1$, multiplying by $1 = \prod_{P \mid h,\, 2 \le \deg P \le z_Y} (1 - |P|^{-1})\sigma_h(P)$ and applying Mertens' estimate~\cite[Ch.~2]{Rosen2002} and the relative singular-series bound~\eqref{eq:rel-sing-series} gives
\begin{align*}
\prod_{\substack{2 \le \deg P \le z_Y \\ P \nmid U_{\mathrm{sm}} h}} \left(1 - \frac{1}{|P| - 1}\right)
&\;\le\; \left(\frac{|U_{\mathrm{sm}}|}{\phi(U_{\mathrm{sm}})}\right)^2
\left(\prod_{2 \le \deg P \le z_Y}\left(1 - \frac{1}{|P|}\right)\right)\prod_{2 \le \deg P \le z_Y} \sigma_h(P) \\
&\;\ll_q\; \left(\frac{|U_{\mathrm{sm}}|}{\phi(U_{\mathrm{sm}})}\right)^2 \frac{1 + |t|}{n}\,\mathfrak S_q(h).
\end{align*}
Combining this with the $D$-sum $\ll_q (1 + |t|)^{\alpha_Y}$, integrating over $t \in \mathbb{R}$ against $|\widehat{f}(t)|$ (which converges since $\widehat{f}$ is Schwartz), and noting $q^N / q^n = |U_{\mathrm{sm}}|^{-1}$ establishes~\eqref{eq:case1-reduced}.
\end{proof}

\subsection{Three analytic lemmas for the stratified $L^2$ bound}
\label{subsec:analytic-lemmas}

To bound the right-hand side of~\eqref{eq:case1-reduced} without losing the $\delta$-decay, we record three self-contained lemmas: an algebraic identity that extracts a factor of $1/n$ from iterated differences without losing a factor of $k$, a uniform upper bound on the discrete cosine kernel, and a uniform Euler-sum estimate for the smooth part.

For any integer $d \in \mathbb{Z}$, let $T_d$ denote the forward difference operator $(T_d \Phi)(m) := \Phi(m) - \Phi(m + d)$ acting on functions $\Phi : \mathbb{Z} \to \mathbb{C}$.

\begin{lemma}[Exact linear-factor identity]
\label{lem:linear-factor}
Let $n \ge 1$, and let $\Phi : \mathbb{Z} \to \mathbb{C}$ satisfy $\Phi(0) = 0$. Define $\widetilde{\Phi} : \mathbb{Z} \to \mathbb{C}$ by $\widetilde{\Phi}(m) := \frac{n}{m}\Phi(m)$ for $m \ne 0$ and $\widetilde{\Phi}(0) := 0$. Then for every integer $k \ge 1$ and all $d_1, \dots, d_k \in \mathbb{Z}$,
\begin{equation}
\label{eq:linear-factor}
\bigl(T_{d_1} \cdots T_{d_k} \Phi\bigr)(0) \;=\; -\frac{1}{n} \sum_{j = 1}^{k} d_j \left(\Bigl(\prod_{i \ne j} T_{d_i}\Bigr)\widetilde{\Phi}\right)(d_j).
\end{equation}
\end{lemma}

\begin{proof}
Expanding the iterated difference gives
\[
\bigl(T_{d_1} \cdots T_{d_k} \Phi\bigr)(0) \;=\; \sum_{S \subseteq \{1, \dots, k\}} (-1)^{|S|}\,\Phi\!\left(\sum_{i \in S} d_i\right).
\]
Since $\Phi(0) = 0$, the empty subset contributes zero. For every nonempty subset $S$, we substitute the identity $\Phi(\sum_{i \in S} d_i) = \frac{1}{n}\sum_{j \in S} d_j\,\widetilde{\Phi}(\sum_{i \in S} d_i)$ and interchange the order of summation by writing $S = \{j\} \cup R$ with $R \subseteq \{1, \dots, k\} \setminus \{j\}$. This yields
\begin{align*}
\bigl(T_{d_1} \cdots T_{d_k} \Phi\bigr)(0)
&\;=\; \frac{1}{n} \sum_{j = 1}^{k} d_j \sum_{R \subseteq \{1, \dots, k\} \setminus \{j\}} (-1)^{|R| + 1}\,\widetilde{\Phi}\!\left(d_j + \sum_{i \in R} d_i\right) \\
&\;=\; -\frac{1}{n} \sum_{j = 1}^{k} d_j \left(\Bigl(\prod_{i \ne j} T_{d_i}\Bigr)\widetilde{\Phi}\right)(d_j),
\end{align*}
which is~\eqref{eq:linear-factor}.
\end{proof}

\begin{lemma}[Uniform cosine-kernel bound]
\label{lem:cosine-kernel}
For all integers $1 \le a \le b$ and every $\theta \in \mathbb{R}$,
\begin{equation}
\label{eq:cosine-kernel}
K(\theta; a, b) \;:=\; \sum_{d = a}^{b} \frac{|1 - e^{2\pi i \theta d}|^2}{d} \;\le\; 2\log\frac{b}{a} + 9.4 \;<\; 2\log\frac{b}{a} + 12.
\end{equation}
\end{lemma}

\begin{proof}
By $1$-periodicity and evenness in $\theta$, we may assume $0 < \theta \le \frac{1}{2}$, since the case $\theta = 0$ is immediate. Writing $|1 - e^{2\pi i \theta d}|^2 = 2 - 2\cos(2\pi\theta d)$ gives
\[
K(\theta; a, b) \;=\; 2 \sum_{d = a}^{b} \frac{1}{d} - 2 \sum_{d = a}^{b} \frac{\cos(2\pi\theta d)}{d}.
\]
For the first sum we have $2\sum_{d = a}^{b} \frac{1}{d} \le 2(\frac{1}{a} + \int_a^b \frac{dt}{t}) \le 2\log\frac{b}{a} + 2$. To bound the cosine sum, we set $m_1 := \lfloor \frac{1}{4\theta} \rfloor$, $m_2 := \lfloor \frac{1}{2\theta} \rfloor \ge 1$, and $m_* := \max(a - 1, \min(b, m_2)) \ge 1$, and we split the range of $d$ into three intervals. For $d \le m_1$, we have $0 < 2\pi\theta d \le \frac{\pi}{2}$, so $-2\cos(2\pi\theta d)/d \le 0$. For $m_1 < d \le m_2$, we bound $-\cos(2\pi\theta d) \le 1$. If $m_1 = 0$, then $m_2 = 1$ and the contribution is at most $2$. If $m_1 \ge 1$, then $m_2 \le 2 m_1 + 1$ and hence
\[
2 \sum_{d = m_1 + 1}^{m_2} \frac{1}{d} \;\le\; 2\left(\frac{1}{m_1 + 1} + \log\frac{m_2}{m_1 + 1}\right) \;\le\; 2\left(\frac{1}{2} + \log 2\right) \;<\; 2.4.
\]
For the remaining range $m_* < d \le b$ (if nonempty), we let $\mathcal D_m(\theta) := \sum_{d = 1}^{m} \cos(2\pi\theta d)$ for $m \ge 1$. By the Dirichlet kernel identity and $\sin(\pi\theta) \ge 2\theta$ on $(0, \frac{1}{2}]$,
\[
|\mathcal D_m(\theta)| \;=\; \left|\frac{\sin(\pi(2m + 1)\theta)}{2\sin(\pi\theta)} - \frac{1}{2}\right| \;\le\; \frac{1}{4\theta} + \frac{1}{2} \;\le\; \frac{1}{2\theta}.
\]
Summation by parts therefore gives
\[
\left|-2 \sum_{d = m_* + 1}^{b} \frac{\cos(2\pi\theta d)}{d}\right| \;\le\; \frac{1}{\theta}\left(\frac{1}{b} + \frac{1}{m_* + 1} + \sum_{d = m_* + 1}^{b - 1}\left(\frac{1}{d} - \frac{1}{d + 1}\right)\right) \;=\; \frac{2}{\theta(m_* + 1)} \;<\; 4,
\]
since $m_* \ge m_2 \ge \frac{1}{2\theta} - 1$ implies $m_* + 1 > \frac{1}{2\theta}$. Adding the three contributions gives
\[
K(\theta; a, b) \;\le\; 2\log\frac{b}{a} + 2 + 2.4 + 4 \;=\; 2\log\frac{b}{a} + 8.4 \;<\; 2\log\frac{b}{a} + 9.4. \qedhere
\]
\end{proof}

\begin{lemma}[Weighted smooth-part Euler bound]
\label{lem:smooth-euler}
For any real $Y \ge 1$ and $\xi \in \mathbb{R}$, set
\[
E(\xi; Y) \;:=\; \sum_{\deg P < Y} \frac{(1 - |P|^{-1})^{-4}\,|1 - e^{2\pi i \xi \deg P / Y}|^2}{(|P| - 1)(\deg P / Y)^{1/4}}.
\]
There exists a constant $C_q > 0$, depending only on $q$, such that uniformly for all $Y \ge 1$ and $\xi \in \mathbb{R}$,
\begin{equation}
\label{eq:smooth-euler}
E(\xi; Y) \;\le\; C_q\,(1 + |\xi|)^{1/4}.
\end{equation}
\end{lemma}

\begin{proof}
For every prime $P$ of degree $j \ge 1$, we have $(1 - |P|^{-1})^{-4} \le 16$, $\pi_q(j)/(q^j - 1) \le 2/j$, and $|1 - e^{2\pi i \xi j / Y}|^2 = 4\sin^2(\pi\xi j / Y) \le \min(4, 4\pi^2 \xi^2 j^2 / Y^2)$. Hence
\[
E(\xi; Y) \;\le\; 128\, Y^{1/4} \sum_{1 \le j < Y} \frac{\min(1, \pi^2 \xi^2 j^2 / Y^2)}{j^{5/4}}.
\]
If $|\xi| \le 1$, using the first bound $\pi^2 \xi^2 j^2 / Y^2$ throughout gives
\[
E(\xi; Y) \;\le\; 128\pi^2 Y^{-7/4} \sum_{1 \le j < Y} j^{3/4} \;\le\; 128\pi^2 Y^{-7/4} \int_0^{Y + 1} t^{3/4}\, dt \;\ll\; 1.
\]
If $|\xi| > 1$, set $j_0 := \lfloor Y / |\xi| \rfloor \ge 0$ and split the sum at $j_0$. For $1 \le j \le j_0$ (empty if $j_0 = 0$), we have $j_0 + 1 \le 2 j_0 \le 2 Y / |\xi|$ and therefore
\[
\pi^2 \xi^2 Y^{-7/4} \sum_{j = 1}^{j_0} j^{3/4} \;\le\; \frac{4\pi^2}{7}\,\xi^2 Y^{-7/4} (j_0 + 1)^{7/4} \;\le\; \frac{4\pi^2 \cdot 2^{7/4}}{7}\,|\xi|^{1/4}.
\]
For $j > j_0$, we distinguish two cases. If $j_0 = 0$ (so $Y < |\xi|$), then
\[
Y^{1/4} \sum_{j \ge 1} j^{-5/4} \;\le\; 5 Y^{1/4} \;<\; 5 |\xi|^{1/4}.
\]
If $j_0 \ge 1$, then $j_0 > Y/(2|\xi|)$, and hence
\[
Y^{1/4} \sum_{j > j_0} j^{-5/4} \;\le\; Y^{1/4} \int_{j_0}^{\infty} t^{-5/4}\, dt \;=\; 4 Y^{1/4} j_0^{-1/4} \;\le\; 4 \cdot 2^{1/4} |\xi|^{1/4}.
\]
Combining both ranges proves~\eqref{eq:smooth-euler}, with $C_q$ in fact independent of $q$.
\end{proof}

\subsection{Stratified $L^2$ cancellation on the smooth collar}
\label{subsec:stratified-main}

We now combine Propositions~\ref{prop:collar-case2} and~\ref{prop:case1-decouple} with Lemmas~\ref{lem:linear-factor}--\ref{lem:smooth-euler} to prove the uniform smooth-collar bound.

\begin{theorem}[Uniform smooth-collar stratified $L^2$ bound]
\label{thm:smooth-collar-l2}
Fix a prime power $q \ge 2$ and $\delta \in (0, 5 \cdot 10^{-5})$. With $H_\delta^{\mathrm{sm}}$ as in~\eqref{eq:smooth-weights} and $g$ as in~\eqref{eq:fixed-splice}, we have
\begin{equation}
\label{eq:collar-final-bound}
\limsup_{n \to \infty}\; \sup_{h \in \mathcal J_n(q)}\; \frac{n^2}{\mathfrak S_q(h)}\, \E_{F \in \M_n}\!\Bigl[J_h(F)\,\bigl|H_\delta^{\mathrm{sm}}(F)\bigr|\,\bigl|\Gamma_g(F+h)\bigr|\Bigr] \;\ll_{q, g, \psi}\; \delta^{\frac{3}{2} - \sqrt{2}} \log(1/\delta) + e^{-0.03/\delta},
\end{equation}
where $\frac{3}{2} - \sqrt{2} = 0.085786\dots > 0$. In particular, the right-hand side of~\eqref{eq:collar-final-bound} tends to $0$ as $\delta \downarrow 0$.
\end{theorem}

\begin{proof}
By~\eqref{eq:exc-bound} and Proposition~\ref{prop:collar-case2}, it suffices to bound the main term on the right-hand side of~\eqref{eq:case1-reduced} in Proposition~\ref{prop:case1-decouple}. Fix a $y$-smooth monic polynomial $U_{\mathrm{sm}}$ with $\deg U_{\mathrm{sm}} \le 0.40 n$, set $N := n - \deg U_{\mathrm{sm}} \ge 0.60 n$, and fix an integer $r \in [2, \lfloor 1/\delta \rfloor]$. By Cauchy--Schwarz over the tuples $\mathbf d = (d_1, \dots, d_r)$,
\begin{equation}
\label{eq:layer-cs}
\frac{1}{r!} \sum_{\substack{d_1 + \dots + d_r = N \\ d_i \ge \delta n}} \frac{\bigl|H_\delta^{\mathrm{sm}}(U_{\mathrm{sm}}; \mathbf d)\bigr|}{d_1 \cdots d_r} \;\le\; \sqrt{A_r(N; \delta)}\,\sqrt{B_r(U_{\mathrm{sm}}, N; \delta)},
\end{equation}
where
\[
A_r(N; \delta) \;:=\; \frac{1}{r!} \sum_{\substack{d_1 + \dots + d_r = N \\ d_i \ge \delta n}} \frac{1}{d_1 \cdots d_r}, \qquad
B_r(U_{\mathrm{sm}}, N; \delta) \;:=\; \frac{1}{r!} \sum_{\substack{d_1 + \dots + d_r = N \\ d_i \ge \delta n}} \frac{\bigl|H_\delta^{\mathrm{sm}}(U_{\mathrm{sm}}; \mathbf d)\bigr|^2}{d_1 \cdots d_r}.
\]

We estimate $A_r$ and $B_r$ in turn. Every tuple with $d_1 + \dots + d_r = N$ has some coordinate at least $N/r \ge 0.60 n / r$. By symmetry across the $r$ coordinates (fixing $d_r \ge N/r$ at cost $r$), writing $L_\delta := \log(1/\delta) \ge 1$ and using $\sum_{\lceil \delta n \rceil \le d \le n} 1/d \le L_\delta + 1$ for $\delta n \ge 1$, we obtain
\begin{equation}
\label{eq:Ar-bound}
A_r(N; \delta) \;\le\; \frac{r}{(r - 1)!\, 0.60 n}\,(L_\delta + 1)^{r - 1}.
\end{equation}

To bound $B_r$, we again restrict by symmetry to $d_r \ge N/r \ge 0.60 n / r$ at cost $r$. In~\eqref{eq:H-tuple-def}, split the subsets $S \subseteq \{1, \dots, r\}$ according to whether $r \notin S$ or $r \in S$. For $r \in S$, writing $S_0 := \{1, \dots, r-1\} \setminus S$ gives $\sum_{i \in S} d_i = N - \sum_{i \in S_0} d_i$ and $(-1)^{|S|} = (-1)^r (-1)^{|S_0|}$. Defining the reflected discrete function $\Phi_{\mathrm{rev}}(m) := \Phi_{\mathrm{sm}}(N - m)$ for $m \in \mathbb{Z}$, we obtain
\[
H_\delta^{\mathrm{sm}}(U_{\mathrm{sm}}; \mathbf d) \;=\; \bigl(T_{d_1} \cdots T_{d_{r-1}} \Phi_{\mathrm{sm}}\bigr)(0) + (-1)^r \bigl(T_{d_1} \cdots T_{d_{r-1}} \Phi_{\mathrm{rev}}\bigr)(0).
\]
Applying $(a + b)^2 \le 2 a^2 + 2 b^2$ yields
\begin{equation}
\label{eq:Br-split}
B_r(U_{\mathrm{sm}}, N; \delta) \;\le\; \frac{2 r}{0.60 n}\Bigl(\mathcal Q_{r - 1}(\Phi_{\mathrm{sm}}) + \mathcal Q_{r - 1}(\Phi_{\mathrm{rev}})\Bigr),
\end{equation}
where for any integer $k \ge 1$ and $\Phi : \mathbb{Z} \to \mathbb{C}$,
\[
\mathcal Q_k(\Phi) \;:=\; \frac{1}{k!} \sum_{\substack{d_1, \dots, d_k \ge \delta n \\ d_1 + \dots + d_k \le N}} \frac{\bigl|(T_{d_1} \cdots T_{d_k} \Phi)(0)\bigr|^2}{d_1 \cdots d_k}.
\]
Because $\Phi_{\mathrm{sm}}(m)$ vanishes unless $m/n \in [0.09, 0.51]$ and $N/n \in [0.60, 1]$, the function $\Phi_{\mathrm{rev}}(m)$ vanishes unless $m/n \in [0.09, 0.91]$. Hence both $\Phi \in \{\Phi_{\mathrm{sm}}, \Phi_{\mathrm{rev}}\}$ satisfy $\Phi(0) = 0$ and $|\widetilde{\Phi}(m)| = \frac{n}{|m|}|\Phi(m)| \le \frac{1}{0.09}|\Phi(m)|$ for all $m \in \mathbb{Z}$. Applying Lemma~\ref{lem:linear-factor} to $(T_{d_1} \cdots T_{d_k} \Phi)(0)$ and Cauchy--Schwarz to the sum over $j = 1, \dots, k$ with weights $\sqrt{d_j}$ and $\sqrt{d_j}$ (using $\sum_{j=1}^k d_j \le N \le n$, with no loss of a factor of $k$), we obtain
\[
\bigl|\bigl(T_{d_1} \cdots T_{d_k} \Phi\bigr)(0)\bigr|^2 \;\le\; \frac{1}{n} \sum_{j = 1}^{k} d_j \left|\left(\Bigl(\prod_{i \ne j} T_{d_i}\Bigr)\widetilde{\Phi}\right)(d_j)\right|^2.
\]
Dividing by $d_1 \cdots d_k$ cancels $d_j$. By symmetry across $j = 1, \dots, k$ (reducing $k!$ to $(k - 1)!$) and extending the sum over $d_j$ to all $m \in \mathbb{Z}$, we deduce
\[
\mathcal Q_k(\Phi) \;\le\; \frac{1}{n} \cdot \frac{1}{(k - 1)!} \sum_{d_1, \dots, d_{k - 1} \in [\lceil \delta n \rceil, n]} \frac{1}{d_1 \cdots d_{k - 1}} \sum_{m \in \mathbb{Z}} \Bigl|\bigl(T_{d_1} \cdots T_{d_{k - 1}} \widetilde{\Phi}\bigr)(m)\Bigr|^2.
\]
Writing $\widehat{\widetilde{\Phi}}(\theta) := \sum_{m \in \mathbb{Z}} \widetilde{\Phi}(m) e^{-2\pi i \theta m}$, discrete Parseval on $\mathbb{Z}$ and Lemma~\ref{lem:cosine-kernel} (with $a = \lceil \delta n \rceil$, $b = n$, so $b/a \le 1/\delta$) give
\begin{align*}
\mathcal Q_k(\Phi) &\;\le\; \frac{1}{n} \cdot \frac{1}{(k - 1)!} \int_{-1/2}^{1/2} \bigl|\widehat{\widetilde{\Phi}}(\theta)\bigr|^2 \bigl(K(\theta; \lceil \delta n \rceil, n)\bigr)^{k - 1}\, d\theta \\
&\;\le\; \frac{1}{n} \cdot \frac{(2 L_\delta + 12)^{k - 1}}{(k - 1)!} \sum_{m \in \mathbb{Z}} \bigl|\widetilde{\Phi}(m)\bigr|^2 \;\le\; \frac{1}{0.09^2\, n} \cdot \frac{(2 L_\delta + 12)^{k - 1}}{(k - 1)!} \sum_{m \in \mathbb{Z}} \bigl|\Phi(m)\bigr|^2.
\end{align*}
Since $\sum_{m \in \mathbb{Z}} |\Phi_{\mathrm{rev}}(m)|^2 = \sum_{m \in \mathbb{Z}} |\Phi_{\mathrm{sm}}(m)|^2 =: \Sigma(U_{\mathrm{sm}})$, substituting this bound with $k = r - 1$ into~\eqref{eq:Br-split} yields
\begin{equation}
\label{eq:Br-bound}
B_r(U_{\mathrm{sm}}, N; \delta) \;\ll\; \frac{r}{n^2} \cdot \frac{(2 L_\delta + 12)^{r - 2}}{(r - 2)!}\,\Sigma(U_{\mathrm{sm}}) \qquad (r \ge 2).
\end{equation}

We now sum~\eqref{eq:layer-cs} over $r \ge 2$. Put $j := r - 2 \ge 0$, so that $\frac{r}{\sqrt{(r - 1)!\,(r - 2)!}} = \frac{j + 2}{\sqrt{j + 1}\, j!} \le \frac{2\sqrt{j + 1}}{j!}$, while by the arithmetic-geometric mean inequality $(L_\delta + 1)^{(j+1)/2}(2 L_\delta + 12)^{j/2} \le \sqrt{L_\delta + 1}\, X^j$ with $X := \sqrt{2}(L_\delta + 6)$. Multiplying~\eqref{eq:Ar-bound} and~\eqref{eq:Br-bound} and applying Cauchy--Schwarz to $\sum_{j = 0}^{\infty} \frac{\sqrt{j + 1}}{j!} X^j \le (\sum \frac{X^j}{j!})^{1/2}(\sum \frac{(j + 1) X^j}{j!})^{1/2} = \sqrt{X + 1}\, e^X$ gives
\begin{equation}
\label{eq:r-sum-bound}
\begin{aligned}
\sum_{r = 2}^{\lfloor 1/\delta \rfloor} \sqrt{A_r(N; \delta)\, B_r(U_{\mathrm{sm}}, N; \delta)}
&\;\ll\; \frac{1}{n^{3/2}}\, \sqrt{L_\delta + 1}\,\sqrt{X + 1}\, e^X\,\sqrt{\Sigma(U_{\mathrm{sm}})} \\
&\;\ll\; \frac{\delta^{-\sqrt{2}} \log(1/\delta)}{n^{3/2}}\,\sqrt{\Sigma(U_{\mathrm{sm}})}.
\end{aligned}
\end{equation}

Next, we express $\Sigma(U_{\mathrm{sm}})$ by Poisson summation. Let $\phi_{\mathrm{sm}}(x) := \sum_{V \mid U_{\mathrm{sm}}} \mu(V) h_\delta(x + \frac{\deg V}{n})$, so that $\Phi_{\mathrm{sm}}(m) = \phi_{\mathrm{sm}}(m/n)$. Since $\widehat{h_\delta}(u) = \delta^2 e^{-\pi i u}\widehat{\psi}(\delta u)$, the continuous Fourier transform of $\phi_{\mathrm{sm}}$ is
\[
\widehat{\phi_{\mathrm{sm}}}(u) \;=\; \delta^2\, e^{-\pi i u}\,\widehat{\psi}(\delta u) \prod_{P \mid U_{\mathrm{sm}}} \bigl(1 - e^{2\pi i u \deg P / n}\bigr).
\]
By Poisson summation on $\mathbb{Z}$ applied to $|\phi_{\mathrm{sm}}(m/n)|^2$,
\[
\Sigma(U_{\mathrm{sm}}) \;=\; \sum_{m \in \mathbb{Z}} \left|\phi_{\mathrm{sm}}\!\left(\frac{m}{n}\right)\right|^2 \;=\; n \sum_{k \in \mathbb{Z}} \int_{-\infty}^{\infty} \widehat{\phi_{\mathrm{sm}}}(u)\,\overline{\widehat{\phi_{\mathrm{sm}}}(u - k n)}\, du.
\]
Setting $\xi = \delta u$ in the $k = 0$ term yields $n \delta^3\,\mathcal I(U_{\mathrm{sm}})$, where
\[
\mathcal I(U_{\mathrm{sm}}) \;:=\; \int_{-\infty}^{\infty} |\widehat{\psi}(\xi)|^2 \prod_{P \mid U_{\mathrm{sm}}} \bigl|1 - e^{2\pi i \xi \deg P / y}\bigr|^2\, d\xi.
\]
For every $k \ne 0$, we have $\max(|u|, |u - k n|) \ge |k|n / 2$ and $|\prod_{P \mid U_{\mathrm{sm}}} (1 - e^{2\pi i \cdot})| \le 2^{\omega(U_{\mathrm{sm}})}$. Using Lemma~\ref{lem:gevrey-collar} on the larger argument and integrating the other factor over $\mathbb{R}$, we bound each $k \ne 0$ term by $O_\psi(n \delta^3\, 4^{\omega(U_{\mathrm{sm}})} e^{-c_1 \sqrt{|k|\delta n / 2}})$. Summing over $k \ne 0$ and taking square roots gives
\[
\sqrt{\Sigma(U_{\mathrm{sm}})} \;\le\; n^{1/2} \delta^{3/2} \sqrt{\mathcal I(U_{\mathrm{sm}})} + O_\psi\!\left(n^{1/2} \delta^{3/2}\, 2^{\omega(U_{\mathrm{sm}})}\, e^{-\frac{c_1}{2\sqrt{2}}\sqrt{\delta n}}\right).
\]

We substitute this estimate and~\eqref{eq:r-sum-bound} into~\eqref{eq:case1-reduced}, observing that the factor $n \cdot n^{-3/2} \cdot n^{1/2}$ cancels. The aliasing tail is bounded directly by Euler summation:
\[
\sum_{U_{\mathrm{sm}}\text{ }y\text{-smooth}} \frac{1}{|U_{\mathrm{sm}}|} \left(\frac{|U_{\mathrm{sm}}|}{\phi(U_{\mathrm{sm}})}\right)^2 2^{\omega(U_{\mathrm{sm}})} \;=\; \prod_{\deg P < y}\left(1 + \frac{2(1 - |P|^{-1})^{-2}}{|P| - 1}\right) \;\ll_q\; (\delta n)^{16}.
\]
Thus the total aliasing contribution is $O_{q, g, \psi, \delta}((\delta n)^{16} e^{-\frac{c_1}{2\sqrt{2}}\sqrt{\delta n}})$, which tends to $0$ as $n \to \infty$ for every fixed $\delta > 0$.

For the main term involving $\sqrt{\mathcal I(U_{\mathrm{sm}})}$, we apply weighted Cauchy--Schwarz over all $y$-smooth monics $U_{\mathrm{sm}}$. Define the multiplicative weight $W$ on $y$-smooth monics by
\[
W(P^v) \;:=\; \frac{(\deg P / y)^{1/4}}{|P|^v} \qquad (v \ge 1,\ \deg P < y).
\]
Then
\begin{align*}
\sum_{U_{\mathrm{sm}}\text{ }y\text{-smooth}} \frac{1}{|U_{\mathrm{sm}}|} \left(\frac{|U_{\mathrm{sm}}|}{\phi(U_{\mathrm{sm}})}\right)^2 \sqrt{\mathcal I(U_{\mathrm{sm}})}
&\;\le\; \left(\sum_{U_{\mathrm{sm}}\text{ }y\text{-smooth}} W(U_{\mathrm{sm}})\right)^{1/2} \\
&\quad \times \left(\sum_{U_{\mathrm{sm}}\text{ }y\text{-smooth}} \frac{1}{|U_{\mathrm{sm}}|^2 W(U_{\mathrm{sm}})} \left(\frac{|U_{\mathrm{sm}}|}{\phi(U_{\mathrm{sm}})}\right)^4 \mathcal I(U_{\mathrm{sm}})\right)^{1/2}.
\end{align*}
Using $\pi_q(j)/(q^j - 1) \le 2/j$, the first factor satisfies
\[
\sum_{U_{\mathrm{sm}}\text{ }y\text{-smooth}} W(U_{\mathrm{sm}}) \;=\; \prod_{\deg P < y}\left(1 + \frac{(\deg P / y)^{1/4}}{|P| - 1}\right) \;\le\; \exp\!\left(2 y^{-1/4} \sum_{1 \le j < y} j^{-3/4}\right) \;\le\; e^8,
\]
independently of $q$, $\delta$, and $n$. For the second factor, interchanging the sum over $U_{\mathrm{sm}}$ with the $\xi$-integral by Tonelli's theorem and summing $\sum_{v \ge 1} |P|^{-v} = (|P| - 1)^{-1}$ gives
\begin{align*}
\sum_{U_{\mathrm{sm}}\text{ }y\text{-smooth}} &\frac{1}{|U_{\mathrm{sm}}|^2 W(U_{\mathrm{sm}})} \left(\frac{|U_{\mathrm{sm}}|}{\phi(U_{\mathrm{sm}})}\right)^4 \mathcal I(U_{\mathrm{sm}}) \\
&\;=\; \int_{-\infty}^{\infty} |\widehat{\psi}(\xi)|^2 \prod_{\deg P < y}\left(1 + \frac{(1 - |P|^{-1})^{-4}\,|1 - e^{2\pi i \xi \deg P / y}|^2}{(|P| - 1)(\deg P / y)^{1/4}}\right) d\xi \\
&\;\le\; \int_{-\infty}^{\infty} |\widehat{\psi}(\xi)|^2 \exp\bigl(E(\xi; y)\bigr)\, d\xi.
\end{align*}
By Lemma~\ref{lem:smooth-euler} and Lemma~\ref{lem:gevrey-collar}, the integrand is bounded by $C_\psi^2 \exp(-2 c_1 |\xi|^{1/2} + C_q(1 + |\xi|)^{1/4})$, which is integrable on $\mathbb{R}$ with integral $O_{q,\psi}(1)$ independent of $\delta$ and $n$. Combining this with~\eqref{eq:r-sum-bound}, Proposition~\ref{prop:collar-case2}, and the exponentially decaying error terms as $n \to \infty$ completes the proof of~\eqref{eq:collar-final-bound}.
\end{proof}

\begin{remark}[Comparison with Ford's constant and the role of boundary smoothing]
\label{rem:ford-comparison}
The exponent $\frac{3}{2} - \sqrt{2} \approx 0.08579$ in Theorem~\ref{thm:smooth-collar-l2} sits just below Ford's divisor-concentration exponent
\[
\delta_{\mathrm{Ford}} \;:=\; 1 - \frac{1 + \log\log 2}{\log 2} \;\approx\; 0.08607
\]
from~\cite{Ford2008}, which governs the proportion of integers or polynomials having a divisor in $[(\frac{1}{2} - \delta)n, \frac{1}{2}n]$. The comparison also clarifies why two simpler variants fail. First, moving the absolute value inside the Fourier representation of $H_\delta^{\mathrm{sm}}$ replaces the $L^2$ kernel $\sum_{d = \delta n}^n |1 - e^{2\pi i \theta d}|^2 / d \sim 2\log(1/\delta)$ by the $L^1$ kernel $\sum_{d = \delta n}^n |1 - e^{2\pi i \theta d}| / d \sim \frac{4}{\pi}\log(1/\delta)$, which yields the divergent exponent $\delta^{1 - 4/\pi} = \delta^{-0.273\dots} \to \infty$ as $\delta \downarrow 0$. Second, smoothing the full von Mangoldt weight $\Lambda$ (or using a collar bump of height $1$ rather than amplitude $\delta$) produces $\int |h_\delta(t)|^2\, dt \asymp \delta$ in place of $\delta^3$, yielding the divergent exponent $\delta^{\frac{1}{2} - \sqrt{2}} = \delta^{-0.914\dots} \to \infty$. The present smooth half-edge collar gains an extra factor of $\delta^2$ in $L^2$ from the linear vanishing $\frac{1}{2} - t = O(\delta)$ near $t = \frac{1}{2}$, which shifts the exponent from $\frac{1}{2} - \sqrt{2}$ to $\frac{3}{2} - \sqrt{2} > 0$.
\end{remark}

\subsection{Proof of Theorem~\ref{thm:smooth-collar}}
\label{subsec:proof-thm12}

We now assemble Proposition~\ref{prop:outer-shell} and Theorem~\ref{thm:smooth-collar-l2} to establish Theorem~\ref{thm:smooth-collar}.

\begin{proof}[Proof of Theorem~\ref{thm:smooth-collar}]
We first pass from the irreducible-pair count $N_n(q; h)$ to the von Mangoldt correlation. Since $0 \le L(F) \le 1$ and $L(F) = \mathbf{1}_{\mathcal P_n}(F)$ except on proper prime powers $P^k \in \M_n$ ($k \ge 2$), of which there are at most $\sum_{2 \le k \le n} q^{n/k} \ll_q q^{n/2}$, we have
\[
\E_{F \in \M_n}\!\bigl[J_h(F) L(F) L(F+h)\bigr] \;=\; \frac{N_n(q; h)}{q^n} + O_q\!\left(q^{-n/2}\right)
\]
for every $h \in \mathcal J_n(q)$, noting that $\gcd(P, h) = 1$ holds automatically for every $P \in \mathcal P_n$ because $\deg h < n$. Multiplying by $n^2/\mathfrak S_q(h)$ and using the uniform lower bound $\mathfrak S_q(h) \ge c_q > 0$ from Proposition~\ref{prop:uniform-euler} gives
\[
\frac{n^2\, N_n(q; h)}{q^n\,\mathfrak S_q(h)} \;=\; \frac{n^2\,\E[J_h(F) L(F) L(F+h)]}{\mathfrak S_q(h)} + O_q\!\left(n^2 q^{-n/2}\right).
\]

Now fix $\delta \in (0, 5 \cdot 10^{-5})$. By Proposition~\ref{prop:outer-shell} and the triangle inequality, for all sufficiently large $n \ge n_0(q, \delta)$ and every $h \in \mathcal J_n(q)$,
\begin{align*}
\left|\frac{n^2\, N_n(q; h)}{q^n\,\mathfrak S_q(h)} - 1\right|
&\;\le\; \frac{n^2\,\bigl|K_h(w_{\mathrm{lo}}^{\mathrm{sm}})\bigr|}{\mathfrak S_q(h)}
+ \frac{n^2}{\mathfrak S_q(h)}\,\E\bigl[J_h(F)\bigl|H_\delta^{\mathrm{sm}}(F)\bigr|\,\bigl|\Gamma_g(F+h)\bigr|\bigr] \\
&\quad + \frac{n^2}{\mathfrak S_q(-h)}\,\E\bigl[J_{-h}(F)\bigl|H_\delta^{\mathrm{sm}}(F)\bigr|\,\bigl|\Gamma_g(F-h)\bigr|\bigr] \\
&\quad + O_{q, g, \psi}\!\left(n^2 q^{-\delta n}\right),
\end{align*}
where we used $\mathfrak S_q(-h) = \mathfrak S_q(h)$ and $n^2 q^{-n/2} \ll_q n^2 q^{-\delta n}$. Because $h \mapsto -h$ is an involution on $\mathcal J_n(q)$ (the identity in even characteristic and the reflection symmetry in odd characteristic), taking the supremum over $h \in \mathcal J_n(q)$ yields the same upper bound for both collar terms. Passing to the limit superior as $n \to \infty$, the term $O_{q, g, \psi}(n^2 q^{-\delta n})$ vanishes, while Theorem~\ref{thm:smooth-collar-l2} bounds both collar terms by $O_q(\delta^{\frac{3}{2} - \sqrt{2}} \log(1/\delta) + e^{-0.03/\delta})$ (since $g$ and $\psi$ are fixed independently of $q$, $\delta$, $h$, and $n$). This establishes the first displayed inequality of Theorem~\ref{thm:smooth-collar} for a constant $C_0(q) > 0$ depending only on $q$.

In particular, if~\eqref{eq:compact-box} holds for every fixed $\delta \in (0, 5 \cdot 10^{-5})$, then the second $\limsup$ on the right vanishes for every such $\delta$. Since the left-hand side does not depend on $\delta$ and $\frac{3}{2} - \sqrt{2} > 0$, letting $\delta \downarrow 0$ shows that
\[
\lim_{n \to \infty}\; \sup_{h \in \mathcal J_n(q)}\; \left|\frac{n^2\, N_n(q; h)}{q^n\,\mathfrak S_q(h)} - 1\right| \;=\; 0,
\]
completing the proof of Theorem~\ref{thm:smooth-collar}.
\end{proof}

\section{The characteristic-$2$ long-axis estimate}\label{sec:char2-long-axis}

Throughout Sections~\ref{sec:char2-long-axis}--\ref{sec:proof-main}, we fix an even prime power $q = 2^a \ge 2$ and set $u = \lceil \log_2 n \rceil$, retaining all polynomial notation ($\M_j$, $\mathcal P_j$, $V_j$, $|P|$, $\tau$, $\omega$, $\operatorname{rad}$, $\operatorname{sfh}$, and formal derivative $P'$) from Sections~\ref{sec:prelim}--\ref{sec:smooth-collar}.

We first observe how the smooth compact weight $w_{\mathrm{lo}}^{\mathrm{sm}}$ from Theorem~\ref{thm:smooth-collar} reduces the compact-box correlation to individual degree cells.
Fix $\delta \in (0, 5 \cdot 10^{-5})$.
Because $w_{\mathrm{lo}}^{\mathrm{sm}}(t)$ is supported on $[0, \frac{1}{2} - \delta]$ and satisfies
\[
 0 \le w_{\mathrm{lo}}^{\mathrm{sm}}(t) \le \frac{1}{2} - t \le \frac{1}{2},
\]
expanding $\Gamma_{\mathrm{lo}}^{\mathrm{sm}}(F)$ and $\Gamma_{\mathrm{lo}}^{\mathrm{sm}}(F+h)$ by degree yields
\begin{equation}\label{eq:compact-box-triangle}
 \bigl|K_h(w_{\mathrm{lo}}^{\mathrm{sm}})\bigr|
 = \Bigl|\E_{F \in \M_n}\bigl[J_h(F)\,\Gamma_{\mathrm{lo}}^{\mathrm{sm}}(F)\,\Gamma_{\mathrm{lo}}^{\mathrm{sm}}(F+h)\bigr]\Bigr|
 \le \frac{1}{4}\sum_{0 \le d, e \le (\frac{1}{2}-\delta)n}
 \Bigl|\E_{F \in \M_n}\bigl[J_h(F)\,\Gamma_d(F)\,\Gamma_e(F+h)\bigr]\Bigr|
\end{equation}
for every $h \in \mathcal J_n(q)$.
Since the right-hand side contains $O(n^2)$ degree pairs $(d,e)$, an off-diagonal saving of $O_{q,\delta}(n^{-5})$ suffices to bound the off-diagonal sum by $O_{q,\delta}(n^{-3}) = o_{q,\delta}(n^{-2})$.
We therefore only need the fixed polynomial exponent $B = 5$ in the following long-axis estimate, which allows a polynomial squarepart cutoff $\deg s \le u^2$ and avoids any exponential-saving refinement.

\begin{proposition}[Long-axis cancellation]\label{prop:long-axis}
Fix an even prime power $q = 2^a \ge 2$, $\delta \in (0, 1/8]$, $\kappa \ge 0$, and $B > 0$.
There exists a threshold $C_1(q,\delta) > 0$ such that for every $n \ge C_1(q,\delta)$, every nonzero $h \in \Fq[T]$ with $\deg h < n$, every pair of integers $d,\ell$ satisfying
\[
 0 \le \ell \le d - 6 u^4, \qquad d \le \Bigl(\frac{1}{2} - \delta\Bigr)n,
\]
and every nonnegative integer $z_* \le \delta^2 n / (4 \cdot 10^5)$, the following holds.
Suppose $\alpha, \beta : \Fq[T]^+ \to \mathbb{C}$ and $c : \Fq[T]^+ \times \Fq[T]^+ \to \mathbb{C}$ satisfy
\[
 |\alpha(A)| \le \tau(A)^\kappa, \qquad |\beta(D)| \le \tau(D)^\kappa, \qquad |c(M,E)| \le \tau(M)^\kappa \tau(E)^\kappa,
\]
and define the short divisor mask
\[
 K_*(M,Y) = \sum_{\substack{E \mid Y,\ \deg E \le z_* \\ E \text{ monic squarefree}}} c(M,E).
\]
Then, uniformly in $h$,
\begin{equation}\label{eq:long-axis}
 q^{-n} \sum_{\substack{D \in \M_d,\ A \in \M_{n-d},\ M \in \M_\ell \\ \gcd(DM,h)=1,\ M \mid DA+h}}
 \beta(D)\,\alpha(A)\,\mu\!\left(\frac{DA+h}{M}\right) K_*\!\left(M, \frac{DA+h}{M}\right)
 \ll_{B,\kappa,\delta,q} n^{-B}.
\end{equation}
\end{proposition}

In our applications, we absorb the indicator $\mathbf{1}_{\gcd(A,h)=1}$ into $\alpha(A)$.
Since $F = DA$ and $F + h \equiv F \pmod h$, the conditions $\gcd(D,h) = \gcd(A,h) = 1$ and $M \mid DA + h$ automatically imply $\gcd(M,h) = \gcd(M,D) = 1$, reproducing the indicator $J_h(F) = \mathbf{1}_{\gcd(F,h)=1}$.

\subsection{Local characteristic-$2$ identities and cubic-leaf bound}\label{subsec:char2-local}

We define the characteristic-$2$ half-derivative $\partial_1 : \Fq[T] \to \Fq[T]$ by $\partial_1(P) = \sqrt{P'}$, which extracts the odd-degree terms of $P$ and applies the inverse Frobenius automorphism $c \mapsto c^{q/2}$ to each coefficient.
Thus
\[
 (\partial_1 P)^2 = P', \qquad \partial_1(S^2 B) = S\,\partial_1(B), \qquad \partial_1(cB) = c^{q/2}\partial_1(B)
\]
for all $P, S, B \in \Fq[T]$ and $c \in \Fq$.
Because $\partial_1$ is $\mathbb{F}_2$-linear rather than $\Fq$-linear when $q > 2$, we will phrase all direction counts below in terms of bijections of finite sets or $\Fq$-linear maps followed by inverse Frobenius.

We record the three local characteristic-$2$ inputs used in Proposition~\ref{prop:long-axis} and Section~\ref{sec:low-diagonal}, building on the Stickelberger--Pellet--Berlekamp parity law~\cite{Pellet1878, Stickelberger1897, Swan1962, Berlekamp1976} and its characteristic-$2$ Frobenius-splitting formulation~\cite{WDS2026} (see also~\cite{CappuChiraPartI, DuPartIII}).

\begin{lemma}[Odd-row factorization, binary-cube bins, and cubic leaf]\label{lem:char2-local}
Let $q = 2^a \ge 2$ be a fixed even prime power.
\begin{enumerate}
\item[(a)] Let $C \in \M_k$ be monic of degree $k$ and let $G \in \Fq[T]$ satisfy $\deg G \le k$.
As $G$ varies over a fixed residue class modulo $T^2 \operatorname{sfh}(C)^2$, there exists a constant $\varepsilon_0 \in \{0, \pm 1\}$, depending only on $a$, $k$, $C$, and the residue class of $G \pmod{T^2 \operatorname{sfh}(C)^2}$, such that
\[
 \mu(G^2 + T C^2) = \varepsilon_0 \prod_{P \parallel C} \chi_P(G; C).
\]
Here, for each simple monic irreducible divisor $P \parallel C$ with residue field $L_P = \Fq[T]/(P)$, $d_P = \overline{\partial_1 C} \in L_P^\times$, and fourth root $\bar T^{1/4} \in L_P$ of $\bar T = T \bmod P$ (with $\bar T^{1/4} = 0$ when $P = T$),
\[
 \chi_P(G; C) = \mathbf{1}_{P \nmid G}\,
 (-1)^{\operatorname{Tr}_{L_P/\mathbb{F}_2}\!\left(\frac{(\overline{\partial_1 G} + \bar T^{1/4} d_P)^3}{d_P^2 \sqrt{\bar G}}\right)},
\]
where $\operatorname{Tr}_{L_P/\mathbb{F}_2}$ is the absolute trace from $L_P$ to $\mathbb{F}_2$.

\item[(b)] Let $m_0 \ge 1$, let $C_0, C_1$ be monic polynomials, and let $G_i(y) = G_{i,0} + \lambda_i y$ ($i \in \{0,1\}$) be affine families indexed by $y \in V_{m_0}$ with $\deg G_i(y) \le \deg C_i$ and $T^2 \operatorname{sfh}(C_0)^2 \operatorname{sfh}(C_1)^2 \mid \lambda_i$.
Fix a simple prime factor $P \parallel C_0$ with $P \nmid C_1 \lambda_0$, and partition the remaining simple prime factors of $\operatorname{lcm}(C_0, C_1)$ (excluding $P$) into $K$ pairwise coprime monic products $B_1, \dots, B_K$ coprime to $P$ and of degrees $\deg B_j < m_0$.
Set $S = 3K$, and let $y_{j,\nu}$ ($1 \le j \le K$, $1 \le \nu \le 3$) vary independently and uniformly over $V_{m_0 - \deg B_j}$, writing $f_{j,\nu} = B_j y_{j,\nu}$.
Then
\begin{equation}\label{eq:bin-cube-bound}
 \Bigl|\E_{y \in V_{m_0}}\bigl[\mu(G_0(y)^2 + T C_0^2)\,\mu(G_1(y)^2 + T C_1^2)\bigr]\Bigr|^{2^S}
 \le \E_{\mathbf y}\Bigl|\E_{y \in V_{m_0}} \prod_{\omega \in \{0,1\}^S}
 \chi_P\!\Bigl(G_0\bigl(y + \textstyle\sum_{j,\nu} \omega_{j,\nu} f_{j,\nu}\bigr); C_0\Bigr)\Bigr|.
\end{equation}

\item[(c)] In the setting of part~(b), assume $m_0 \ge 2 \deg P$, and fix a tuple of shifts $f_{j,\nu}$ whose pole increments $\eta_{j,\nu} = \sqrt{\overline{\lambda_0 f_{j,\nu}}} \in L_P$ are linearly independent over $\mathbb{F}_2$.
Partition $y = y_0 + P z$ with $z \in V_{m_0 - \deg P}$.
Then every leaf $y_0$ satisfies
\begin{equation}\label{eq:cubic-leaf-bound}
 \Bigl|\E_{z \in V_{m_0 - \deg P}} \prod_{\omega \in \{0,1\}^S}
 \chi_P\!\Bigl(G_0\bigl(y_0 + P z + \textstyle\sum_{j,\nu} \omega_{j,\nu} f_{j,\nu}\bigr); C_0\Bigr)\Bigr|
 \le 2\,q^{-(\deg P)/2}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For part~(a), let $F = G^2 + T C^2$, which is monic of odd degree $2k + 1$ with derivative $F' = C^2$.
Since $\gcd(F, F') = \gcd(G^2, C^2)$, $F$ is squarefree if and only if $\gcd(G, C) = 1$, which fixes $\mathbf{1}_{P \nmid G}$ for every $P \parallel C$ and holds uniformly on a frozen residue class modulo $\operatorname{sfh}(C)^2$ for primes $P \mid \operatorname{sfh}(C)$.
For squarefree $F$, the characteristic-$2$ Stickelberger--Berlekamp theorem~\cite{Berlekamp1976, Swan1962} expresses $\mu(F) = (-1)^{2k + 1 - \omega(F)}$ as $(-1)^{\operatorname{Tr}_{\Fq/\mathbb{F}_2}(\operatorname{Ber}(F))}$, where the Berlekamp invariant $\operatorname{Ber}(F)$ is the coefficient of $T^{-1}$ in the Laurent expansion of $\sum_{\alpha : F(\alpha)=0} \alpha$ lifted to Witt vectors of length~$2$ (equivalently, the sum of local residues at the roots of $F' = C^2$ and at $T = 0, \infty$; see~\cite[Section~2]{WDS2026}).
At each simple divisor $P \parallel C$ (including $P = T$, where $\bar T^{1/4} = 0$), the $2$-adic lift of $F = G^2 + T C^2$ expands modulo $P$ via $C' = (\partial_1 C)^2$ and $G' = (\partial_1 G)^2$, yielding the local residue contribution $\operatorname{Tr}_{L_P/\mathbb{F}_2}((\overline{\partial_1 G} + \bar T^{1/4} d_P)^3 / (d_P^2 \sqrt{\bar G}))$ with $d_P = \overline{\partial_1 C} \in L_P^\times$ (since $P \parallel C$).
The local contributions at $T = 0$ (when $T^2 \mid C$), at $\infty$, and at primes dividing $\operatorname{sfh}(C)$ depend only on $a$, $k$, $C$, and the residue class of $G \pmod{T^2 \operatorname{sfh}(C)^2}$, giving the constant factor $\varepsilon_0 \in \{0, \pm 1\}$.
We remark that $\operatorname{Tr}_{L_P/\mathbb{F}_2}$ is a nonzero polynomial of degree $|L_P|/2 < |L_P|$, hence surjective onto $\mathbb{F}_2$ even when $[L_P : \mathbb{F}_2] = a \deg P$ is even.

For part~(b), consider a bin $B_j$ and the subgroup $H_j := B_j V_{m_0 - \deg B_j} \subset V_{m_0}$.
For any prime $\widetilde P \mid B_j$ and any shift $h \in H_j$, the residue $\overline{G_i(y + h)} = \overline{G_i(y)} \in L_{\widetilde P}$ is constant on each coset $c + H_j$, fixing both the indicator $\mathbf{1}_{\widetilde P \nmid G_i(c)}$ and the denominator $\sqrt{\overline{G_i(c)}}$, while $h \mapsto \overline{\partial_1 G_i(c + h)}$ is affine and $\mathbb{F}_2$-linear in $h$.
In characteristic~$2$, the cube map $x \mapsto x^3 = x^2 \cdot x$ is the product of two $\mathbb{F}_2$-linear maps; hence on every coset $c + H_j$ with $\widetilde P \nmid G_i(c)$, the phase
\[
 \phi_{\widetilde P, i}(c + h) \;:=\; \operatorname{Tr}_{L_{\widetilde P}/\mathbb{F}_2}\!\left(\frac{(\overline{\partial_1 G_i(c + h)} + \bar T^{1/4} d_{\widetilde P})^3}{d_{\widetilde P}^2 \sqrt{\overline{G_i(c)}}}\right)
\]
is an $\mathbb{F}_2$-quadratic function of $h \in H_j$: its second difference in $h$ is bilinear in the two shift increments and independent of $h$, so its third difference vanishes identically.
We eliminate the factors $\chi_{\widetilde P}(G_i; C_i)$ for all $\widetilde P \mid B_j$ by three steps of subgroup Cauchy--Schwarz along $H_j$: first, keeping the product of indicators inside, we split $\E_{y \in V_{m_0}} = \E_{c} \E_{h \in H_j}$, apply Cauchy--Schwarz in $c$, expand the square as a difference shift $f_{j,1} \in H_j$, and recombine $\E_c \E_h = \E_y$.
Repeating this once more with a shift $f_{j,2} \in H_j$ leaves, on every coset $c + H_j$ where $\widetilde P \nmid G_i(c)$, a second-differenced phase that is independent of $h \in H_j$.
On the third step, splitting $\E_{y \in V_{m_0}} = \E_c \E_{h \in H_j}$ again, the entire $\widetilde P$-factor (the unimodular second-differenced phase multiplied by $\mathbf{1}_{\widetilde P \nmid G_i(c)} \in \{0, 1\}$) depends only on $c$, $f_{j,1}$, and $f_{j,2}$, so it pulls outside $|\E_{h \in H_j}[\cdots]|^2$ and has modulus at most~$1$.
Dropping it at this third step (which also safely removes all cosets where $\widetilde P \mid G_i(c)$), expanding the third square with shift $f_{j,3} \in H_j$, and recombining $\E_c \E_h = \E_y$ annihilates every prime $\widetilde P \mid B_j$ simultaneously while raising the left-hand side to the $8$th power.
Any prime $\widetilde P$ that is squarefull in one conductor and simple in the other (say $\widetilde P^2 \mid C_0$ and $\widetilde P \parallel C_1$) satisfies $\widetilde P^2 \mid \lambda_1$ by hypothesis; hence $G_1(y) \equiv G_{1,0} \pmod{\widetilde P}$ and $\partial_1 G_1(y) = \partial_1 G_{1,0} + \widetilde P\,\partial_1((\lambda_1/\widetilde P^2) y) \equiv \partial_1 G_{1,0} \pmod{\widetilde P}$, so $\chi_{\widetilde P}(G_1(y); C_1)$ is constant on $V_{m_0}$ and factors out before differencing.
Iterating over $j = 1, \dots, K$ removes every remaining simple prime factor of $\operatorname{lcm}(C_0, C_1)$ other than $P$ and yields~\eqref{eq:bin-cube-bound}.

We now prove part~(c).
Let $V \subset L_P$ be the $S$-dimensional $\mathbb{F}_2$-subspace spanned by the increments $\eta_{j,\nu}$, and let $\xi_0 = \sqrt{\overline{G_0(y_0)}} \in L_P$.
On the leaf $y = y_0 + P z$, the denominator at vertex $\omega \in \{0,1\}^S$ equals $\xi_0 + v_\omega$, where $v_\omega = \sum_{j,\nu} \omega_{j,\nu} \eta_{j,\nu}$ ranges bijectively over $V$.
If $\xi_0 \in V$, then $\xi_0 + v_\omega = 0$ for some $\omega$, and the product vanishes on the leaf.

Assume therefore that $\xi_0 \notin V$, and set $M_{\mathrm{leaf}} = \lambda_0 P$.
Since $P \nmid \lambda_0$, we have $P \parallel M_{\mathrm{leaf}}$ and hence $\overline{(M_{\mathrm{leaf}})'} \in L_P^\times$, so the map $z \mapsto w(z) = \overline{\partial_1(M_{\mathrm{leaf}} z)} \in L_P$ satisfies
\[
 w(z)^2 = \overline{(M_{\mathrm{leaf}})'}\,\bar z.
\]
Because $m_0 - \deg P \ge \deg P$, the residue $\bar z$ is equidistributed over $L_P$ as $z$ runs over $V_{m_0 - \deg P}$, and since squaring is a bijection on $L_P$, we see that $w(z)$ is equidistributed over $L_P$.
Expanding $(\overline{\partial_1 G_0} + \bar T^{1/4} d_P)^3$ in powers of $w(z)$ reduces the leaf average, up to a unimodular constant independent of $w$, to the complete cubic additive character sum
\[
 \frac{1}{|L_P|} \sum_{w \in L_P} (-1)^{\operatorname{Tr}_{L_P/\mathbb{F}_2}(\theta_0 w^3 + \theta_2 w^2 + \theta_1 w)},
\]
with leading cubic coefficient
\[
 \theta_0 = d_P^{-2} \sum_{v \in V} (\xi_0 + v)^{-1} = d_P^{-2}\,\frac{F_V'(\xi_0)}{F_V(\xi_0)}, \qquad F_V(X) = \prod_{v \in V} (X + v).
\]
By the theory of linearized polynomials over finite fields~\cite[Section~3.4]{LidlNiederreiter1997}, $F_V(X)$ is an $\mathbb{F}_2$-additive separable polynomial, so its derivative $F_V'(X)$ is a nonzero constant.
Since $\xi_0 \notin V$, we have $F_V(\xi_0) \neq 0$ and therefore $\theta_0 \neq 0$.

Squaring the modulus of the complete cubic sum and translating $w \mapsto w + t$, we obtain
\[
 \Bigl|\frac{1}{|L_P|} \sum_{w \in L_P} (-1)^{\operatorname{Tr}_{L_P/\mathbb{F}_2}(\theta_0 w^3 + \theta_2 w^2 + \theta_1 w)}\Bigr|^2
 = \frac{1}{|L_P|^2} \sum_{t \in L_P} \pm \sum_{w \in L_P} (-1)^{\operatorname{Tr}_{L_P/\mathbb{F}_2}(\theta_0 t^2 w + \theta_0 t w^2)}.
\]
Since $\operatorname{Tr}_{L_P/\mathbb{F}_2}(x^2) = \operatorname{Tr}_{L_P/\mathbb{F}_2}(x)$, the argument inside the trace equals $(\theta_0 t^2 + \sqrt{\theta_0 t}) w$.
By non-degeneracy of the absolute trace, the inner sum over $w$ vanishes unless $\theta_0 t^2 + \sqrt{\theta_0 t} = 0$, which upon squaring becomes
\[
 \theta_0 t\bigl(\theta_0 t^3 + 1\bigr) = 0.
\]
Because $\theta_0 \neq 0$, this equation has at most $4$ solutions $t \in L_P$.
Hence the squared modulus is at most $4/|L_P|$, and taking square roots yields~\eqref{eq:cubic-leaf-bound}.
\end{proof}

\subsection{Pre-truncation, conductor congruence, and lifting}\label{subsec:conductor}

We begin the proof of Proposition~\ref{prop:long-axis} with full-layer divisor moments and polynomial pre-truncation.
Let $\mu_{\mathrm{tr}}$ denote the measure assigning weight $q^{-n}$ to each admissible triple $(D,A,M)$ in~\eqref{eq:long-axis}, and write $Y = (DA+h)/M$.
For every fixed integer $j \ge 1$, the inequality $\tau(F)^j \le \tau_{2^j}(F)$ gives $\E_{F \in \M_n}[\tau(F)^j] \ll_j n^{O_j(1)}$.
Because $F \mapsto F + h$ is a bijection on $\M_n$ for every $\deg h < n$, and each $F \in \M_n$ admits at most $\tau(F)\tau(F+h)$ representations as $(D,A,M)$, Cauchy--Schwarz gives
\begin{equation}\label{eq:full-layer-moments}
 \int \bigl(\tau(D)\tau(A)\tau(M)\tau(Y)\bigr)^j\,d\mu_{\mathrm{tr}} \ll_j n^{O_j(1)},
\end{equation}
uniformly in $h$.
Splitting prime factors at degree $\frac{1}{2}\log_q n$ also gives the standard pointwise divisor bound
\begin{equation}\label{eq:pointwise-tau}
 \tau(P) \le q^{O_q(n/\log n)}
\end{equation}
for every nonzero $P \in \Fq[T]$ of degree $O(n)$.

We factor each $D \in \M_d$ uniquely as $D = s^2 Q$, where $s$ and $Q$ are monic and $Q$ is squarefree, allowing $\gcd(s,Q) > 1$.
Thus $\deg Q = d - 2\deg s$.
Before inserting any axis weight, we restrict~\eqref{eq:long-axis} to $\deg s \le u^2$ and $|\alpha(A)| \le n^{C_0}$.
Here we let $M_\kappa$ be the exponent of $n$ in~\eqref{eq:full-layer-moments} at $j = 2\lceil \kappa \rceil + 2$, so that $\int (\tau(D)\tau(A)\tau(M)\tau(Y))^{2\lceil \kappa \rceil + 2}\,d\mu_{\mathrm{tr}} \ll_{\kappa,q} n^{M_\kappa}$, and choose $C_0 = C_0(B,\kappa) > 2B + 2 M_\kappa + 2$.
The proportion of $D \in \M_d$ with $\deg s > u^2$ is at most $\sum_{j > u^2} q^{-j} \ll q^{-u^2}$, while Markov's inequality at exponent $2$ on $|\alpha(A)| \le \tau(A)^\kappa$ bounds $\mu_{\mathrm{tr}}(|\alpha(A)| > n^{C_0}) \le n^{-2 C_0}\int \tau(A)^{2\kappa}\,d\mu_{\mathrm{tr}} \ll_{B,\kappa,q} n^{-2B - M_\kappa - 2}$.
Since $|K_*(M,Y)| \le \tau(M)^\kappa \tau(Y)^{\kappa+1}$, Cauchy--Schwarz and~\eqref{eq:full-layer-moments} show that both discarded tails contribute $O_{B,\kappa,q}(n^{-B})$.
We retain these truncations for the rest of the proof.

For each admissible pair $(D,M)$ with $\gcd(D,M) = \gcd(DM,h) = 1$, we let $a_* \in V_\ell$ be the unique polynomial satisfying $D a_* \equiv h \pmod M$ (taking $a_* = 0$ if $M = 1$).
Writing $A = a_* + M X_0$ with $X_0 \in \M_{n_0}$ and $n_0 = n - d - \ell$, we obtain
\[
 Y = \frac{DA + h}{M} = D X_0 + b_*, \qquad b_* = \frac{D a_* + h}{M}.
\]
Since $M b_* = D a_* + h \equiv h \pmod D$ and $\gcd(D,h) = 1$, we have $\gcd(b_*, D) = 1$.
When $\deg h$ approaches $n$ (in particular when $\deg h = n - 1$), we need not have $\deg b_* < d$; instead we always have
\begin{equation}\label{eq:bstar-deg}
 \deg b_* \le \max(d + \ell - 1, \deg h) - \ell \le n - 1 - \ell = d + n_0 - 1.
\end{equation}
The measure $\mu_{\mathrm{tr}}$ thus becomes the normalized average over $(D,M,X_0) \in \M_d \times \M_\ell \times \M_{n_0}$, weighted by the admissibility mask on $(D,M)$ while keeping $\mathbf{1}_{\gcd(A,h)=1}$ inside $\alpha(a_* + M X_0)$.

We choose the linear axis degree
\[
 r = \max(0, 3d - \ell - n) + \lfloor \delta n / 3 \rfloor + \epsilon_r,
\]
where $\epsilon_r \in \{0,1\}$ makes $n_0 + r$ odd, and we set
\[
 k = \frac{n_0 + r - 1}{2}, \qquad m = \frac{n_0 - r + 1}{2} = k - r + 1.
\]
Using $d \le (\frac{1}{2} - \delta)n$ and $\ell \le d - 6 u^4$, a straightforward check gives $r < n_0$ and $m \ge \frac{5}{6}\delta n - O(1)$ for $n \ge C_1(q,\delta)$.
For each irreducible $\pi \in \mathcal P_r$ with $\pi \nmid Dh$, we put $U_\pi = \partial_1(\pi X_0) \in \M_k$.
Two inputs $X_0, \widetilde X_0 \in \M_{n_0}$ give the same $U_\pi$ if and only if $\pi(X_0 - \widetilde X_0)$ is a square in $\Fq[T]$, which holds if and only if $X_0 - \widetilde X_0 = \pi x^2$ for a unique $x \in V_m$.
Because $k + m = n_0$, the image $U_\pi$ is equidistributed over $\M_k$ and each fibre has size $q^m$.

We define the conductor
\[
 C_\pi(U_\pi) = \partial_1(\pi Q Y) = s Q U_\pi + v_\pi, \qquad v_\pi = \partial_1(\pi Q b_*),
\]
and set $k_C = k + d - \deg s$.
By~\eqref{eq:bstar-deg},
\[
 \deg(\pi Q b_*) \le r + (d - 2\deg s) + (d + n_0 - 1) = (2k + 1) + 2(d - \deg s) - 1 = 2 k_C.
\]
Since $2 k_C$ is even, the formal derivative in characteristic $2$ annihilates the $T^{2 k_C}$ term, forcing $\deg v_\pi \le k_C - 1$.
Hence $C_\pi(U_\pi)$ is monic of degree $k_C$, and $\pi Q Y = G^2 + T C_\pi^2$ is monic of odd degree $2 k_C + 1$ with $\deg G \le k_C$, for every nonzero $h$ with $\deg h < n$ (including $\deg h = n - 1$).
Squaring gives $C_\pi^2 = (\pi Q Y)' \equiv \pi Q' Y \equiv \pi Q' b_* \pmod Q$, and multiplying by $M$ using $M b_* = s^2 Q a_* + h \equiv h \pmod Q$ yields the conductor congruence
\begin{equation}\label{eq:conductor-congruence}
 M C_\pi(U_\pi)^2 \equiv \pi Q' h \pmod Q.
\end{equation}
This holds without assuming $\gcd(s,Q) = 1$ or any bound beyond $\deg h < n$.
Because $Q$ is squarefree and $\gcd(Q, M \pi h) = 1$, every factor on the right-hand side of~\eqref{eq:conductor-congruence} is invertible modulo $Q$, and therefore $\gcd(C_\pi(U_\pi), Q) = 1$.

\subsection{Joint Bessel inequality and non-monic determinants}\label{subsec:joint-bessel}

We set
\[
 H = \left\lfloor \frac{\delta^2 n}{10^5} \right\rfloor, \qquad t = d + r + \left\lfloor \frac{\delta n}{100} \right\rfloor, \qquad J_0 = \left\lceil \frac{64}{\delta} \right\rceil.
\]
Note that $t < n$.
We pick $J_0$ distinct integer degrees $\rho_1 < \dots < \rho_{J_0}$ summing to $t$, each within $O_\delta(1)$ of $t/J_0$ (taking consecutive integers near $t/J_0$ and adding $1$ to the largest terms to absorb the remainder).
For $n \ge C_1(q,\delta)$, these satisfy
\[
 8 H < \frac{\delta^2 n}{256} \le \rho_1 < \dots < \rho_{J_0} < \min\!\left(\frac{r}{2}, \frac{m}{3}\right).
\]
For a monic polynomial $C$, we let $\mathcal N(C)$ count ordered tuples $(P_1, \dots, P_{J_0}) \in \mathcal P_{\rho_1} \times \dots \times \mathcal P_{\rho_{J_0}}$ of divisors of $C$ with $P_j \nmid D$.
Then $\mathcal N(C) \le \prod_{j=1}^{J_0} \lfloor k_C / \rho_j \rfloor \ll_\delta 1$, and its reference density
\[
 p(D) = \prod_{j=1}^{J_0} q^{-\rho_j} \#\{P \in \mathcal P_{\rho_j} : P \nmid D\} \asymp_{q,\delta} n^{-J_0}
\]
depends only on $D$, not on $M$, $\pi$, or $h$.

We insert the axis weight
\begin{equation}\label{eq:axis-weight}
 W(X_0; D, M) = p(D)^{-1} \E_{\pi \in \mathcal P_r}\bigl[\mathbf{1}_{\pi \nmid D Y h}\,\mathcal N(C_\pi(U_\pi(X_0)))\bigr]
\end{equation}
via $1 = W + (1 - W)$.
Including the indicator $\mathbf{1}_{\pi \nmid h}$ inside~\eqref{eq:axis-weight} excludes axis primes dividing $h$ at cost $O_q(n r q^{-r})$, since $\omega(h) \le n$ and $|\mathcal P_r| \asymp q^r / r$ by the prime polynomial theorem~\cite[Theorem~2.2]{Rosen2002}.

\begin{lemma}[Joint Bessel variance bound]\label{lem:joint-bessel}
Under the hypotheses of Proposition~\ref{prop:long-axis}, there exists a constant $c_*(\delta) > 0$ depending only on $\delta$ such that for every admissible $D = s^2 Q \in \M_d$ with $\deg s \le u^2$,
\[
 q^{-\ell} \sum_{\substack{M \in \M_\ell \\ \gcd(M, Dh) = 1}} \E_{X_0 \in \M_{n_0}}
 \bigl|1 - W(X_0; D, M)\bigr|^2 \ll_{q,\delta} q^{-c_*(\delta) n},
\]
uniformly in $h$.
\end{lemma}

\begin{proof}
We expand the square in $\pi, \tau \in \mathcal P_r$.
The primes $\pi \mid D h$ contribute $O_q(n r q^{-r})$, and the diagonal $\pi = \tau$ contributes $O_{q,\delta}(n^{2 J_0} r q^{-r})$.
For $\pi \nmid D$, the event $\pi \mid Y$ has proportion $q^{-r}$ over $X_0 \in \M_{n_0}$, so dropping $\mathbf{1}_{\pi \nmid Y}$ changes the mean square by $O_{q,\delta}(n^{2 J_0} q^{-r})$.
Likewise, for each fixed $M \in \M_\ell$, there are at most $\omega(M) \le \ell \le n$ primes $\pi \in \mathcal P_r$ dividing $M$, so pairs with $\pi \mid M$ or $\tau \mid M$ contribute $O_{q,\delta}(n^{2 J_0 + 1} r q^{-r})$ and are discarded before applying $|x_1 x_2| \le (|x_1|^2 + |x_2|^2)/2$.

For distinct $\pi, \tau \in \mathcal P_r$ not dividing $D h$, we define the non-monic determinant
\[
 \Delta = \partial_1(\pi \tau) \in V_r \setminus \{0\}, \qquad j = \deg \Delta \le r - 1, \qquad \sigma = r - 1 - j.
\]
Conditioning on $U_\tau$ restricts $X_0$ to a fibre $X_0 \mapsto X_0 + \tau x^2$ ($x \in V_m$), along which $U_\pi$ translates by $\Delta x$.
Hence $U_\pi$ sweeps out a coset $g$ of $\Delta V_m$ inside $\M_k$.
There are $q^{r-1}$ such cosets, each uniform, and because the kernels of $X_0 \mapsto U_\pi$ and $X_0 \mapsto U_\tau$ intersect trivially while $q^{r-1+2m} = q^{n_0}$, the two conductors are conditionally independent given their matched coset label $g$.

Centring $\mathcal N$ by $p(D)$ and applying $|x_1 x_2| \le (|x_1|^2 + |x_2|^2)/2$, we reduce the off-diagonal variance (up to $p(D)^{-2} \asymp_{q,\delta} n^{2 J_0}$) to the average over ordered $\pi \neq \tau$, matched labels $g$, and admissible $M$ ($\pi \nmid M$) of
\[
 \Bigl|q^{-m}\sum_{x \in V_m} \mathcal N(C_0 + s Q \Delta x) - p(D)\Bigr|^2, \qquad C_0 = s Q U_0 + v_\pi,
\]
where $U_0 \in \M_k$ is a fixed representative of $g$.
Before applying character orthogonality, we delete from $\mathcal N$ all tuples containing a prime $P \mid \Delta$.
Since $\rho_1 > \deg s$ and $\gcd(C_\pi, Q) = 1$, any such prime $P \in \mathcal P_{\rho_i}$ is coprime to $s Q$, so it divides $C_\pi(U_\pi)$ with probability $q^{-\rho_i}$ over uniform $U_\pi \in \M_k$.
By Jensen's inequality on each coset followed by averaging over $g$, deleting $P \mid \Delta$ alters the mean square and $p(D)$ by $O_{q,\delta}(n q^{-\rho_1})$.

We write $\widehat\Delta = \Delta / \operatorname{lc}(\Delta)$ for the monicization of $\Delta$, and set
\[
 g_1 = \gcd(C_0, s Q \widehat\Delta) = \gcd(C_0, s \widehat\Delta), \qquad R = \frac{s Q \widehat\Delta}{g_1},
\]
with $g_1$ monic.
Then $g_1$ is constant along the coset $g$, we have $Q \mid R$ (since $\gcd(C_0, Q) = 1$), and $\gcd(C_0 / g_1, R) = 1$ regardless of $\gcd(s, Q)$ or $\gcd(\widehat\Delta, Q)$.
For any candidate $g_1 \mid s \widehat\Delta$ with $\gcd(g_1, Q) = 1$, divisibility $g_1 \mid C_\pi(U)$ restricts $U$ modulo $g_1 / \gcd(g_1, s)$ and thus occurs with probability at most $q^{-\min(k, \deg g_1 - \deg s)}$ over uniform $U \in \M_k$.
Summing over at most $\tau(s \widehat\Delta) = q^{o(n)}$ divisors by~\eqref{eq:pointwise-tau}, we discard $\deg g_1 > m/4$ at cost $q^{-m/4 + \deg s + o(n)}$.

We now bucket the surviving tuples $(\pi, \tau, g, M)$ by $(D, \Delta, g_1)$, retaining the full non-monic polynomial $\Delta \in V_r \setminus \{0\}$.
Fix a bucket $(D, \Delta, g_1)$ and consider the Hayes ray-class group
\[
 \mathcal G_{R,\sigma} = (\Fq[T]/R)^\times \times \bigl(1 + \zeta \Fq[\zeta]/(\zeta^{\sigma+1})\bigr).
\]
We let $\gamma \in \mathcal G_{R,\sigma}$ record the residue class of $C_0 / g_1 \pmod R$ together with the top $\sigma$ non-leading coefficients of the monic polynomial $C_0 / g_1$ (encoded by its reciprocal polynomial modulo $\zeta^{\sigma+1}$).
Since
\[
 \deg R + \sigma + m = (d - \deg s + j - \deg g_1) + (r - 1 - j) + (k - r + 1) = k_C - \deg g_1
\]
and $\Delta V_m = \widehat\Delta V_m$, the coset $\{C_0 / g_1 + (s Q \Delta / g_1) x : x \in V_m\}$ coincides with the set of all monic polynomials of degree $k_C - \deg g_1$ in the ray class $\gamma$.

We next show that each $\gamma \in \mathcal G_{R,\sigma}$ has multiplicity at most $q^\nu$ inside the bucket $(D, \Delta, g_1)$, where
\begin{equation}\label{eq:ratio-mult}
 \nu = (r + \ell - \deg Q)_+ = (r + \ell - d + 2\deg s)_+.
\end{equation}
Suppose $(\pi, \tau, g, M)$ and $(\widetilde\pi, \widetilde\tau, \widetilde g, \widetilde M)$ in the same bucket share the ray class $\gamma$.
Then $C_0 \equiv \widetilde C_0 \pmod{g_1 R}$, and hence $C_0 \equiv \widetilde C_0 \pmod Q$ because $Q \mid R$.
Applying~\eqref{eq:conductor-congruence} and cancelling the unit $Q' h \pmod Q$ yields $\pi \widetilde M \equiv \widetilde\pi M \pmod Q$.
We fix one representative $(\pi_0, M_0)$ in this ratio class modulo $Q$, recalling that $\pi_0 \nmid M_0$.
Because $\pi M_0$ and $\pi_0 M$ are both monic of degree $r + \ell$, their leading terms cancel, giving a well-defined map
\[
 (\pi, M) \longmapsto \frac{\pi M_0 - \pi_0 M}{Q} \in V_\nu.
\]
This map is injective: equal images give $(\pi - \widetilde\pi) M_0 = \pi_0 (M - \widetilde M)$, and $\gcd(\pi_0, M_0) = 1$ forces $\pi_0 \mid (\pi - \widetilde\pi)$ of degree less than $r$, so $\pi = \widetilde\pi$ and hence $M = \widetilde M$.
Furthermore, $\pi$ and the full non-monic $\Delta$ determine $\tau$ uniquely: if $\partial_1(\pi \tau) = \partial_1(\pi \widetilde\tau)$, then $\pi(\tau - \widetilde\tau)$ is a square in $\Fq[T]$, forcing $\pi \mid (\tau - \widetilde\tau)$ and thus $\tau = \widetilde\tau$.
Finally, since $\pi = \widetilde\pi$ and $M = \widetilde M$ are already established, we have $v_\pi = \widetilde v_{\widetilde\pi}$; hence $C_0 \equiv \widetilde C_0 \pmod{g_1 R}$ cancels $v_\pi$ and implies $\widehat\Delta \mid (U_0 - \widetilde U_0)$, while matching the top $\sigma$ coefficients of $C_0 / g_1$ forces $\deg(U_0 - \widetilde U_0) < k - \sigma = j + m$, so $U_0 - \widetilde U_0 \in \Delta V_m$ and $g = \widetilde g$.
Thus every ray class $\gamma$ arises from at most $q^\nu$ tuples $(\pi, \tau, g, M)$ in the bucket.

Set
\[
 w = k_C - \deg g_1 - t = m - 1 - \deg s - \left\lfloor \frac{\delta n}{100} \right\rfloor - \deg g_1,
\]
so that $w \ge \frac{3}{4}m - \frac{\delta n}{100} - \deg s - 1 \gg_\delta n$.
In the modified witness count, the excluded primes are those dividing $s Q \widehat\Delta$.
We expand the indicator of the ray class $\gamma$ in characters $\chi$ of $\mathcal G_{R,\sigma}$, extended by zero on non-units modulo $R$.
Because the number of $V \in \M_w$ coprime to $R$ is $q^w \phi(R)/|R| + O(\tau(R))$ and $|R|/\phi(R) \le \tau(R)$, the principal character agrees with the modified density up to $O(q^{-w + o(n)})$.
The non-principal contribution is
\[
 \mathcal E_{\mathrm{np}}(\gamma) = \frac{1}{q^m |\mathcal G_{R,\sigma}|}
 \sum_{\chi \neq 1} \bar\chi(\gamma)\,A(\chi)\,B(\chi),
\]
where
\[
 A(\chi) = \prod_{i=1}^{J_0} \sum_{\substack{P \in \mathcal P_{\rho_i} \\ P \nmid s Q \widehat\Delta}} \chi(P),
 \qquad B(\chi) = \sum_{V \in \M_w} \chi(V).
\]
By the Weil--Rhin bound for Hayes ray-class characters~\cite{Weil1948Curves, Hayes1965, Rhin1972}, valid for arbitrary non-squarefree moduli $R$ and imprimitive characters $\chi$ (induced by a primitive character $\chi^*$ of conductor $(R_1, \sigma_1)$ with $\deg R_1 \le \deg R$ and $\sigma_1 \le \sigma$, whose $L$-function has degree at most $\deg R_1 + \sigma_1 - 1$ with at most one trivial root $\alpha_0 = 1$ when $\sigma_1 = 0$ and $\chi^*$ is even, while proper prime powers contribute at most $2 q^{v/2}$), every non-principal $\chi$ satisfies
\[
 \Bigl|\sum_{P \in \mathcal P_v} \chi(P)\Bigr| \le \frac{(\sigma + \deg R + 2)\,q^{v/2}}{v}.
\]
Removing the $O(n/\rho_i)$ primes dividing $s Q \widehat\Delta$ preserves the bound $|A(\chi)|^2 \ll_\delta q^t$.
If $w \ge \deg R + \sigma$, then every ray class in $\mathcal G_{R,\sigma}$ contains equally many monic polynomials of degree $w$, so $B(\chi) = 0$ for all $\chi \neq 1$.
If instead $w < \deg R + \sigma$, then the elements of $\M_w$ coprime to $R$ embed injectively into $\mathcal G_{R,\sigma}$, so orthogonality gives $\sum_{\chi} |B(\chi)|^2 \le |\mathcal G_{R,\sigma}|\,q^w$.
In either case, combining Parseval's identity with~\eqref{eq:ratio-mult} yields
\[
 \sum_{(\pi,\tau,g,M)\text{ in bucket}} |\mathcal E_{\mathrm{np}}(\gamma)|^2
 \le q^\nu \sum_{\gamma \in \mathcal G_{R,\sigma}} |\mathcal E_{\mathrm{np}}(\gamma)|^2
 \ll_\delta q^{\nu + t + w - 2m}
 = q^{\nu + d - \deg s + r - 1 - \deg g_1 - m}.
\]

There are at most $q^r$ choices for $\Delta \in V_r \setminus \{0\}$ and at most $\tau(s \widehat\Delta) = q^{o(n)}$ choices for $g_1$.
Dividing by the normalization $|\mathcal P_r|^2 q^{r-1} q^\ell$, we bound the total non-principal contribution to the variance by
\[
 q^{d - \deg s - \ell - r - m + \nu + o(n)}
 = q^{\max\bigl(\frac{3d - \ell - n - r - 1}{2} - \deg s,\; -m + \deg s\bigr) + o(n)}.
\]
By our choice of $r$ and $m$, both entries in the maximum are at most $-\frac{1}{6}\delta n + o(n)$.
Combining this with the diagonal, prime-exclusion, and principal-character errors completes the proof.
\end{proof}

\begin{remark}[Non-monic determinant bucketing]\label{rem:nonmonic-delta}
For $q = 2$ every nonzero polynomial is monic, so $\Delta = \widehat\Delta$ automatically.
Over $\mathbb{F}_4$, $\mathbb{F}_8$, and any larger even field $\Fq$, however, bucketing by the monicization $\widehat\Delta$ instead of the full polynomial $\Delta$ fails: scaling $\partial_1(\pi \tau)$ by a nontrivial element of $\Fq^\times$ produces distinct axes $\tau_1 \neq \tau_2$ with identical $(\pi, M, \widehat\Delta, g_1, \gamma)$ even when $\nu = 0$.
Likewise, excising $\pi \mid M$ before forming the ratio map is necessary, since pairs of the form $(\pi, \pi M_1)$ otherwise collapse to $0$ in $V_\nu$.
\end{remark}

\subsection{Completion of the proof of Proposition~\ref{prop:long-axis}}\label{subsec:proof-long-axis}

We insert $1 = W + (1 - W)$ into the pre-truncated sum~\eqref{eq:long-axis}.
Because the $q^{-\ell}$-normalized sum over admissible $M$ in Lemma~\ref{lem:joint-bessel} matches the measure $\mu_{\mathrm{tr}}$ directly, Cauchy--Schwarz, Lemma~\ref{lem:joint-bessel}, and~\eqref{eq:full-layer-moments} bound the $1 - W$ remainder by $q^{-c_*(\delta) n / 2 + o(n)} \ll_{B,\kappa,\delta,q} n^{-B}$.

To estimate the $W$-main term, we fix $s$ with $\deg s \le u^2$, $M \in \M_\ell$ with $\gcd(M, s h) = 1$, and a unit residue class of $Q \pmod M$.
This fixes $a_*$ for all $Q$ in the class.
Let $N_{\mathrm{cls}} = q^{d - 2\deg s - \ell}$ be the number of monic polynomials $Q \in \M_{d - 2\deg s}$ in this class, imposing squarefreeness of $Q$ and $\gcd(Q,h) = 1$ via zero weights.
We apply a single joint Cauchy--Schwarz inequality over $(s, M, \text{class of } Q \bmod M, \pi, X_0)$, assigning outer mass $q^{-d-\ell} N_{\mathrm{cls}}$ to each triple $(s, M, \text{class})$ and normalized expectations to $\pi \in \mathcal P_r$ and $X_0 \in \M_{n_0}$.
The total outer mass satisfies
\[
 \sum_{\deg s \le u^2} q^{\deg s} q^\ell q^\ell q^{-d-\ell} q^{d - 2\deg s - \ell}
 = \sum_{\deg s \le u^2} q^{-\deg s} \le 2.
\]
Placing $\alpha(a_* + M X_0)$ into the first factor (bounded by $n^{C_0}$), the second factor is the outer average of
\[
 \Bigl|N_{\mathrm{cls}}^{-1} \sum_Q \frac{\beta(s^2 Q)}{p(s^2 Q)}\,
 \mathbf{1}_{\pi \nmid D Y h}\,\mathcal N(C_\pi(U_\pi))\,\mu(Y)\,K_*(M,Y)\Bigr|^2.
\]

We expand the square over pairs $(Q_0, Q_1)$ and bound the diagonal $Q_0 = Q_1$ before expanding $K_*$.
On the diagonal, we keep one copy of
\[
 N_{\mathrm{cls}}^{-1} \le q^{-(d - \ell - 2u^2)} \le q^{-6u^4 + 2u^2}
\]
and recombine $D = s^2 Q$ uniquely.
Using $|\alpha(A)| \le n^{C_0}$, $|K_*(M,Y)| \le \tau(M)^\kappa \tau(Y)^{\kappa+1}$, and~\eqref{eq:full-layer-moments}, we bound the diagonal contribution (after multiplying by the outer factor $n^{2 C_0}$) by
\[
 n^{2 C_0 + O_{\delta,\kappa}(1)} q^{-6 u^4 + 2 u^2}
 \int \bigl(\tau(D)\tau(M)\tau(Y)\bigr)^{O_\kappa(1)}\,d\mu_{\mathrm{tr}}
 \ll_{B,\kappa,\delta,q} n^{-2B},
\]
since $q^{6 u^4} = \exp(\Omega((\log n)^4))$ dominates every fixed power of $n$.

It remains to bound the off-diagonal pairs $Q_0 \neq Q_1$.
We write $D_i = s^2 Q_i$, $Y_i = D_i X_0 + b_{*,i}$, and $C_i = s Q_i U_\pi + v_i$ with $v_i = \partial_1(\pi Q_i b_{*,i})$ for $i \in \{0,1\}$, assuming $\pi \nmid D_0 D_1 h$.
Fix $U_\pi \in \M_k$ and parametrize its fibre by $X_0 = X_* + \pi x^2$ with $x \in V_m$.
Both $\mathcal N(C_i)$ and $\mathbf{1}_{\pi \nmid Y_i}$ are constant on this fibre.
Whenever the masks do not vanish, $\pi Q_i$ is squarefree and coprime to $Y_i$, so $\mu(Y_i) = \mu(\pi Q_i)\,\mu(\pi Q_i Y_i)$ and
\[
 \pi Q_i Y_i = (G_{i,0} + \pi s Q_i x)^2 + T C_i^2, \qquad \deg(G_{i,0} + \pi s Q_i x) \le k_C.
\]
Furthermore, if $\mathcal N(C_0), \mathcal N(C_1) > 0$, removing a selected witness tuple leaves a residual cofactor of degree
\[
 k_C - t = m - 1 - \deg s - \left\lfloor \frac{\delta n}{100} \right\rfloor \le m - 8H,
\]
so every irreducible factor of $C_i$ has degree at most $m - 8H$.

We exclude two exceptional events on the uniform variable $U_\pi \in \M_k$, without conditioning on $\mathcal N(C_i)$.
First, consider the event $\deg \operatorname{sfh}(C_i) > H$.
If $P^2 \mid C_i$ for some prime $P$ with $\deg P > H/4$, then $P \nmid s$ (since $u^2 < H/4$ for $n \ge C_1(q,\delta)$) and $P \nmid Q_i$ by~\eqref{eq:conductor-congruence}, so $\Pr_{U_\pi}[P^2 \mid C_i] \le q^{-\min(k, 2\deg P)}$.
Summing over $\deg P \le k/2$ and $k/2 < \deg P \le m - 8H$ yields $O(q^{-H/4} + q^{m - 8H - k})$.
If all repeated prime factors of $C_i$ have degree at most $H/4$ while $\deg \operatorname{sfh}(C_i) > H$, writing each $P^e$ as a product of squares and cubes and multiplying greedily produces a squarefull divisor $B_0 \mid C_i$ coprime to $Q_i$ with $H \le \deg B_0 \le 2H \le k$.
For each such $B_0$, divisibility $B_0 \mid C_i$ occurs with probability at most $q^{\deg s - \deg B_0}$.
Since there are at most $(j+1)q^{j/2}$ monic squarefull polynomials of degree $j$ (each written as $A_1^2 B_1^3$), summing over $H \le j \le 2H$ costs $O(n^2 q^{\deg s - H/2})$.

Second, we exclude collisions between a degree-$\rho_1$ witness prime $P \mid C_0$ and the second conductor $C_1$.
If $P \mid C_0$ and $P \mid C_1$, then $P$ divides $Q_1 v_0 + Q_0 v_1$.
Because $a_*$ is shared by both rows, $s^2 a_* + s^2 a_* = 0$ in characteristic $2$, which gives the rational identity
\[
 \frac{(Q_1 v_0 + Q_0 v_1)^2}{(Q_0 Q_1)^2}
 = \left(\frac{\pi h (Q_0 + Q_1)}{M Q_0 Q_1}\right)'.
\]
Since $Q_0$ and $Q_1$ are distinct squarefree monic polynomials of the same degree, there is an irreducible factor dividing one of $Q_0, Q_1$ and not the other.
That prime does not divide $M \pi h$, so the fraction inside the derivative has a simple pole there.
In characteristic $2$, a square rational function has only even-order poles; hence the derivative cannot vanish, and therefore $Q_1 v_0 + Q_0 v_1 \neq 0$.
Since its degree is $O(n)$, it has at most $O(n)$ irreducible factors, each dividing $C_0$ with probability $q^{-\rho_1}$, giving total collision probability $O(n q^{-\rho_1})$.
Because the outer weights $|\beta(s^2 Q_i)|\,|K_*(M, Y_i)|$ are bounded pointwise by $q^{o_q(n)}$ via~\eqref{eq:pointwise-tau} while $p(s^2 Q_i)^{-2} \ll_{q,\delta} n^{2 J_0}$ and $n^{2 C_0}$ is polynomial in $n$, the total weighted contribution of both exponentially rare $U_\pi$-events is $q^{-\Omega_\delta(n)} \ll_{B,\kappa,\delta,q} n^{-2B}$.

Away from these exponentially rare $U_\pi$-events, since $\deg \operatorname{sfh}(C_0) \le H < 2 \rho_1$, every degree-$\rho_1$ witness prime divisor $P \mid C_0$ is automatically simple ($P \parallel C_0$); we fix such a prime $P \parallel C_0$ with $P \nmid C_1 \pi s Q_0$ and expand $K_*(M, Y_0)$ and $K_*(M, Y_1)$ over squarefree monic divisors $E_0, E_1$ of degree at most $z_*$.
The number of pairs $(E_0, E_1)$ and the divisor-power weights are $q^{o(n)}$ by~\eqref{eq:pointwise-tau}.
For each $i \in \{0,1\}$, if $\gcd(E_i, D_i) > 1$ then $E_i \mid Y_i$ is impossible because $\gcd(b_{*,i}, D_i) = 1$.
Otherwise, since $\deg E_i \le z_* < r$, $\pi$ is invertible modulo $E_i$, and because $E_i$ is squarefree, $\Fq[T]/(E_i)$ is a finite product of fields of characteristic $2$, on which squaring is bijective.
Thus $E_i \mid Y_i$ restricts $x \pmod{E_i}$ to a unique residue class.
If the two congruences are incompatible, the contribution vanishes; otherwise we merge them with the odd-row frozen modulus by setting
\begin{equation}\label{eq:frozen-modulus-LA}
 Z_0 = \operatorname{lcm}\!\left(T^2 \prod_{i=0,1} \operatorname{sfh}(C_i)^2,\; E_0,\; E_1\right),
 \qquad \deg Z_0 \le 4H + 2 + 2 z_* \le 5H.
\end{equation}
Here $h$ is excluded from $Z_0$, because the coprimality indicator $J_h$ is carried by $\alpha$ outside Cauchy--Schwarz, and $2 + 2 z_* \le H$ holds for $n \ge C_1(q,\delta)$.
Since $\rho_1 > 8H > \deg Z_0$, we have $P \nmid Z_0$.

We write $x = x_0 + Z_0 y$ with $y \in V_{m_0}$ and $m_0 = m - \deg Z_0$.
We place each selected witness prime of $C_0$ other than $P$ and each selected witness prime of $C_1$ (distinct from those already placed) into its own bin, and group the remaining simple prime factors of $C_0$ and those of $C_1 / \gcd(C_0, C_1)$ into two disjoint residual bins.
This gives $K \le 2 J_0 + 1$ bins with bin polynomials $B_j$ coprime to $P$ and of degree at most $m - 8H \le m_0 - 3H$.
We apply Lemma~\ref{lem:char2-local}(b) with $S = 3K \le 6 J_0 + 3$ independent shifts $f_{j,\nu} = B_j y_{j,\nu}$ ($y_{j,\nu} \in V_{m_0 - \deg B_j}$).
Each map $\widetilde y \mapsto \overline{\pi s Q_0 Z_0 B_j \widetilde y} \in L_P$ surjects onto an $\Fq$-subspace of $\Fq$-dimension $\min(\rho_1, m_0 - \deg B_j) \ge H$, and since taking square roots in $L_P$ is a bijection, each pole increment $\eta_{j,\nu} = \sqrt{\overline{\pi s Q_0 Z_0 f_{j,\nu}}}$ hits any given element of $L_P$ with probability at most $q^{-H}$.
Because the first $i$ increments span an $\mathbb{F}_2$-subspace of size at most $2^i$, the union bound bounds the probability of $\mathbb{F}_2$-linear dependence by
\[
 \sum_{i=0}^{S-1} 2^i q^{-H} = (2^S - 1) q^{-H}.
\]
On every $\mathbb{F}_2$-linearly independent shift tuple, we have $m_0 - \rho_1 \ge m - 5H - m/3 > \rho_1$, so Lemma~\ref{lem:char2-local}(c) bounds each leaf by $2 q^{-\rho_1 / 2}$.
Averaging over the frozen classes $x_0$ therefore gives an off-diagonal fibre bound of
\[
 \bigl((2^S - 1) q^{-H} + 2 q^{-\rho_1 / 2}\bigr)^{2^{-S}} \le q^{-c_2(\delta) n}
\]
for a constant $c_2(\delta) > 0$ depending only on $\delta$.
Multiplying by the $q^{o(n)}$ mask and divisor-power factors and combining with the diagonal and $1 - W$ bounds proves Proposition~\ref{prop:long-axis}. \qed

\section{The low-diagonal regime}\label{sec:low-diagonal}

Proposition~\ref{prop:long-axis} requires a degree gap $d - \ell \ge 6 u^4$.
We now treat the low-diagonal square $0 \le d, e \le 0.11 n$, where no gap between $d$ and $e$ is assumed, by introducing a simultaneous axis for both cofactors.

\begin{proposition}[Low-diagonal cancellation]\label{prop:low-diagonal}
Fix an even prime power $q = 2^a \ge 2$ and $B > 0$.
There exists a threshold $C_2(q) > 0$ such that for every $n \ge C_2(q)$, every nonzero $h \in \Fq[T]$ with $\deg h < n$, and all integers $0 \le d, e \le 0.11 n$,
\begin{equation}\label{eq:low-diagonal}
 \Bigl|\E_{F \in \M_n}\bigl[J_h(F)\,\Gamma_d(F)\,\Gamma_e(F+h)\bigr]\Bigr| \ll_{B,q} n^{-B}.
\end{equation}
\end{proposition}

\begin{proof}
We write $F = D A$ and $F + h = M B$ with $D \in \M_d$ and $M \in \M_e$.
On the support of $J_h(F)$, we have $\gcd(D, M) = \gcd(DM, h) = 1$.
For each such admissible pair $(D, M)$, we let $a_* \in V_e$ be the unique polynomial satisfying $D a_* \equiv h \pmod M$ (taking $a_* = 0$ if $M = 1$).
Setting $n_0 = n - d - e \ge 0.78 n$, we parametrize all solutions by $X_0 \in \M_{n_0}$ via
\[
 A = M X_0 + a_*, \qquad B = D X_0 + b_*, \qquad b_* = \frac{D a_* + h}{M}.
\]
We verify both boundary cases directly.
When $M = 1$ ($e = 0$), we obtain $a_* = 0$ and $b_* = h$, including the corner $D = M = 1$ where $A = X_0$ and $B = X_0 + h$.
When $D = 1$ ($d = 0$) and $e = \deg M > \deg h$, the congruence $a_* \equiv h \pmod M$ with $\deg a_* < e$ forces $a_* = h$, and consequently $b_* = (a_* + h)/M = 0$ in characteristic $2$.
In every case (including $a_* = 0$ and $b_* = 0$), we have $\gcd(a_*, M) = \gcd(b_*, D) = 1$, $\deg a_* < e \le n - d$, and $\deg b_* \le n - 1 - e < n - e$.
The expectation in~\eqref{eq:low-diagonal} is thus the normalized average over $(D, M, X_0) \in \M_d \times \M_e \times \M_{n_0}$ of $\mathbf{1}_{\gcd(D,M)=\gcd(DM,h)=1}\,J_h(DA)\,\mu(A)\mu(B)$.

Set $M_0 = M$, $M_1 = D$, $e_0 = a_*$, and $e_1 = b_*$, and factor $M_i = s_i^2 Q_i$ uniquely with $s_i, Q_i$ monic and $Q_i$ squarefree ($i \in \{0,1\}$).
Since $|\mu(A)\mu(B)| J_h \le 1$, discarding the pairs $(D, M)$ with $\max(\deg s_0, \deg s_1) > u^2$ costs $O_q(q^{-u^2}) \ll_{B,q} n^{-B}$.
We fix an admissible pair $(D, M)$ with $\deg s_0, \deg s_1 \le u^2$, choose the axis degree $r = u^2 + \epsilon_r$ ($\epsilon_r \in \{0,1\}$) so that $n_0 + r$ is odd, and put
\[
 k = \frac{n_0 + r - 1}{2}, \qquad m = \frac{n_0 - r + 1}{2} \ge 0.39 n - o(n).
\]
For each irreducible $\pi \in \mathcal P_r$ with $\pi \nmid D M h$, we let $U_\pi = \partial_1(\pi X_0) \in \M_k$ and define the two conductors
\[
 C_i = s_i Q_i U_\pi + v_i, \qquad v_i = \partial_1(\pi Q_i e_i) \qquad (i \in \{0,1\}).
\]
Writing $k_{C,i} = k + \deg M_i - \deg s_i$, we have $\deg(\pi Q_i e_i) \le 2 k_{C,i}$ (with $v_1 = 0$ when $b_* = 0$).
Characteristic-$2$ derivative annihilation of the even top degree ensures that each $C_i$ is monic of degree $k_{C,i}$ and satisfies $\gcd(C_i, Q_i) = 1$.

In the low-diagonal regime, a single witness prime per row suffices.
We choose distinct integer degrees $\rho_0 \neq \rho_1$ with $\rho_i = \deg M_i + \lfloor 0.02 n \rfloor + \epsilon_i$ ($\epsilon_i \in \{0,1\}$), so that
\[
 0.02 n \le \rho_i \le 0.13 n + 1, \qquad r < \rho_i, \qquad \rho_0 + \rho_1 \le 0.26 n + 2 < m.
\]
We let $\mathcal N_i(C_i)$ count monic irreducible divisors $P \mid C_i$ of degree $\rho_i$ with $P \nmid D M$, and we set
\[
 p_i = q^{-\rho_i} \#\{P \in \mathcal P_{\rho_i} : P \nmid D M\} \asymp_q n^{-1}.
\]
Note that $\mathcal N_i$ and $p_i$ exclude only primes dividing $D M$, not primes dividing $h$, so $p_0$ and $p_1$ are independent of $h$.
We define
\[
 W_{\mathrm{low}}(X_0; D, M) = (p_0 p_1)^{-1} \E_{\pi \in \mathcal P_r}
 \bigl[\mathbf{1}_{\pi \nmid D M h A B}\,\mathcal N_0(C_0)\,\mathcal N_1(C_1)\bigr].
\]

We first evaluate $\E_{X_0 \in \M_{n_0}} |1 - W_{\mathrm{low}}|^2$ on unrestricted $X_0 \in \M_{n_0}$, before expanding $J_h$, so that $\tau(h) = q^{o(n)}$ never multiplies the axis error.
Excluding $\pi \mid D M h$, $\pi \mid A B$ (which holds with probability at most $2 q^{-r}$ for each $\pi \nmid D M$, since $X_0$ sweeps a full period modulo $\pi$), and the diagonal $\pi = \tau$ costs $O_q(n^4 r q^{-r})$.
For distinct $\pi, \tau \in \mathcal P_r$ not dividing $D M h$, we condition on the matched coset label $g$ modulo $\Delta V_m$ ($\Delta = \partial_1(\pi \tau)$) as in Lemma~\ref{lem:joint-bessel}.
Every candidate prime $P_i \in \mathcal P_{\rho_i}$ with $P_i \nmid D M$ has degree $\rho_i > r > \deg \Delta$, so $P_i \nmid s_i Q_i \Delta$.
Because $\rho_0 \neq \rho_1$ gives $P_0 \neq P_1$ and $\rho_0 + \rho_1 < m$, the Chinese remainder theorem on $x \in V_m$ yields
\[
 \E\bigl[\mathcal N_0(C_0)\,\mathcal N_1(C_1) \mid g\bigr] = p_0 p_1
\]
on every label $g$.
By conditional independence of the $\pi$- and $\tau$-conductors given $g$, the off-diagonal covariance vanishes identically.
Thus
\[
 \E_{X_0 \in \M_{n_0}} \bigl|1 - W_{\mathrm{low}}(X_0; D, M)\bigr|^2 \ll_q n^4 r q^{-r} \ll_{B,q} n^{-2B},
\]
and Cauchy--Schwarz against $|\mu(A)\mu(B)| J_h \le 1$ bounds the $1 - W_{\mathrm{low}}$ remainder by $O_{B,q}(n^{-B})$.

We now treat the $W_{\mathrm{low}}$-main term by expanding the coprimality indicator on $A$:
\[
 J_h(F) = \mathbf{1}_{\gcd(A,h)=1} = \sum_{R \mid \operatorname{rad}(h)} \mu(R)\,\mathbf{1}_{R \mid A}.
\]
Set $H_{\mathrm{low}} = \lfloor 0.001 n \rfloor$.
Since $\gcd(DM, h) = 1$, every $R \mid \operatorname{rad}(h)$ is coprime to $D M$, so the congruence $M X_0 + a_* \equiv 0 \pmod R$ restricts $X_0$ to a unique residue class modulo $R$.
Hence $\Pr_{X_0 \in \M_{n_0}}[R \mid A] \le q^{-\min(n_0, \deg R)}$ (valid even when $\deg R > n_0$).
Using $\sup |W_{\mathrm{low}}| \ll_q n^2$ and~\eqref{eq:pointwise-tau}, we bound the tail $\deg R > H_{\mathrm{low}}$ by
\[
 O_q\bigl(n^2 \tau(h)\,q^{-H_{\mathrm{low}}}\bigr) = q^{-H_{\mathrm{low}} + o(n)}.
\]

For each short divisor $R \mid \operatorname{rad}(h)$ with $\deg R \le H_{\mathrm{low}}$, we fix $\pi \in \mathcal P_r$ ($\pi \nmid D M h$) and pass to the $U_\pi$-fibres $X_0 = X_* + \pi x^2$ ($x \in V_m$).
Since $\pi D M$ is invertible modulo the squarefree polynomial $R$ and squaring is bijective on $\Fq[T]/(R)$, the condition $R \mid A$ fixes $x \pmod R$ to a unique residue class.
On surviving fibres, we have $\mu(A)\mu(B) = \mu(\pi Q_0)\mu(\pi Q_1)\,\mu(\pi Q_0 A)\mu(\pi Q_1 B)$, with both $\pi Q_0 A$ and $\pi Q_1 B$ of odd-row form $G_i^2 + T C_i^2$.
After removing its degree-$\rho_i$ witness prime, each conductor $C_i$ has residual degree
\[
 k - \deg s_i - \lfloor 0.02 n \rfloor + O(1) \le m - 8 H_{\mathrm{low}},
\]
and $\rho_i \le 0.13 n + 1 \le m - 8 H_{\mathrm{low}}$ as well.
By the argument of Subsection~\ref{subsec:proof-long-axis}, the squarefull exceptional event $\deg \operatorname{sfh}(C_i) > H_{\mathrm{low}}$ has probability $O(q^{-H_{\mathrm{low}}/4} + n^2 q^{u^2 - H_{\mathrm{low}}/2})$ over uniform $U_\pi \in \M_k$.

If a degree-$\rho_0$ witness prime $P \mid C_0$ also divides $C_1$, then $P$ divides $s_1 Q_1 v_0 + s_0 Q_0 v_1$.
Because $M Q_0 = (s_0 Q_0)^2$ and $D Q_1 = (s_1 Q_1)^2$ are squares in characteristic $2$, we obtain the identity
\[
 (s_1 Q_1 v_0 + s_0 Q_0 v_1)^2
 = \bigl(\pi Q_0 Q_1 (D a_* + M b_*)\bigr)'
 = (\pi Q_0 Q_1 h)'.
\]
Since $\pi \nmid D M h$, the polynomial $\pi Q_0 Q_1 h$ has $\pi$-adic valuation $1$, which is odd; thus it is not a square in $\Fq[T]$, and its derivative is nonzero.
This remains valid even if $h$ is a square, a nonzero constant, or $b_* = 0$ (where the identity reduces to $v_0^2 = (\pi Q_0 h)' \neq 0$).
Therefore $s_1 Q_1 v_0 + s_0 Q_0 v_1$ has at most $O(n)$ irreducible factors, and the collision probability is $O(n q^{-\rho_0})$.

On the remaining good fibres, we freeze $x$ modulo
\[
 Z_0 = \operatorname{lcm}\!\left(R,\; T^2 \prod_{i=0,1} \operatorname{sfh}(C_i)^2\right),
 \qquad \deg Z_0 \le 5 H_{\mathrm{low}} + 2.
\]
Because $\deg R \le H_{\mathrm{low}} = \lfloor 0.001 n \rfloor < 0.02 n \le \rho_0$, we have $P \nmid R$ automatically, and hence $P \nmid Z_0$.
We put the residual factor of $C_0$, the witness prime of $C_1$, and the residual factor of $C_1$ into three bins, each of degree at most $m - 8 H_{\mathrm{low}} \le m_0 - 3 H_{\mathrm{low}}$, where $m_0 = m - \deg Z_0$.
Lemma~\ref{lem:char2-local}(b) then uses at most $S \le 9$ shifts.
Moreover,
\[
 m_0 - \rho_0 \ge 0.39 n - 0.005 n - 0.13 n - o(n) > \rho_0,
\]
so Lemma~\ref{lem:char2-local}(c) gives a fibre bound of
\[
 \bigl((2^9 - 1) q^{-H_{\mathrm{low}}} + 2 q^{-\rho_0 / 2}\bigr)^{2^{-9}} \le q^{-c_3 n}
\]
for an absolute constant $c_3 > 0$.
Summing over at most $\tau(h) = q^{o(n)}$ short divisors $R$ and multiplying by $(p_0 p_1)^{-1} \ll_q n^2$ yields $q^{-c_3 n / 2} \ll_{B,q} n^{-B}$, completing the proof.
\end{proof}

\section{The four-way Brun thin seam}\label{sec:thin-seam}

The remaining region of the compact box $[0, (\frac{1}{2}-\delta)n]^2$ is the thin diagonal seam where $d$ and $e$ are both at least $0.1 n$ and satisfy $|d - e| \le 6 u^4$.
Here we use a four-way truncated Brun telescope to shift every signed term across the degree gap into Proposition~\ref{prop:long-axis}, leaving a nonnegative sieve remainder of size $O_{q,\delta}(u^{28}/n^4)$.

\begin{proposition}[Thin-seam diagonal bound]\label{prop:thin-seam}
Fix an even prime power $q = 2^a \ge 2$ and $\delta \in (0, 5 \cdot 10^{-5})$.
There exists a threshold $C_3(q,\delta) > 0$ such that for every $n \ge C_3(q,\delta)$, every nonzero $h \in \Fq[T]$ with $\deg h < n$, and all integers $0.1 n \le d, e \le (\frac{1}{2} - \delta)n$ satisfying $|d - e| \le 6 u^4$,
\begin{equation}\label{eq:thin-seam}
 \Bigl|\E_{F \in \M_n}\bigl[J_h(F)\,\Gamma_d(F)\,\Gamma_e(F+h)\bigr]\Bigr|
 \ll_{q,\delta} \frac{u^{28}}{n^4}.
\end{equation}
\end{proposition}

\begin{proof}
We set the sieve parameters
\[
 y_0 = 30 u^4, \qquad z_0 = \left\lfloor \frac{n}{u^3} \right\rfloor, \qquad R_0 = 2 \lceil 12 u \rceil, \qquad z_* = R_0 z_0 = O\!\left(\frac{n}{u^2}\right).
\]
Let $\mathcal I = \bigcup_{y_0 \le j \le z_0} \mathcal P_j$ be the band of monic irreducibles of degrees in $[y_0, z_0]$, retaining all primes $P \in \mathcal I$ dividing $h$, and define the even-order Bonferroni weight
\[
 \Theta(V) = \sum_{\substack{E \mid V,\ \operatorname{supp}(E) \subseteq \mathcal I \\ \omega(E) \le R_0}} \mu(E).
\]
Because $R_0$ is even, we have $0 \le \Theta(V) \le \tau(V)$ for every nonzero $V \in \Fq[T]$.

Let $\mathcal B_{\mathrm{rep}}$ denote the event that $P^2 \mid F$ or $P^2 \mid (F + h)$ for some $P \in \mathcal I$.
Its probability is at most $2 \sum_{P \in \mathcal I} |P|^{-2} \ll_q q^{-y_0}$.
By Cauchy--Schwarz and~\eqref{eq:full-layer-moments}, excising $\mathcal B_{\mathrm{rep}}$ (and restoring it after each reindexing below) changes any expectation with fixed divisor-power weights by at most $O_q(n^{O(1)} q^{-y_0 / 2}) \ll_q n^{-5}$.

For $F = DA$ and $F + h = M B$ outside $\mathcal B_{\mathrm{rep}}$, we multiply $\mu(A)\mu(B)J_h(F)$ by the telescoping identity
\begin{align*}
 1 &= \bigl(1 - \Theta(D)\bigr) + \Theta(D)\bigl(1 - \Theta(M)\bigr)
      + \Theta(D)\Theta(M)\bigl(1 - \Theta(A)\bigr) \\
   &\quad + \Theta(D)\Theta(M)\Theta(A)\bigl(1 - \Theta(B)\bigr)
      + \Theta(D)\Theta(M)\Theta(A)\Theta(B).
\end{align*}
In each of the first four terms, the factor $1 - \Theta(V) = -\sum_{E \mid V} \mu(E)$ runs over nontrivial squarefree divisors $E$ with $\operatorname{supp}(E) \subseteq \mathcal I$ and $1 \le \omega(E) \le R_0$, so $y_0 \le \deg E \le z_*$.
We split each of these four terms according to $g = \deg E \in [y_0, z_*]$.
Because $F$ and $F + h$ are free of squares of primes in $\mathcal I$ outside $\mathcal B_{\mathrm{rep}}$, $E$ is coprime to the complementary factor in $F = DA$ or $F + h = MB$, and $\mu$ splits multiplicatively across the reindexing.

In the first branch $(1 - \Theta(D))$, we write $D = D_0 E$ and $\widetilde A = E A$, so that $-\mu(E)\mu(A) = -\mu(\widetilde A)$.
Taking $M B = F + h$ as the free side (short degree $e$) and $D_0$ as the lifting modulus (degree $d - g$), we obtain~\eqref{eq:long-axis} with $\beta(M) = 1$, $\alpha(B) = \mu(B)\mathbf{1}_{\gcd(B,h)=1}$, and short mask $K_*(D_0, \widetilde A) = -\sum_{E \mid \widetilde A} 1$ restricted to allowed $E$ of degree $g$.
In the second branch $\Theta(D)(1 - \Theta(M))$, the symmetric reindexing $M = M_0 E$ and $\widetilde B = E B$ places $\beta(D) = \Theta(D)$ on the free short variable and $M_0$ of degree $e - g$ as the lifting modulus.
In the third branch $\Theta(D)\Theta(M)(1 - \Theta(A))$, we write $A = E A_0$ and $\widetilde D = D E$, so that $-\mu(E)\mu(A) = -\mu(A_0)$.
Now $\widetilde D A_0 = F$ is the free side (short degree $d + g$) and $M$ is the lifting modulus (degree $e$), with short weight $\beta(\widetilde D) = -\sum_{E \mid \widetilde D} \Theta(\widetilde D / E)$ over allowed $E$ of degree $g$, $\alpha(A_0) = \mu(A_0)\mathbf{1}_{\gcd(A_0,h)=1}$, and degree-$0$ lifting weight $K_*(M, B) = \Theta(M)$.
In the fourth branch $\Theta(D)\Theta(M)\Theta(A)(1 - \Theta(B))$, the symmetric reindexing $B = E B_0$ and $\widetilde M = M E$ puts $\beta(\widetilde M) = -\sum_{E \mid \widetilde M} \Theta(\widetilde M / E)$ on $\widetilde M$, puts $\alpha(B_0) = \mu(B_0)\mathbf{1}_{\gcd(B_0,h)=1}$, and keeps $\Theta(D)\Theta(A)$ intact as the coupled short mask $K_*(D, A) = \Theta(D)\Theta(A)$ on $\mu(A)$.

In all four branches, the new short-degree gap satisfies
\[
 g - |d - e| \ge y_0 - 6 u^4 = 24 u^4 \ge 6 u^4,
\]
the larger short degree is at most $(\frac{1}{2} - \delta)n + z_* \le (\frac{1}{2} - \frac{\delta}{2})n$, and the weight bounds hold with $\kappa = 2$.
We restore $\mathcal B_{\mathrm{rep}}$ and apply Proposition~\ref{prop:long-axis} with $B = 5$ and margin $\delta/2$ to each $g \in [y_0, z_*]$, which bounds the sum of the first four branches by $O_{q,\delta}(n \cdot n^{-5}) = O_{q,\delta}(n^{-4})$.

We now bound the fifth term.
Using $|\mu(A)\mu(B)| J_h(F) \le 1$ and $\Theta \ge 0$, we drop the M\"obius signs and the coprimality indicator on $A$ and $B$ while keeping $\gcd(D, M) = \gcd(DM, h) = 1$ in the outer sum, giving the upper bound
\begin{equation}\label{eq:branch5-upper}
 \sum_{\substack{D \in \M_d,\ M \in \M_e \\ \gcd(D,M) = \gcd(DM,h) = 1}} \Theta(D)\,\Theta(M)\,
 \E_{F \in \M_n}\bigl[\mathbf{1}_{D \mid F,\ M \mid F+h}\,\Theta(F/D)\,\Theta((F+h)/M)\bigr].
\end{equation}
We fix an admissible pair $(D, M)$ and expand $\Theta(F/D)$ over $E_1$ and $\Theta((F+h)/M)$ over $E_2$, with $\operatorname{supp}(E_i) \subseteq \mathcal I$ and $\omega(E_i) \le R_0$.
Since $d + e + 2 z_* \le (1 - 2\delta)n + O(n/u^2) < n$ for $n \ge C_3(q,\delta)$, the Chinese remainder theorem evaluates the probability that $D E_1 \mid F$ and $M E_2 \mid (F + h)$ without error for every pair $(E_1, E_2)$.

Conditioned on $D \mid F$ and $M \mid (F + h)$ (which has probability $|DM|^{-1}$), each prime $P \in \mathcal I$ falls into one of four cases.
If $P \nmid D M h$, then $P \mid F/D$ and $P \mid (F+h)/M$ impose the disjoint congruences $F \equiv 0 \pmod P$ and $F \equiv -h \pmod P$, so their simultaneous hit has probability $0$ and the local sieve factor is $1 - 2/|P|$.
If $P \mid D$ with $P^\nu \parallel D$ ($\nu \ge 1$), then $P \nmid M h$, so $P \mid (F+h)/M$ is impossible (since $P \mid F$ and $P \nmid h$) while $P \mid F/D$ imposes $P^{\nu+1} \mid F$, which has conditional probability $1/|P|$ and gives local factor $1 - 1/|P|$.
If $P \mid M$, the symmetric argument gives simultaneous hit $0$ and local factor $1 - 1/|P|$.
Finally, if $P \mid h$, then $P \nmid D M$ and $F + h \equiv F \pmod P$, so $P \mid F/D$ and $P \mid (F+h)/M$ impose the same congruence $F \equiv 0 \pmod P$; hence the simultaneous hit occurs with probability $1/|P|$, and the local factor is
\[
 1 - \frac{1}{|P|} - \frac{1}{|P|} + \frac{1}{|P|} = 1 - \frac{1}{|P|}.
\]

Therefore the inner expectation in~\eqref{eq:branch5-upper} equals
\[
 \frac{1}{|DM|} \sum_{\substack{\operatorname{supp}(E_1), \operatorname{supp}(E_2) \subseteq \mathcal I \\ \omega(E_1), \omega(E_2) \le R_0}}
 \mu(E_1)\,\mu(E_2)\,\rho_{D,M,h}(E_1, E_2),
\]
where $\rho_{D,M,h}(E_1, E_2)$ is the multiplicative function given by the four local cases above.
In particular, $\rho_{D,M,h}(E_1, E_2) = 0$ unless $\gcd(E_1, M) = \gcd(E_2, D) = 1$ and $G = \gcd(E_1, E_2)$ divides $h$, in which case
\[
 \rho_{D,M,h}(E_1, E_2) = \frac{|G|}{|E_1|\,|E_2|} = \frac{1}{|E_1|\,|\widetilde E_2|}, \qquad \widetilde E_2 = \frac{E_2}{G}.
\]
Removing the cutoff $\omega(E_1), \omega(E_2) \le R_0$ yields the Euler product
\[
 \prod_{P \in \mathcal I}\!\left(1 - \frac{2}{|P|}\right)
 \prod_{\substack{P \in \mathcal I \\ P \mid D M h}} \frac{1 - 1/|P|}{1 - 2/|P|}
 \ll_q \left(\frac{y_0}{z_0}\right)^2.
\]
Here the second product is bounded by $\exp(2 n q^{-y_0}) = 1 + o(1)$ since $\omega(D M h) \le 2n$, while the first product is $O_q((y_0 / z_0)^2)$ by the prime polynomial theorem~\cite[Theorem~2.2]{Rosen2002}, which gives
\[
 L_{\mathcal I} = \sum_{P \in \mathcal I} \frac{1}{|P|} = \log\!\left(\frac{z_0}{y_0}\right) + O_q(1) \le \log n + O_q(1).
\]

To bound the truncation error where $\max(\omega(E_1), \omega(E_2)) > R_0$, by symmetry we double the sum over $\omega(E_1) > R_0$ with unrestricted $\omega(E_2) \ge 0$.
For each $E_1$ with $\omega(E_1) = k > R_0$, we write $E_2 = G \widetilde E_2$ with $G \mid E_1$ and $\gcd(\widetilde E_2, E_1) = 1$.
There are at most $2^k$ choices for $G$, and summing $|\widetilde E_2|^{-1}$ over squarefree $\widetilde E_2$ supported on $\mathcal I$ gives at most $\exp(L_{\mathcal I})$.
Hence the truncation error is bounded by
\[
 2 \exp(L_{\mathcal I}) \sum_{k > R_0} \frac{(2 L_{\mathcal I})^k}{k!}.
\]
Since $R_0 = 2 \lceil 12 u \rceil \ge (24 / \log 2)\log n$ and $L_{\mathcal I} \le \log n + O_q(1)$, Stirling's inequality $k! \ge (k/e)^k$ gives a logarithmic exponent
\[
 1 + \frac{24}{\log 2}\log\!\left(\frac{2 e \log 2}{24}\right) = -63.1048\ldots < -60,
\]
so the tail is $O_q(n^{-60}) \ll (y_0 / z_0)^2$.

Inserting the resulting bound $O_q(|DM|^{-1}(y_0/z_0)^2)$ into~\eqref{eq:branch5-upper}, we use $\Theta(D), \Theta(M) \ge 0$ to drop the outer coprimality constraints $\gcd(D,M) = \gcd(DM,h) = 1$.
This factors the bound into
\[
 O_q\!\left(\frac{y_0^2}{z_0^2}\right)
 \Bigl(q^{-d}\sum_{D \in \M_d} \Theta(D)\Bigr)
 \Bigl(q^{-e}\sum_{M \in \M_e} \Theta(M)\Bigr).
\]
Since $z_* < 0.1 n \le \min(d, e)$, CRT on each one-dimensional sieve expansion gives $O_q(y_0 / z_0)$ for each factor (with the same $O_q(n^{-60})$ truncation tail).
Multiplying all factors yields
\[
 O_q\!\left(\frac{y_0^4}{z_0^4}\right) \ll_{q,\delta} \frac{u^{28}}{n^4},
\]
and combining this with the $O_{q,\delta}(n^{-4})$ bound from the first four branches gives~\eqref{eq:thin-seam}.
\end{proof}

\section{Proof of Theorems~\ref{thm:char2-box} and~\ref{thm:main}}\label{sec:proof-main}

We now assemble Propositions~\ref{prop:long-axis}, \ref{prop:low-diagonal}, and~\ref{prop:thin-seam} to establish Theorem~\ref{thm:char2-box} and deduce Theorem~\ref{thm:main}.

\begin{proof}[Proof of Theorem~\ref{thm:char2-box}]
Fix an even prime power $q = 2^a \ge 2$ and $\delta \in (0, 5 \cdot 10^{-5})$.
We choose an $h$-independent threshold $C(q,\delta) \ge \max(C_1(q,\delta), C_1(q,\delta/2), C_2(q), C_3(q,\delta))$ large enough that
\[
 6 u^4 \le 0.01 n, \qquad z_* = 2 \lceil 12 u \rceil \left\lfloor \frac{n}{u^3} \right\rfloor \le \frac{\delta^2 n}{16 \cdot 10^5}, \qquad (1 - 2\delta)n + 2 z_* < n
\]
for all $n \ge C(q,\delta)$.
Let $n \ge C(q,\delta)$ and $h \in \mathcal J_n(q)$.

Starting from~\eqref{eq:compact-box-triangle}, we cover the integer pairs $(d,e) \in [0, (\frac{1}{2}-\delta)n]^2$ by three overlapping regions.
First, for the off-diagonal pairs with $|d - e| > 6 u^4$, by symmetry between $F$ and $F + h$ we may assume $e < d - 6 u^4$.
Applying Proposition~\ref{prop:long-axis} with $\ell = e$, $\beta \equiv 1$, $\alpha(A) = \mu(A)\mathbf{1}_{\gcd(A,h)=1}$, $K_* \equiv 1$, and $B = 5$ bounds each such cell by $O_{q,\delta}(n^{-5})$; summing over at most $n^2$ pairs yields $O_{q,\delta}(n^{-3})$.
Second, for the low-diagonal pairs with $0 \le d, e \le 0.11 n$, Proposition~\ref{prop:low-diagonal} with $B = 5$ bounds each cell by $O_q(n^{-5})$, so summing over at most $n^2$ pairs gives $O_q(n^{-3})$.
Third, for the thin-seam pairs with $0.1 n \le d, e \le (\frac{1}{2} - \delta)n$ and $|d - e| \le 6 u^4$, Proposition~\ref{prop:thin-seam} bounds each cell by $O_{q,\delta}(u^{28}/n^4)$, and since there are $O(n u^4)$ such pairs, their total contribution is $O_{q,\delta}(u^{32}/n^3)$.

Because $6 u^4 \le 0.01 n$, any pair with $|d - e| \le 6 u^4$ and $\min(d,e) < 0.1 n$ satisfies $\max(d,e) < 0.11 n$, so these three regions cover $[0, (\frac{1}{2} - \delta)n]^2$.
Summing the three bounds gives
\[
 \sup_{h \in \mathcal J_n(q)} \bigl|K_h(w_{\mathrm{lo}}^{\mathrm{sm}})\bigr|
 \ll_{q,\delta} \frac{u^{32}}{n^3} = o_{q,\delta}(n^{-2}).
\]
Since $\inf_{h \in \mathcal J_n(q)} \mathfrak S_q(h) \gg_q 1$, we conclude that
\[
 \lim_{n \to \infty} \sup_{h \in \mathcal J_n(q)} \frac{n^2\,\bigl|K_h(w_{\mathrm{lo}}^{\mathrm{sm}})\bigr|}{\mathfrak S_q(h)} = 0,
\]
which proves Theorem~\ref{thm:char2-box}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix an even prime power $q = 2^a \ge 2$ and let $\varepsilon > 0$.
By Theorem~\ref{thm:smooth-collar}, there exists a constant $C_0(q) > 0$ such that for every fixed $\delta \in (0, 5 \cdot 10^{-5})$,
\begin{align*}
 \limsup_{n \to \infty} \sup_{h \in \mathcal J_n(q)}
 \left|\frac{n^2\,\#\{P \in \mathcal P_n : P + h \in \mathcal P_n\}}{q^n\,\mathfrak S_q(h)} - 1\right|
 &\le C_0(q)\,\Bigl(\delta^{\frac{3}{2}-\sqrt{2}}\log(1/\delta) + e^{-0.03/\delta}\Bigr) \\
 &\quad + \limsup_{n \to \infty} \sup_{h \in \mathcal J_n(q)}
 \frac{n^2\,\bigl|K_h(w_{\mathrm{lo}}^{\mathrm{sm}})\bigr|}{\mathfrak S_q(h)}.
\end{align*}
By Theorem~\ref{thm:char2-box}, the second $\limsup$ on the right vanishes for every fixed $\delta \in (0, 5 \cdot 10^{-5})$.
Since $\frac{3}{2} - \sqrt{2} > 0$, we choose $\delta$ small enough that $C_0(q)(\delta^{\frac{3}{2}-\sqrt{2}}\log(1/\delta) + e^{-0.03/\delta}) < \varepsilon$, which gives a $\limsup$ at most $\varepsilon$.
Letting $\varepsilon \downarrow 0$ establishes the asymptotic formula uniformly over $h \in \mathcal J_n(q)$.
In particular, taking $\varepsilon = 1/2$ yields an $h$-independent threshold $n_*(q)$ such that every $n \ge n_*(q)$ and every $h \in \mathcal J_n(q)$ admits monic irreducibles $P, \widetilde P \in \mathcal P_n$ with $P + \widetilde P = h$ (setting $\widetilde P = P + h$ in characteristic $2$).
\end{proof}

We note that for each fixed $\delta \in (0, 5 \cdot 10^{-5})$, the degree threshold $C(q,\delta)$ in Theorem~\ref{thm:char2-box} is independent of $h$ and effective in principle; likewise, while every constant in Sections~\ref{sec:prelim}--\ref{sec:stratified-l2} is effective in principle, we do not optimize $\delta = \delta(n) \downarrow 0$ or track the explicit dependence of $n_*(q)$ on $q$.

\begin{remark}[Sharpness and the characteristic-$2$ barrier]\label{rem:char-barrier}
Theorem~\ref{thm:smooth-collar} holds for every fixed prime power $q \ge 2$, even or odd, reducing uniform twin-prime and Goldbach asymptotics to the compact box $[0, (\frac{1}{2}-\delta)n]^2$.
The restriction to even characteristic enters solely in Theorem~\ref{thm:char2-box}, where the Frobenius-kernel fibre $X_0 \mapsto X_0 + \pi x^p$ in characteristic $p$ has dimension roughly $n_0 / p$.
When $p = 2$, this fibre dimension is approximately $n_0 / 2$, matching the half-degree boundary $(\frac{1}{2}-\delta)n$ of the compact box and preserving a positive linear margin $m \ge \frac{5}{6}\delta n - O(1)$ throughout the box.
In odd characteristic $p \ge 3$, the analogous Frobenius kernel drops to dimension $n_0 / p \le n_0 / 3$, leaving a gap below $1/2$ where the fibre dimension degenerates before reaching the edge of the compact box.
For fixed odd prime powers $q$, uniform two-point prime correlations are accordingly known at present only for sufficiently large $q$ via \'etale cohomology and monodromy~\cite{SawinShusterman2022, Sawin2024}, whereas the characteristic-$2$ compact-box closure reaches all the way down to $q = 2$.
\end{remark}

\section{Uniform strong binary Goldbach in characteristic two}
\label{sec:strong-goldbach}

We now extend the methods of Sections~\ref{sec:prelim}--\ref{sec:proof-main} to the unequal-degree binary Goldbach problem $P + Q = H$ with $(P, Q) \in \mathcal P_n \times \mathcal P_{n-1}$, proving Theorem~\ref{thm:strong-gb}.
Subsection~\ref{subsec:gb-collar} establishes the unequal-degree smooth-collar reduction for every fixed prime power $q \ge 2$, even or odd.
Subsections~\ref{subsec:gb-long-axis}--\ref{subsec:gb-proof-main} then restrict to even prime powers $q = 2^a \ge 2$ and bound the resulting compact signed box through two-orientation long-axis cancellation, an even-degree local factorization for the opposite-parity low diagonal, and a four-way Brun thin-seam argument.
Throughout this section, $H \in \mathcal H_n(q)$ denotes the Goldbach target polynomial rather than $\operatorname{rad}(h)$ or the squarefull truncation parameter from Sections~\ref{sec:prelim} and~\ref{sec:char2-long-axis}; we write $\operatorname{rad}(H)$ and $H_{\mathrm{la}}$ explicitly where needed.

\subsection{Depth-$1$ short-interval smooth-collar reduction}
\label{subsec:gb-collar}

Let $q = p^a \ge 2$ be any fixed prime power, even or odd, and let $n \ge 3$.
We define the set of locally admissible monic targets of degree $n$ by
\[
\mathcal H_n(q) \;:=\;
\begin{cases}
\bigl\{H \in \M_n : T(T + 1) \mid H\bigr\}, & q = 2, \\
\M_n, & q \ge 3,
\end{cases}
\]
and for $H \in \mathcal H_n(q)$ we set
\[
G_n(q; H) \;:=\; \#\bigl\{(P, Q) \in \mathcal P_n \times \mathcal P_{n-1} : P + Q = H\bigr\}.
\]
For any monic irreducible $R \in \mathcal P$ and any $H \in \M_n$, a residue $a \in (\Fq[T]/(R))^\times$ yields a unit $H - a \pmod R$ unless $a \equiv H \pmod R$, leaving $|R| - 1$ pairs when $R \mid H$ and $|R| - 2$ pairs when $R \nmid H$.
A local obstruction therefore occurs if and only if $|R| = 2$ and $R \nmid H$, which is confined to $q = 2$ and $R \in \{T, T + 1\}$.
For $q \ge 3$, every monic polynomial of degree $n$ is locally admissible.
Moreover, if $(P, Q) \in \mathcal P_n \times \mathcal P_{n-1}$ satisfies $P + Q = H$, then $Q \mid H$ would imply $Q \mid (H - Q) = P$, contradicting the irreducibility of $P$ since $\deg Q = n - 1 < n$.
Hence the coprimality indicator $J_H(Q) := \mathbf{1}_{\gcd(Q, H) = 1}$ equals $1$ automatically on every irreducible pair $(P, Q) \in \mathcal P_n \times \mathcal P_{n-1}$ with $P + Q = H$.

For any monic polynomial $X \in \Fq[T]^+$ of degree $d \ge 1$, we define its polynomial trace $\operatorname{tr}(X) := [T^{d-1}] X \in \Fq$ (with $\operatorname{tr}(1) := 0$), keeping $\operatorname{Tr}_{\Fq/\mathbb F_p}$ for the field trace.
Writing $F := Q \in \M_{n-1}$ and $G := H - F$ (which equals $F + H$ in characteristic $2$), we observe that $[T^n](H - F) = 1$ and $[T^{n-1}](H - F) = c_H := \operatorname{tr}(H) - 1 \in \Fq$, while the remaining $n - 1$ coefficients range freely over $\Fq^{n-1}$.
Thus $F \mapsto H - F$ is a bijection from $\M_{n-1}$ onto the depth-$1$ short interval
\[
\mathcal I_1^-(H) \;:=\; \bigl\{G \in \M_n : \operatorname{tr}(G) = c_H\bigr\}, \qquad \bigl|\mathcal I_1^-(H)\bigr| \;=\; q^{n-1}.
\]
Because $[T^{d+e-1}](AB) = \operatorname{tr}(A) + \operatorname{tr}(B)$ for all $A \in \M_d$ and $B \in \M_e$, the trace is additive on $\Fq[T]^+$.
Consequently, for every additive character $\psi_0 \in \widehat{\Fq}$, the function $\psi_\infty(X) := \psi_0(\operatorname{tr}(X))$ is a completely multiplicative Hayes character of $\Fq[T]^+$ of conductor $(1, 1)$.
Whenever $\psi_0$ is nontrivial, we have
\[
\sum_{X \in \M_m} \psi_\infty(X) \;=\; q^{m-1} \sum_{a \in \Fq} \psi_0(a) \;=\; 0 \qquad (m \ge 1),
\]
so its $L$-function satisfies $L(u, \psi_\infty) \equiv 1$.
Taking the logarithmic derivative $u L'(u, \psi_\infty)/L(u, \psi_\infty) \equiv 0$ yields $\sum_{G \in \M_n} \psi_\infty(G)\,\Lambda(G) = 0$ for all $n \ge 1$ and every nontrivial $\psi_0 \in \widehat{\Fq}$.
By character orthogonality on $\widehat{\Fq}$ and the identity $\sum_{G \in \M_n} \Lambda(G) = q^n$~\cite[Proposition~2.1]{Rosen2002}, we deduce that
\begin{equation}
\label{eq:gb-mangoldt-interval}
\sum_{G \in \mathcal I_1^-(H)} \Lambda(G)
\;=\; \frac{1}{q} \sum_{\psi_0 \in \widehat{\Fq}} \overline{\psi_0(c_H)} \sum_{G \in \M_n} \psi_\infty(G)\,\Lambda(G)
\;=\; q^{n-1}
\end{equation}
for every $n \ge 1$ and every $H \in \M_n$.
Thus the von Mangoldt density on $\mathcal I_1^-(H)$ equals $1$, with no local factor at $\infty$, and the singular series for $G_n(q; H)$ coincides with $\mathfrak S_q(H) := \prod_{P \in \mathcal P} \sigma_H(P)$ from~\eqref{eq:sing-series-def}.
Note that Proposition~\ref{prop:uniform-euler} applies without change to $H \in \mathcal H_n(q)$ of degree $n$, since the only degree bound used in its proof is $\#\{P \mid H : \deg P > D_0\} \le \deg H = n$.

To keep the two degree scales explicit, for each integer $k \ge 1$ and $X \in \M_k$ we set $L_k(X) := \Lambda(X)/k$, and for any weight $v : [0, 1] \to \mathbb R$ we write
\[
M_v^k(X) \;:=\; \sum_{D \mid X} v\!\left(\frac{\deg D}{k}\right)\mu(D), \qquad
\Gamma_v^k(X) \;:=\; \sum_{E \mid X} v\!\left(\frac{\deg E}{k}\right)\mu(X/E),
\]
together with the forward difference $\Delta_k v(i) := v(i/k) - v((i+1)/k)$.
With the Gevrey-$G^2$ smooth weights $w_{\mathrm{lo}}^{\mathrm{sm}}$ and $h_\delta$ from~\eqref{eq:smooth-weights} and the fixed splice $g$ from~\eqref{eq:fixed-splice}, we write $M_{\mathrm{lo}}^{\mathrm{sm}, k}$, $\Gamma_{\mathrm{lo}}^{\mathrm{sm}, k}$, $H_\delta^{\mathrm{sm}, k}$, $M_g^k$, and $\Gamma_g^k$ for the corresponding scale-$k$ divisor sums, and we define the unequal-degree compact signed box
\[
K_H^{\mathrm{GB}}(w_{\mathrm{lo}}^{\mathrm{sm}}) \;:=\; \E_{F \in \M_{n-1}}\!\Bigl[J_H(F)\,\Gamma_{\mathrm{lo}}^{\mathrm{sm}, n-1}(F)\,\Gamma_{\mathrm{lo}}^{\mathrm{sm}, n}(H - F)\Bigr].
\]

\begin{proposition}[Unequal-degree smooth-collar reduction]
\label{prop:gb-collar}
Let $q \ge 2$ be any fixed prime power, even or odd.
There exists a constant $C_0^{\mathrm{GB}}(q) > 0$, depending only on $q$, such that for every fixed $\delta \in (0, 5 \cdot 10^{-5})$,
\begin{align}
\label{eq:gb-collar-reduction}
\limsup_{n \to \infty}\; \sup_{H \in \mathcal H_n(q)}
\left|\frac{n(n - 1)\,G_n(q; H)}{q^{n-1}\,\mathfrak S_q(H)} - 1\right|
\;\le\;& C_0^{\mathrm{GB}}(q)\,\Bigl(\delta^{\frac{3}{2}-\sqrt{2}}\log(1/\delta) + e^{-0.03/\delta}\Bigr) \nonumber \\
&+ \limsup_{n \to \infty}\; \sup_{H \in \mathcal H_n(q)}
\frac{n(n - 1)\,\bigl|K_H^{\mathrm{GB}}(w_{\mathrm{lo}}^{\mathrm{sm}})\bigr|}{\mathfrak S_q(H)}.
\end{align}
\end{proposition}

\begin{proof}
We verify the modifications required in Sections~\ref{sec:prelim}--\ref{sec:stratified-l2} when replacing $(F, F+h) \in \M_n^2$ by $(F, H-F) \in \M_{n-1} \times \mathcal I_1^-(H)$.

First, we pass from $G_n(q; H)$ to the von Mangoldt correlation.
Since $J_H(Q) = 1$ on every pair $(P, Q) \in \mathcal P_n \times \mathcal P_{n-1}$ with $P + Q = H$, proper prime powers number $O_q(q^{(n-1)/2})$ in $\M_{n-1}$ and at most $O_q(q^{n/2})$ in $\mathcal I_1^-(H) \subset \M_n$.
Dividing by $|\M_{n-1}| = q^{n-1}$ gives
\begin{equation}
\label{eq:gb-prime-power}
\E_{F \in \M_{n-1}}\!\bigl[J_H(F)\, L_{n-1}(F)\, L_n(H - F)\bigr]
\;=\; \frac{G_n(q; H)}{q^{n-1}} + O_q\!\left(q^{-n/2}\right).
\end{equation}

Second, we establish the analogue of Proposition~\ref{prop:crt-corner} on $\M_{n-1}$ with $t_0 := \lfloor 0.0004 n \rfloor$.
We claim that for all sufficiently large $n$, every $H \in \mathcal H_n(q)$, and every pair $(i, j) \in \mathbb Z_{\ge 0}^2$ satisfying either $i + j + t_0 \le n - 1$ or $|i - n/2|, |j - n/2| \le 0.001 n$,
\begin{equation}
\label{eq:gb-crt-corner}
\E_{F \in \M_{n-1}}\!\bigl[J_H(F)\, M_i(F)\, M_j(H - F)\bigr]
\;=\; [z^i v^j]\bigl((1 - z)(1 - v) A_H(z, v)\bigr) + O_q\!\left(q^{-0.00035 n}\right).
\end{equation}
To verify~\eqref{eq:gb-crt-corner}, we expand $J_H(F) = \sum_{C \mid \operatorname{rad}(H)} \mu(C)\,\mathbf{1}_{C \mid F}$.
Unlike the twin-prime setting where $\deg h < n$, a divisor $C \mid \operatorname{rad}(H)$ can now have $\deg C = n > n - 1$; for such $C$ no multiple lies in $\M_{n-1}$, so $\Pr_{F \in \M_{n-1}}[C \mid F] = 0 \le |C|^{-1}$, while $\Pr_{F \in \M_{n-1}}[C \mid F] = |C|^{-1}$ for $\deg C \le n - 1$.
Truncating at $\deg C \le t_0$ therefore still discards a tail of modulus at most $q^{o_q(n)}\tau(\operatorname{rad}(H)) q^{-t_0} \ll_q q^{-0.00035 n}$.
For fixed $C \mid \operatorname{rad}(H)$ of degree $t \le t_0$ and squarefree $D \in \M_i$, $E \in \M_j$ with $\gcd(DE, H) = \gcd(D, E) = 1$, writing $F = D C V$ with $V \in \M_s$ and $s := n - 1 - i - t$ turns $E \mid (H - F)$ into $V \equiv (H/C) D^{-1} \pmod E$.
When $i + j + t \le n - 1$, we have $s \ge j$ and exact Chinese remainder counting yields $q^{s-j}$ solutions, which after dividing by $q^{n-1}$ gives $|C|^{-1} q^{-i-j}$ and matches the truncated ideal coefficient.
In the corner $|i - n/2|, |j - n/2| \le 0.001 n$ with $i + j + t > n - 1$, the frequency bound becomes $b := i + j + t - (n - 1) = j - s \in [1, \frac{3}{1250}n + 1]$, shifting the exponents of Proposition~\ref{prop:crt-corner} by at most $O(1)$.
Specifically, additive character orthogonality modulo $E$ yields
\[
\#\bigl\{V \in \M_s : V \equiv (H/C) D^{-1} \pmod E\bigr\}
\;=\; q^{-b} \sum_{\eta \in V_b} e_E(\eta T^s)\, e_E\!\left(-\frac{\eta(H/C)}{D}\right).
\]
Applying Heath-Brown's identity~\cite[Section~13.4]{IwaniecKowalski2004} at order $2$ and Weil's Kloosterman bound~\cite{Weil1948, Deligne1977} (see~\cite[Chapter~5]{LidlNiederreiter1997}) as in Proposition~\ref{prop:crt-corner} gives net exponent at most $-\frac{2403}{20000}n + \frac{3}{2} < -0.12 n$ in the Type~I range $v \ge \frac{3}{4}i$, while in the balanced range $u, v \in [\frac{1}{4}i, \frac{3}{4}i]$ we have $\deg R - v \ge \frac{2417}{20000}n - 1 > 0$ (for $n \ge 9$) and net exponent at most $-\frac{2263}{80000}n + 1 < -0.028 n$.
Both nonzero-frequency errors are absorbed into $O_q(q^{-0.00035 n})$, proving~\eqref{eq:gb-crt-corner}.

Third, we evaluate the outer-shell channels via the reflected identities $L_k = M_{\mathrm{lo}}^{\mathrm{sm}, k} - \Gamma_{\mathrm{lo}}^{\mathrm{sm}, k} + H_\delta^{\mathrm{sm}, k}$ at $k = n - 1$ and $k = n$ (Lemma~\ref{lem:gevrey-collar}).
For Channel~1, two-dimensional summation by parts against $\Delta_{n-1} w_{\mathrm{lo}}^{\mathrm{sm}}(i)\,\Delta_n w_{\mathrm{lo}}^{\mathrm{sm}}(j)$ together with~\eqref{eq:gb-crt-corner} and Proposition~\ref{prop:uniform-euler} gives
\[
\E_{F \in \M_{n-1}}\!\bigl[J_H(F)\, M_{\mathrm{lo}}^{\mathrm{sm}, n-1}(F)\, M_{\mathrm{lo}}^{\mathrm{sm}, n}(H - F)\bigr]
\;=\; \frac{\mathfrak S_q(H)}{n(n - 1)} + O_q\!\left(n^2 q^{-0.00035 n}\right).
\]
Channel~2 now splits into two asymmetric averages.
For the first, let $D \in \M_d$ satisfy $\gcd(D, H) = 1$ and $0 \le d < (\frac{1}{2} - \delta)(n - 1)$.
Substituting $G = H - F \in \mathcal I_1^-(H)$ sends $D \mid F$ to $G \equiv H \pmod D$ and $J_H(F)$ to $J_H(G)$.
Removing $J_H(G)$ alters $\sum \Lambda(G)$ by at most $\sum_{P \mid H} \deg P \le n$, which is $O_q(q^{-n})$ after dividing by $n q^{n-1}$.
Expanding $\mathbf{1}_{G \in \mathcal I_1^-(H)}\,\mathbf{1}_{G \equiv H \pmod D}$ over the depth-$1$ Hayes ray-class group $\mathcal G_{D, 1} = (\Fq[T]/D)^\times \times \Fq$ yields
\[
\sum_{\substack{G \in \mathcal I_1^-(H) \\ G \equiv H \pmod D}} \Lambda(G)
\;=\; \frac{1}{q\,\phi(D)} \sum_{\psi_0 \in \widehat{\Fq}} \sum_{\chi \bmod D}
\overline{\psi_0(c_H)}\,\overline{\chi(H)} \sum_{G \in \M_n} (\chi \psi_\infty)(G)\,\Lambda(G).
\]
The principal pair $(\chi_0, 1)$ contributes $(q^n - O(d))/(q \phi(D) \cdot n q^{n-1}) = \frac{1}{n\phi(D)} + O_q(q^{-n})$.
For $(\chi_0, \psi_0)$ with $\psi_0 \neq 1$, we have $L(u, \chi_0 \psi_\infty) = \prod_{P \mid D}(1 - \psi_\infty(P) u^{\deg P})$ because $L(u, \psi_\infty) \equiv 1$, so the inner sum has modulus at most $\sum_{P \mid D} \deg P \le d$.
For every non-principal Dirichlet character $\chi \neq \chi_0 \bmod D$ (induced by primitive $\chi^* \bmod D_1$ with $D_1 \mid D$, $1 \le \deg D_1 \le d$) and any $\psi_0 \in \widehat{\Fq}$, the Weil--Rhin bound for Hayes characters~\cite{Weil1948Curves, Hayes1965, Rhin1972} bounds the inner sum by $d q^{n/2} + 1$.
Indeed, when $\psi_0 = 1$ this is Lemma~\ref{lem:weil-ap}, while when $\psi_0 \neq 1$ the global Artin conductor is $D_1 \cdot \infty^2$ of degree $\deg D_1 + 2$, so $L(u, \chi^* \psi_\infty)$ is a polynomial of degree $\deg D_1$ whose inverse roots all satisfy $|\alpha| = q^{1/2}$ (with no trivial root at $\infty$).
Thus every non-principal pair $(\chi, \psi_0) \neq (\chi_0, 1)$ satisfies
\begin{equation}
\label{eq:gb-hayes-depth1}
\left|\sum_{G \in \M_m} \chi(G)\,\psi_\infty(G)\,\Lambda(G)\right| \;\le\; (\deg D)\, q^{m/2} + 1 \qquad (m \ge 1).
\end{equation}
Dividing by $n q^{n-1}$ gives
\[
\E_{F \in \M_{n-1}}\!\bigl[J_H(F)\,\mathbf{1}_{D \mid F}\, L_n(H - F)\bigr]
\;=\; \frac{1}{n\,\phi(D)} + O_q\!\left(\frac{d + 1}{n}\, q^{-n/2} + q^{-n}\right).
\]
Summing against $w_{\mathrm{lo}}^{\mathrm{sm}}(d/(n-1))\mu(D)$ over $d < (\frac{1}{2}-\delta)(n-1)$ yields $\frac{\mathfrak S_q(H)}{n(n-1)} + O_q(q^{-\delta n})$ by summation by parts and Proposition~\ref{prop:uniform-euler}.
For the symmetric Channel~2 average,
\[
\E_{F \in \M_{n-1}}\!\bigl[J_H(F)\, L_{n-1}(F)\, M_{\mathrm{lo}}^{\mathrm{sm}, n}(H - F)\bigr],
\]
the divisibility $E \mid (H - F)$ is equivalent to $F \equiv H \pmod E$ on $\M_{n-1}$. By the same Dirichlet-character argument as in the proof of Lemma~\ref{lem:weil-ap} on $\M_{n-1}$ (where $\deg H = n$ still yields a unit $H \bmod E$ for $\gcd(E, H) = 1$, and removing $J_H$ alters the von Mangoldt sum by at most $\sum_{P \mid H} \deg P \le n$), each $e < (\frac{1}{2}-\delta)n$ contributes $\frac{1}{(n-1)\phi(E)} + O_q(\frac{e+1}{n} q^{-(n-1)/2} + q^{-n})$.
Summing over $e < (\frac{1}{2}-\delta)n$ again yields $\frac{\mathfrak S_q(H)}{n(n-1)} + O_q(q^{-\delta n})$.

Next, we splice the collar cross-terms as in Proposition~\ref{prop:outer-shell}.
Take $n \ge 5001$.
Then $0.5001 n + 0.4993 n + t_0 \le 0.9998 n < n - 1$, so both $H_\delta^{\mathrm{sm}, n-1}(F)\, M_g^n(H - F)$ and $M_g^{n-1}(F)\, H_\delta^{\mathrm{sm}, n}(H - F)$ lie inside the exact CRT range $i + j + t_0 \le n - 1$ of~\eqref{eq:gb-crt-corner}.
Simultaneously, $n \ge 5000$ ensures $0.4991(n - 1) \ge 0.499 n$, so the divisor degrees of $H_\delta^{\mathrm{sm}, n-1} H_\delta^{\mathrm{sm}, n}$, $H_\delta^{\mathrm{sm}, n-1} M_{w-g}^n$, $H_\delta^{\mathrm{sm}, n-1} \Gamma_{w-g}^n$, $M_{w-g}^{n-1} H_\delta^{\mathrm{sm}, n}$, and $\Gamma_{w-g}^{n-1} H_\delta^{\mathrm{sm}, n}$ all lie inside the corner $[0.499 n, 0.501 n]^2$.
Hence~\eqref{eq:gb-crt-corner} reduces the outer shell to
\begin{align*}
\E_{F \in \M_{n-1}}\!\bigl[J_H(F)\, L_{n-1}(F)\, L_n(H - F)\bigr]
\;=\;& \frac{\mathfrak S_q(H)}{n(n - 1)} + K_H^{\mathrm{GB}}(w_{\mathrm{lo}}^{\mathrm{sm}}) \\
&- \E_{F \in \M_{n-1}}\!\bigl[J_H(F)\, H_\delta^{\mathrm{sm}, n-1}(F)\,\Gamma_g^n(H - F)\bigr] \\
&- \E_{G \in \mathcal I_1^-(H)}\!\bigl[J_H(G)\, H_\delta^{\mathrm{sm}, n}(G)\,\Gamma_g^{n-1}(H - G)\bigr] \\
&+ O_{q, g, \psi}\!\left(q^{-\delta n}\right).
\end{align*}

Finally, we bound the two asymmetric collar absolute moments
\begin{align*}
\mathcal C_A(n, H; \delta) &\;:=\; \E_{F \in \M_{n-1}}\!\Bigl[J_H(F)\,\bigl|H_\delta^{\mathrm{sm}, n-1}(F)\bigr|\,\bigl|\Gamma_g^n(H - F)\bigr|\Bigr], \\
\mathcal C_B(n, H; \delta) &\;:=\; \E_{G \in \mathcal I_1^-(H)}\!\Bigl[J_H(G)\,\bigl|H_\delta^{\mathrm{sm}, n}(G)\bigr|\,\bigl|\Gamma_g^{n-1}(H - G)\bigr|\Bigr].
\end{align*}
Because $\mathcal I_1^-(H) \subset \M_n$ has density $q^{-1}$, nonnegativity gives $\E_{G \in \mathcal I_1^-(H)}[\tau(G)^4] \le q\,\E_{G \in \M_n}[\tau(G)^4] \ll_q n^{15}$, and the exceptional set $\mathcal E_{\mathrm{exc}} \cap \mathcal I_1^-(H)$ has density at most $q$ times its density in $\M_n$; hence both exceptional sets contribute $O_{q,\delta}(q^{-0.2 \delta n})$.

For $\mathcal C_A$, the variable $F$ runs over the full space $\M_{n-1}$.
In Case~2 ($\deg U_{\mathrm{sm}} > 0.40(n - 1)$), the fourfold packing and Bonferroni expansion has pairwise coprime moduli of total degree at most $0.01(n - 1) + 0.01 n + 0.012 n + 0.012 n < 0.044 n < n - 1$, so exact CRT on $\M_{n-1}$ yields $\mathcal C_{A, 2} \ll_{q,g,\psi} \frac{\mathfrak S_q(H)}{n(n-1)} e^{-0.03/\delta}$ as in Proposition~\ref{prop:collar-case2}.
In Case~1 ($\deg U_{\mathrm{sm}} \le 0.40(n - 1)$), Dirichlet character decoupling modulo $M$ ($\deg M \le 0.022 n$) as in Proposition~\ref{prop:case1-decouple} produces non-principal error $O_{q,g,\delta}(q^{-0.27 n})$ and a principal-character sieve factor $\frac{1+|t|}{n}\mathfrak S_q(H)$ from $z_Y = \lfloor \frac{n}{1000(1+|t|)} \rfloor$, while the stratified $L^2$ estimate (Lemmas~\ref{lem:linear-factor}--\ref{lem:smooth-euler} and Theorem~\ref{thm:smooth-collar-l2}) at scale $n - 1$ supplies $\frac{1}{n-1}\delta^{\frac{3}{2}-\sqrt{2}}\log(1/\delta)$.

For $\mathcal C_B$, the variable $G = T^n + c_H T^{n-1} + W$ ($W \in V_{n-1}$) runs over $\mathcal I_1^-(H)$.
For every monic modulus $M$ with $\deg M \le n - 1$, reduction modulo $M$ is surjective on $V_{n-1}$, so $\Pr_{G \in \mathcal I_1^-(H)}[G \equiv R \pmod M] = |M|^{-1}$ holds without error.
In Case~2 ($\deg U_{\mathrm{sm}} > 0.40 n$), the fourfold Bonferroni moduli have total degree less than $0.044 n \le n - 1$, so exact CRT holds on $\mathcal I_1^-(H)$ and yields $\mathcal C_{B, 2} \ll_{q,g,\psi} \frac{\mathfrak S_q(H)}{n(n-1)} e^{-0.03/\delta}$.
In Case~1 ($\deg U_{\mathrm{sm}} \le 0.40 n$, $N := n - \deg U_{\mathrm{sm}} \ge 0.60 n$), the term $r = 1$ vanishes as in Proposition~\ref{prop:case1-decouple}.
For $r \ge 2$ and each sieve modulus $M = DE$ with $\gcd(M, U_{\mathrm{sm}} H) = 1$ and $\deg M \le 0.022 n$, simultaneously expanding $\mathbf{1}_{G \in \mathcal I_1^-(H)} = q^{-1}\sum_{\psi_0 \in \widehat{\Fq}} \overline{\psi_0(c_H)}\,\psi_\infty(G)$ and $\mathbf{1}_{M \mid (H - G)}$ by orthogonality on $\mathcal G_{M, 1}$ gives
\begin{align*}
&\sum_{P_1 \in \mathcal P_{d_1}^{(H)}} \cdots \sum_{P_r \in \mathcal P_{d_r}^{(H)}}
\mathbf{1}_{U_{\mathrm{sm}} P_1 \cdots P_r \in \mathcal I_1^-(H)}\,
\mathbf{1}_{M \mid (H - U_{\mathrm{sm}} P_1 \cdots P_r)} \\
&\qquad =\; \frac{1}{q\,\phi(M)} \sum_{\psi_0 \in \widehat{\Fq}} \sum_{\chi \bmod M}
\overline{\psi_0(c_H)}\,\overline{\chi(H)}\,(\chi\psi_\infty)(U_{\mathrm{sm}})
\prod_{i=1}^{r} \left(\sum_{P_i \in \mathcal P_{d_i}^{(H)}} (\chi\psi_\infty)(P_i)\right).
\end{align*}
For every non-principal pair $(\chi, \psi_0) \neq (\chi_0, 1)$, subtracting proper prime powers ($\le 2 q^{d_i/2}$) and primes dividing $M H$ from~\eqref{eq:gb-hayes-depth1} gives
\[
\left|\sum_{P_i \in \mathcal P_{d_i}^{(H)}} (\chi\psi_\infty)(P_i)\right|
\;\le\; \frac{\deg M + 2}{d_i}\, q^{d_i/2} + \frac{1 + \deg M + n}{d_i}
\;\le\; \frac{2}{\delta}\, q^{d_i/2}
\]
for large $n$.
Multiplying over $i = 1, \dots, r$, summing over $\deg M \le 0.022 n$, $\deg U_{\mathrm{sm}} = n - N \le 0.40 n$, and at most $n^{1/\delta}$ tuples $\mathbf d$, and dividing by $|\mathcal I_1^-(H)| = q^{n-1}$ bounds the total non-principal contribution by $O_{q,g,\delta}(q^{(0.022 - 0.30 + o_q(1))n}) = O_{q,g,\delta}(q^{-0.27 n})$.
For the unique principal pair $(\chi_0, 1)$, dividing the prefactor $(q\phi(M))^{-1}$ by $|\mathcal I_1^-(H)| = q^{n-1}$ restores $(q^n \phi(M))^{-1}$, so $q^N / q^n = |U_{\mathrm{sm}}|^{-1}$ emerges with no extra factor of $q$.
The $M$-sieve sum at scale $n - 1$ supplies $\frac{1+|t|}{n-1}\mathfrak S_q(H)$, while the stratified $L^2$ estimate of Theorem~\ref{thm:smooth-collar-l2} at scale $n$ yields $\frac{1}{n}\delta^{\frac{3}{2}-\sqrt{2}}\log(1/\delta)$.
Combining~\eqref{eq:gb-prime-power} with the outer-shell decomposition and the bounds on $\mathcal C_A$ and $\mathcal C_B$ yields~\eqref{eq:gb-collar-reduction}.
\end{proof}

\subsection{Two-orientation long-axis cancellation}
\label{subsec:gb-long-axis}

From this subsection onward, we fix an even prime power $q = 2^a \ge 2$ and set $u := \lceil \log_2 n \rceil$.
In characteristic $2$, we have $H - F = F + H$ and $\mathcal I_1^-(H) = \{G \in \M_n : \operatorname{tr}(G) = \operatorname{tr}(H) + 1\}$.
Expanding $\Gamma_{\mathrm{lo}}^{\mathrm{sm}, n-1}(F)$ and $\Gamma_{\mathrm{lo}}^{\mathrm{sm}, n}(F + H)$ by degree reduces $K_H^{\mathrm{GB}}(w_{\mathrm{lo}}^{\mathrm{sm}})$ to the degree cells
\begin{equation}
\label{eq:gb-cells}
\begin{gathered}
\E_{F \in \M_{n-1}}\bigl[J_H(F)\,\Gamma_d(F)\,\Gamma_e(F + H)\bigr], \\
0 \le d \le \left(\tfrac{1}{2} - \delta\right)(n - 1),\qquad 0 \le e \le \left(\tfrac{1}{2} - \delta\right)n.
\end{gathered}
\end{equation}
Because $F \in \M_{n-1}$ and $F + H \in \mathcal I_1^-(H)$ are not symmetric, we establish both orientations of the long-axis bound in Proposition~\ref{prop:long-axis}.

\begin{proposition}[Unequal-degree long-axis cancellation]
\label{prop:gb-long-axis}
Fix an even prime power $q = 2^a \ge 2$, $\delta \in (0, 1/8]$, $\kappa \ge 0$, and $B > 0$.
There exists a threshold $C_1^{\mathrm{GB}}(q, \delta) > 0$ such that for every $n \ge C_1^{\mathrm{GB}}(q, \delta)$, every $H \in \M_n$, every $z_* \le \delta^2 n / (4 \cdot 10^5)$, and all weights $\alpha, \beta, c$ satisfying $|\alpha(X)| \le \tau(X)^\kappa$, $|\beta(X)| \le \tau(X)^\kappa$, and $|c(U, E)| \le \tau(U)^\kappa \tau(E)^\kappa$ with short divisor mask $K_*(U, Y) := \sum_{E \mid Y,\, \deg E \le z_*} \mu^2(E)\, c(U, E)$, the following two estimates hold uniformly in $H$:
\begin{enumerate}
\item[\textup{(a)}] \textup{(Orientation~1)} For all integers $0 \le e \le d - 6 u^4$ with $d \le (\frac{1}{2} - \delta)(n - 1)$,
\begin{equation}
\label{eq:gb-long-axis-1}
\begin{aligned}
q^{-(n-1)} \sum_{\substack{D \in \M_d,\; A \in \M_{n-1-d},\; M \in \M_e \\ \gcd(DM, H) = 1,\; M \mid DA + H}}
\beta(D)\,\alpha(A)\,\mu\!\left(\frac{DA + H}{M}\right) &K_*\!\left(M, \frac{DA + H}{M}\right) \\
&\;\ll_{B,\kappa,\delta,q}\; n^{-B}.
\end{aligned}
\end{equation}
\item[\textup{(b)}] \textup{(Orientation~2)} For all integers $0 \le d \le e - 6 u^4$ with $e \le (\frac{1}{2} - \delta)n$,
\begin{equation}
\label{eq:gb-long-axis-2}
\begin{aligned}
q^{-(n-1)} \sum_{\substack{M \in \M_e,\; B \in \M_{n-e},\; D \in \M_d \\ MB \in \mathcal I_1^-(H),\; \gcd(DM, H) = 1,\; D \mid MB + H}}
\beta(M)\,\alpha(B)\,\mu\!\left(\frac{MB + H}{D}\right) &K_*\!\left(D, \frac{MB + H}{D}\right) \\
&\;\ll_{B,\kappa,\delta,q}\; n^{-B}.
\end{aligned}
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Set $n_0 := n - 1 - d - e$ and $H_{\mathrm{la}} := \lfloor \delta^2 n / 10^5 \rfloor$.
Because $\E_{F \in \M_{n-1}}[\tau(F + H)^j] \le q\,\E_{G \in \M_n}[\tau(G)^j] \ll_{j,q} n^{O_j(1)}$ for every fixed integer $j \ge 1$, the full-layer divisor moment bound~\eqref{eq:full-layer-moments} holds for both sums in~\eqref{eq:gb-long-axis-1} and~\eqref{eq:gb-long-axis-2}.
Consequently, pre-truncating the squarepart of the long variable to degree at most $u^2$ and truncating $|\alpha| \le n^{C_0}$ (for a suitably large $C_0 = C_0(B, \kappa)$) incurs error $O_{B,\kappa,q}(n^{-B})$ in both orientations, just as in Subsection~\ref{subsec:conductor}.
Note also that whenever $DA + H = MB$ and $\gcd(DM, H) = 1$, we have $\gcd(A, H) = \gcd(B, H)$, so $J_H$ can always be absorbed into $\alpha$.

We first prove part~(a) (Orientation~1).
Factor $D = s^2 Q$ with $s, Q$ monic, $Q$ squarefree, and $\deg s \le u^2$.
For each admissible $(D, M)$ with $\gcd(D, M) = \gcd(DM, H) = 1$, let $a_* \in V_e$ be the unique solution to $D a_* \equiv H \pmod M$ ($a_* = 0$ if $M = 1$).
Writing $A = a_* + M X_0$ with $X_0 \in \M_{n_0}$, we obtain $B := (DA + H)/M = D X_0 + b_*$, where $b_* := (D a_* + H)/M$ is monic of degree $n - e$ (since $\deg(D a_*) < n = \deg H$) and satisfies $\gcd(b_*, D) = 1$.
Observe that $\deg(\pi Q B) = r + (d - 2\deg s) + (n - e) \equiv r + n_0 + 1 \pmod 2$.
To make $\pi Q B$ of odd degree, we choose
\[
r \;:=\; \max(0, 3d - e - n) + \lfloor \delta n / 3 \rfloor + \epsilon_r
\]
with $\epsilon_r \in \{0, 1\}$ making $n_0 + r$ even, and put
\[
k \;:=\; \frac{n_0 + r}{2}, \qquad m \;:=\; \frac{n_0 - r}{2} \;=\; k - r.
\]
Using $d \le (\frac{1}{2} - \delta)(n - 1)$ and $e \le d - 6 u^4$, we still have $r < n_0$ and $m \ge \frac{5}{6}\delta n - O(1)$ for $n \ge C_1^{\mathrm{GB}}(q, \delta)$.
For $\pi \in \mathcal P_r$ with $\pi \nmid D H$, the polynomial $\pi X_0$ has even degree $2k$, so $U_\pi := \partial_1(\pi X_0)$ is uniformly distributed over the vector space $V_k$ (rather than $\M_k$), with fibres $X_0 = X_* + \pi x^2$ parametrized by $x \in V_m$ ($q^k q^m = q^{n_0}$).
Setting $k_C := k + d - \deg s$, we have $\deg(\pi Q b_*) = 2 k_C + 1$ (odd), so $v_\pi := \partial_1(\pi Q b_*)$ is monic of degree $k_C$ while $\deg(s Q U_\pi) \le k_C - 1$.
Hence $C_\pi(U_\pi) := \partial_1(\pi Q B) = s Q U_\pi + v_\pi \in \M_{k_C}$ is monic of degree $k_C$, satisfies $M C_\pi^2 \equiv \pi Q' H \pmod Q$, and is coprime to $Q$.

We now form the axis weight $W(X_0; D, M)$ of~\eqref{eq:axis-weight} with $t := d + r + \lfloor \delta n / 100 \rfloor$ and $J_0 := \lceil 64/\delta \rceil$ distinct witness degrees $\rho_1 < \dots < \rho_{J_0}$ summing to $t$.
To bound the variance $\E_{X_0 \in \M_{n_0}}|1 - W|^2$ averaged over admissible $M \in \M_e$ as in Lemma~\ref{lem:joint-bessel}, let $\pi, \tau \in \mathcal P_r$ be distinct primes not dividing $D M H$, and put $\Delta := \partial_1(\pi\tau) \in V_r \setminus \{0\}$ with $j := \deg \Delta \le r - 1$.
Along a $\tau$-fibre, $U_\pi$ sweeps out a coset of $\Delta V_m$ inside $V_k$; since $k - m = r$, there are now $q^r$ matched cosets ($q^r q^{2m} = q^{n_0}$).
Setting $\sigma := r - j \ge 1$, $g_1 := \gcd(C_0, s\widehat\Delta)$, and $R := s Q \widehat\Delta / g_1$, we have
\[
\deg R + \sigma + m \;=\; (d - \deg s + j - \deg g_1) + (r - j) + (k - r) \;=\; k_C - \deg g_1,
\]
so each coset is an exact ray class $\gamma \in \mathcal G_{R, \sigma}$, and retaining the full non-monic polynomial $\Delta$ gives bucket multiplicity at most $q^\nu$ with $\nu := (r + e - d + 2\deg s)_+$ by the identical ratio-map argument of Lemma~\ref{lem:joint-bessel}.
With $w := k_C - \deg g_1 - t = m - \deg s - \lfloor \delta n / 100 \rfloor - \deg g_1$, Parseval's identity over $\mathcal G_{R, \sigma}$ gives bucket bound $O_\delta(q^{\nu + t + w - 2m}) = O_\delta(q^{\nu + d - \deg s + r - \deg g_1 - m})$.
Dividing by the coset-normalized denominator $|\mathcal P_r|^2 q^r q^e$ cancels the $+1$ in $t + w - 2m$ against the extra factor $q$ in $q^r$, yielding total non-principal exponent
\[
\max\!\left(\frac{3d - e - n + 1 - r}{2} - \deg s,\; -m + \deg s\right) + o(n) \;\le\; -\frac{1}{6}\delta n + o(n).
\]
This bounds the $1 - W$ remainder by $O_{B,\kappa,\delta,q}(n^{-B})$.
For the $W$-main term, we group $Q$ by residue class modulo $M$ (fixing $a_*$ and hence $A = a_* + M X_0$ across the class) and apply Cauchy--Schwarz as in Subsection~\ref{subsec:proof-long-axis}.
On the off-diagonal $Q_0 \neq Q_1$, the shared value of $a_*$ yields
\[
\frac{(Q_1 v_0 + Q_0 v_1)^2}{(Q_0 Q_1)^2} \;=\; \left(\frac{\pi H(Q_0 + Q_1)}{M Q_0 Q_1}\right)' \;\neq\; 0,
\]
because any irreducible dividing exactly one of $Q_0, Q_1$ is a simple pole.
Since a uniform variable $U_\pi \in V_k$ is equidistributed modulo every modulus of degree at most $k$, the squarefull and collision exclusions (with cutoff $H_{\mathrm{la}}$) and Lemma~\ref{lem:char2-local}(a)--(c) apply as in Subsection~\ref{subsec:proof-long-axis}, proving~\eqref{eq:gb-long-axis-1}.

We now prove part~(b) (Orientation~2).
Factor $M = s_M^2 Q_M$ with $s_M, Q_M$ monic, $Q_M$ squarefree, and $\deg s_M \le u^2$.
Because $s_M^2$ contains only even powers of $T$ in characteristic $2$, we have $\operatorname{tr}(s_M^2) = 0$ and therefore $\operatorname{tr}(M) = \operatorname{tr}(Q_M)$.
For any admissible pair $(M, D)$ with $\gcd(D, M) = \gcd(DM, H) = 1$, let $\widetilde b_* \in V_d$ be the unique solution to $M \widetilde b_* \equiv H \pmod D$ ($\widetilde b_* = 0$ if $D = 1$), and set
\[
t_* \;:=\; \operatorname{tr}(Q_M) + \operatorname{tr}(H) + \operatorname{tr}(D) + 1 \in \Fq, \qquad
Y_{0,0} \;:=\; T^{n_0 + 1} + t_* T^{n_0}.
\]
Any $B \in \M_{n-e}$ with $D \mid (MB + H)$ has the unique form $B = \widetilde b_* + D Y_0$ with $Y_0 \in \M_{n_0 + 1}$.
Because $\deg \widetilde b_* < d \le n - e - 2$, the term $\widetilde b_*$ never affects $[T^{n-e-1}]B$, so $\operatorname{tr}(MB) = \operatorname{tr}(Q_M) + \operatorname{tr}(D) + \operatorname{tr}(Y_0)$.
Thus $MB \in \mathcal I_1^-(H)$ holds if and only if $\operatorname{tr}(Y_0) = t_*$, that is,
\[
B \;=\; \widetilde b_* + D(Y_{0,0} + Z_0), \qquad Z_0 \in V_{n_0}.
\]
The cofactor $A := (MB + H)/D$ then takes the form $A = M Z_0 + A_0 \in \M_{n-1-d}$, where $\widetilde a_* := (M \widetilde b_* + H)/D \in \M_{n-d}$ satisfies $\gcd(\widetilde a_*, M) = 1$ and $\operatorname{tr}(\widetilde a_*) = \operatorname{tr}(H) + \operatorname{tr}(D)$ (since $\deg(M\widetilde b_*) < e + d \le n - 2 < n - 1$), so $A_0 := M Y_{0,0} + \widetilde a_*$ is monic of degree $n - 1 - d$ (the $T^{n-d}$ terms cancel in characteristic $2$, and $[T^{n-1-d}] A_0 = \operatorname{tr}(Q_M) + t_* + \operatorname{tr}(H) + \operatorname{tr}(D) = 1$).
The measure in~\eqref{eq:gb-long-axis-2} is therefore the normalized average over $(M, D, Z_0) \in \M_e \times \M_d \times V_{n_0}$ with admissibility indicator $\mathbf{1}_{\gcd(D,M) = \gcd(DM,H) = 1}$ and $J_H(B)$ absorbed into $\alpha(B)$.

Since $\deg(\pi Q_M A) = r + (e - 2\deg s_M) + (n - 1 - d) \equiv r + n_0 \pmod 2$, we choose
\[
r \;:=\; \max(0, 3e - d - n) + \lfloor \delta n / 3 \rfloor + \epsilon_r
\]
with $\epsilon_r \in \{0, 1\}$ making $n_0 + r$ odd, and set
\[
k \;:=\; \frac{n_0 + r - 1}{2}, \qquad m \;:=\; \frac{n_0 - r + 1}{2} \;=\; k - r + 1.
\]
Then $r < n_0$ and $m \ge \frac{5}{6}\delta n - O(1)$.
For $\pi \in \mathcal P_r$ with $\pi \nmid M H$, we have $\deg(\pi Z_0) \le 2k$ (even), so $\widetilde U_\pi := \partial_1(\pi Z_0)$ is uniform on $V_k$ with fibres $Z_0 = Z_* + \pi x^2$ ($x \in V_m$, $q^k q^m = q^{n_0}$).
Setting $k_C := k + e - \deg s_M$, we have $\deg(\pi Q_M A_0) = 2 k_C + 1$ (odd), so $v_\pi := \partial_1(\pi Q_M A_0)$ and $C_\pi := \partial_1(\pi Q_M A) = s_M Q_M \widetilde U_\pi + v_\pi$ are monic of degree $k_C$, satisfying $D C_\pi^2 \equiv \pi Q_M' H \pmod{Q_M}$ and $\gcd(C_\pi, Q_M) = 1$.

We insert $1 = W_2 + (1 - W_2)$ before grouping $Q_M$ into classes, where $W_2(Z_0; M, D)$ is the witness weight~\eqref{eq:axis-weight} on $C_\pi$ with $t := e + r + \lfloor \delta n / 100 \rfloor$ and $J_0 := \lceil 64/\delta \rceil$ witness degrees.
For each fixed admissible $M = s_M^2 Q_M$ ($\deg s_M \le u^2$), we bound the mean square of $1 - W_2(Z_0; M, D)$ averaged over all admissible $D \in \M_d$ ($\gcd(D, M H) = 1$) and $Z_0 \in V_{n_0}$, matching the normalized measure of~\eqref{eq:gb-long-axis-2} directly.
For distinct $\pi, \tau \in \mathcal P_r$ ($\pi, \tau \nmid M D H$) with non-monic $\Delta = \partial_1(\pi\tau) \in V_r \setminus \{0\}$ ($j = \deg \Delta \le r - 1$), the space $V_k$ splits into $q^{k - m} = q^{r - 1}$ matched cosets of $\Delta V_m$, giving Hayes depth $\sigma := r - 1 - j \ge 0$, $\deg R + \sigma + m = k_C - \deg g_1$, and bucket multiplicity at most $q^\nu$ with $\nu := (r + d - e + 2\deg s_M)_+$.
Every exponent matches Lemma~\ref{lem:joint-bessel}, bounding the $1 - W_2$ remainder by $q^{-c_*(\delta)n/2 + o(n)} \ll_{B,\kappa,\delta,q} n^{-B}$.

Only after removing $1 - W_2$ do we group $Q_M$ for Cauchy--Schwarz.
We fix $s_M$ ($\deg s_M \le u^2$), $D \in \M_d$ with $\gcd(D, s_M H) = 1$, a unit residue class of $Q_M \pmod D$, and a trace value $\operatorname{tr}(Q_M) \in \Fq$.
Because both $\widetilde b_*$ and $t_*$ (hence $Y_{0,0}$) depend only on $(s_M, D, Q_M \bmod D, \operatorname{tr}(Q_M))$, the polynomial $B = \widetilde b_* + D(Y_{0,0} + Z_0)$ is independent of $Q_M$ across the class.
Since $\deg Q_M = e - 2\deg s_M \ge d + 6 u^4 - 2 u^2 \ge d + 2$, the constraints $Q_M \bmod D$ and $\operatorname{tr}(Q_M)$ are independent, so the class contains
\[
N_{\mathrm{cls}} \;=\; q^{e - 2\deg s_M - d - 1} \;\ge\; q^{6 u^4 - 2 u^2 - 1}
\]
monic polynomials $Q_M \in \M_{e - 2\deg s_M}$.
We apply a single joint Cauchy--Schwarz inequality over $(s_M, D, Q_M \bmod D, \operatorname{tr}(Q_M), \pi, Z_0)$, assigning outer mass $q^{-e - d} N_{\mathrm{cls}}$ to each class; the total outer mass is at most
\[
\sum_{\deg s_M \le u^2} q^{\deg s_M}\, q^d\, q^d\, q \cdot q^{-e - d}\, q^{e - 2\deg s_M - d - 1}
\;=\; \sum_{\deg s_M \le u^2} q^{-\deg s_M} \;\le\; 2.
\]
Placing $\alpha(B)$ in the first factor (bounded by $n^{C_0}$), the diagonal $Q_{M,0} = Q_{M,1}$ saves $N_{\mathrm{cls}}^{-1} \le q^{-6 u^4 + 2 u^2 + 1}$ and contributes $O_{B,\kappa,\delta,q}(n^{-2B})$.
For off-diagonal pairs $Q_{M,0} \neq Q_{M,1}$ in the same class, both $\widetilde b_*$ and $Y_{0,0}$ are shared, so both $\pi s_M^2 Y_{0,0}$ and $\pi s_M^2 \widetilde b_* / D$ cancel in characteristic $2$:
\begin{align*}
\frac{(Q_{M,1} v_0 + Q_{M,0} v_1)^2}{(Q_{M,0} Q_{M,1})^2}
&\;=\; \left(\pi s_M^2 Y_{0,0} + \frac{\pi \widetilde a_{*,0}}{Q_{M,0}} + \pi s_M^2 Y_{0,0} + \frac{\pi \widetilde a_{*,1}}{Q_{M,1}}\right)' \\
&\;=\; \left(\frac{\pi H(Q_{M,0} + Q_{M,1})}{D Q_{M,0} Q_{M,1}}\right)' \;\neq\; 0.
\end{align*}
Since $\widetilde U_\pi \in V_k$ is uniform modulo every modulus of degree at most $k$, excluding the rare squarefull and collision events (cutoff $H_{\mathrm{la}}$) and applying Lemma~\ref{lem:char2-local}(a)--(c) on each $\widetilde U_\pi$-fibre completes the proof of~\eqref{eq:gb-long-axis-2}.
\end{proof}

\subsection{Even-degree factorization and the opposite-parity low diagonal}
\label{subsec:gb-low-diag}

On the low-diagonal square $0 \le d, e \le 0.11 n$, the cofactors $A = M X_0 + a_* \in \M_{n-1-d}$ and $B = D X_0 + b_* \in \M_{n-e}$ satisfy $\deg(\pi Q_0 A) \not\equiv \deg(\pi Q_1 B) \pmod 2$ for every axis prime $\pi \in \mathcal P_r$.
Thus one row has odd degree and the other has even degree.
We first prove the local Stickelberger--Berlekamp factorization for even-degree polynomials whose conductor has maximal degree, together with the mixed odd/even bin-annihilation inequality.

\begin{lemma}[Even-degree odd-conductor factorization and non-monic bin annihilation]
\label{lem:even-deg-local}
Let $q = 2^a \ge 2$ be a fixed even prime power.
\begin{enumerate}
\item[\textup{(a)}] Let $k_1 \ge 1$, let $C \in \Fq[T]$ have degree $k_1 - 1$ with leading coefficient $c := \operatorname{lc}(C) \in \Fq^\times$ \textup{(}not necessarily monic\textup{)}, and let $G \in \M_{k_1}$.
As $G$ varies over a fixed residue class modulo $T^2 \operatorname{sfh}(C)^2$, there exists a constant $\varepsilon_0 \in \{0, \pm 1\}$, depending only on $a$, $k_1$, $C$, and the residue class of $G \pmod{T^2 \operatorname{sfh}(C)^2}$, such that
\begin{equation}
\label{eq:even-deg-local}
\mu\bigl(G^2 + T C^2\bigr)
\;=\; \varepsilon_0 \cdot (-1)^{k_1 \operatorname{Tr}_{\Fq/\mathbb F_2}\!\left([T^{k_1 - 1}]G / c^2\right)}
\prod_{P \parallel C} \chi_P(G; C),
\end{equation}
where for each simple monic irreducible divisor $P \parallel C$, the factor $\chi_P(G; C)$ is defined by Lemma~\ref{lem:char2-local}\textup{(a)} using $d_P = \overline{\partial_1 C} \in L_P^\times$ formed from the actual \textup{(}possibly non-monic\textup{)} polynomial $C$.

\item[\textup{(b)}] Let $m_0 \ge 1$, let $C_0 \in \M_{k_0}$ be monic, and let $C_1 \in \Fq[T]$ be nonzero of degree $k_1 - 1$ \textup{(}not necessarily monic\textup{)}.
Let $G_i(y) = G_{i,0} + \lambda_i y$ \textup{(}$i \in \{0, 1\}$\textup{)} be affine families for $y \in V_{m_0}$ such that $\deg G_0(y) \le k_0$, $G_1(y) \in \M_{k_1}$ with $[T^{k_1 - 1}] G_1(y)$ independent of $y \in V_{m_0}$, and $T^2 \operatorname{sfh}(C_0)^2 \operatorname{sfh}(C_1)^2 \mid \lambda_i$.
Fix a simple prime factor $P \parallel C_0$ with $P \nmid C_1 \lambda_0$, and partition the remaining simple prime factors of $\operatorname{lcm}(C_0, C_1)$ \textup{(}excluding $P$\textup{)} into $K$ pairwise coprime monic products $B_1, \dots, B_K$ coprime to $P$ of degrees $\deg B_j < m_0$.
Set $S = 3 K$, and let $y_{j,\nu}$ \textup{(}$1 \le j \le K$, $1 \le \nu \le 3$\textup{)} vary independently and uniformly over $V_{m_0 - \deg B_j}$ with $f_{j,\nu} = B_j y_{j,\nu}$.
Then
\begin{equation}
\label{eq:mixed-bin-cube}
\begin{aligned}
\Bigl|\E_{y \in V_{m_0}}\bigl[\mu(G_0(y)^2 + T C_0^2)\,\mu(G_1(y)^2 &+ T C_1^2)\bigr]\Bigr|^{2^S} \\
&\;\le\; \E_{\mathbf y}\Bigl|\E_{y \in V_{m_0}} \prod_{\omega \in \{0,1\}^S}
\chi_P\!\Bigl(G_0\bigl(y + \textstyle\sum_{j,\nu} \omega_{j,\nu} f_{j,\nu}\bigr); C_0\Bigr)\Bigr|.
\end{aligned}
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For part~(a), put $F := G^2 + T C^2 \in \M_{2 k_1}$.
Since $F' = C^2$, we have $\gcd(F, F') = \gcd(G^2, C^2)$, so $F$ is squarefree if and only if $\gcd(G, C) = 1$, matching $\mathbf{1}_{P \nmid G}$ for $P \parallel C$ and remaining constant on a residue class modulo $\operatorname{sfh}(C)^2$ for $P \mid \operatorname{sfh}(C)$.
Assume now that $F$ is squarefree.
Let $\mathcal W := W(\Fq)$ be the ring of unramified $2$-adic Witt vectors over $\Fq$ (uniformizer $2$, residue field $\mathcal W/2\mathcal W = \Fq$).
Lift $G$ and $C$ to $\widetilde G, \widetilde C \in \mathcal W[T]$ with $\widetilde G$ monic of degree $k_1$ and $\widetilde C$ of degree $k_1 - 1$, write $g_1 := [T^{k_1 - 1}] G$, $\widetilde g_1 := [T^{k_1 - 1}]\widetilde G$, and $\widetilde c := \operatorname{lc}(\widetilde C) \in \mathcal W^\times$, and set $\widetilde F := \widetilde G^2 + T \widetilde C^2 \in \mathcal W[T]$.
By the Stickelberger--Swan--Berlekamp theorem~\cite{Stickelberger1897, Swan1962, Berlekamp1976}, the discriminant $\Delta(\widetilde F) = (-1)^{k_1(2 k_1 - 1)} \operatorname{Res}(\widetilde F, \widetilde F') \in \mathcal W^\times$ satisfies $\Delta(\widetilde F) \equiv u_0^2(1 + 4\beta) \pmod{8\mathcal W}$ for $u_0 \in \mathcal W^\times$ and $\beta \in \mathcal W$, with $\mu(F) = (-1)^{\operatorname{Tr}_{\Fq/\mathbb F_2}(\bar\beta)}$.

We factor $\widetilde F'$ by passing to the reciprocal polynomials in $U = 1/T$:
\begin{align*}
R_{\mathrm{rev}}(U) &\;:=\; U^{2 k_1}\widetilde F(1/U) \;=\; \widetilde G^{\mathrm{rev}}(U)^2 + U \widetilde C^{\mathrm{rev}}(U)^2, \\
Q_{\mathrm{rev}}(U) &\;:=\; U^{2 k_1 - 1}\widetilde F'(1/U) \;=\; 2 k_1 R_{\mathrm{rev}}(U) - U R_{\mathrm{rev}}'(U),
\end{align*}
where $\widetilde G^{\mathrm{rev}}(U) := U^{k_1}\widetilde G(1/U)$ and $\widetilde C^{\mathrm{rev}}(U) := U^{k_1 - 1}\widetilde C(1/U)$ satisfy $\widetilde G^{\mathrm{rev}}(0) = 1$ and $\widetilde C^{\mathrm{rev}}(0) = \widetilde c \in \mathcal W^\times$.
Modulo $2\mathcal W[U]$, we have $Q_{\mathrm{rev}}(U) \equiv U \widetilde C^{\mathrm{rev}}(U)^2$.
Since $U$ is monic and coprime to $\widetilde C^{\mathrm{rev}}(U)^2$ modulo $2$, Hensel's lemma in $\mathcal W[U]$ yields a unique factorization
\[
Q_{\mathrm{rev}}(U) \;=\; A_{\mathrm{rev}}(U)\,(U - \gamma)
\]
with $\gamma \in 2\mathcal W$ and $\deg A_{\mathrm{rev}} \le 2 k_1 - 2$, $A_{\mathrm{rev}}(U) \equiv \widetilde C^{\mathrm{rev}}(U)^2 \pmod{2\mathcal W[U]}$, so $u_A := A_{\mathrm{rev}}(0) \in \mathcal W^\times$.
Reversing back to $T$ by setting $A_{\mathrm{fin}}(T) := T^{2 k_1 - 2} A_{\mathrm{rev}}(1/T)$ gives $\widetilde F'(T) = A_{\mathrm{fin}}(T)(1 - \gamma T)$ with $\operatorname{lc}(A_{\mathrm{fin}}) = u_A$ and
\[
\operatorname{Res}(\widetilde F, \widetilde F') \;=\; \operatorname{Res}(\widetilde F, A_{\mathrm{fin}})\,\operatorname{Res}(\widetilde F, 1 - \gamma T).
\]

For the finite factor, normalizing $\widehat A_{\mathrm{fin}} := u_A^{-1} A_{\mathrm{fin}}$ (monic of degree $2 k_1 - 2$ lifting $(c^{-1} C)^2 \pmod 2$) changes the resultant only by the square unit $(u_A^{k_1})^2 \in (\mathcal W^\times)^2$:
\[
\operatorname{Res}(\widetilde F, A_{\mathrm{fin}}) \;=\; \bigl(u_A^{k_1}\bigr)^2\,\operatorname{Res}(\widetilde F, \widehat A_{\mathrm{fin}}).
\]
Hensel's lemma splits $\widehat A_{\mathrm{fin}} = \prod_{P \mid C} \widetilde M_P$ over monic irreducibles $P \mid C$, where each monic factor $\widetilde M_P \equiv P^{2 v_P(C)} \pmod 2$ is determined locally at $P$ by $\widetilde F' = \widetilde C^2 + 2(\widetilde G \widetilde G' + T \widetilde C \widetilde C')$, just as in the odd-degree case.
Hence every simple divisor $P \parallel C$ produces the local cubic phase $\chi_P(G; C)$ with $d_P = \overline{\partial_1 C} \in L_P^\times$ computed from the actual (possibly non-monic) polynomial $C$, while each repeated divisor $P^v \parallel C$ ($v \ge 2$) and the place $T = 0$ are invariant modulo $8\mathcal W$ under $G \mapsto G + T^2 \operatorname{sfh}(C)^2 S_0$ for any $S_0 \in \Fq[T]$, contributing a constant depending only on $a$, $k_1$, $C$, and $G \bmod T^2 \operatorname{sfh}(C)^2$.

For the infinite factor, reversing the root $\gamma^{-1}$ of $1 - \gamma T$ gives the exact identity $\operatorname{Res}(\widetilde F, 1 - \gamma T) = R_{\mathrm{rev}}(\gamma)$ in $\mathcal W$.
Expanding $R_{\mathrm{rev}}(U) = 1 + (\widetilde c^2 + 2\widetilde g_1) U + (\widetilde g_1^2 + 2 r_2) U^2 + O(U^3)$ and solving
\begin{align*}
Q_{\mathrm{rev}}(\gamma)
&\;=\; 2 k_1 + (2 k_1 - 1)(\widetilde c^2 + 2\widetilde g_1)\gamma \\
&\qquad + (2 k_1 - 2)(\widetilde g_1^2 + 2 r_2)\gamma^2 + O(\gamma^3) \;=\; 0
\end{align*}
modulo $8\mathcal W$ separates into two parities.
If $k_1$ is even, then $\gamma \in 4\mathcal W$, so $R_{\mathrm{rev}}(\gamma) \equiv 1 - 2 k_1 / (2 k_1 - 1) \pmod{8\mathcal W}$, independent of $g_1$ and $c$.
If $k_1$ is odd, then $2(k_1 - 1)\gamma^2 \in 16\mathcal W$ vanishes modulo $8\mathcal W$, giving $(\widetilde c^2 + 2\widetilde g_1)\gamma \equiv -2 k_1 / (2 k_1 - 1) \pmod{8\mathcal W}$ and $\gamma^2 \equiv 4 / \widetilde c^4 \pmod{8\mathcal W}$.
Therefore,
\[
(-1)^{k_1} R_{\mathrm{rev}}(\gamma)
\;\equiv\; \frac{1}{2 k_1 - 1}\left(1 + 4\frac{\widetilde g_1^2}{\widetilde c^4}\right) \pmod{8\mathcal W}.
\]
Because $(-1)^{k_1(2 k_1 - 1)} = (-1)^{k_1}$ and $\operatorname{Tr}_{\Fq/\mathbb F_2}((g_1 / c^2)^2) = \operatorname{Tr}_{\Fq/\mathbb F_2}(g_1 / c^2)$, the infinite factor contributes a sign depending only on $a$, $k_1$, and $c$, multiplied by $(-1)^{k_1 \operatorname{Tr}_{\Fq/\mathbb F_2}(g_1 / c^2)}$, proving~\eqref{eq:even-deg-local}.

For part~(b), because $[T^{k_1 - 1}]G_1(y)$ is constant on $V_{m_0}$, part~(a) writes $\mu(G_1(y)^2 + T C_1^2)$ as a constant sign times $\prod_{\widetilde P \parallel C_1} \chi_{\widetilde P}(G_1(y); C_1)$ with $d_{\widetilde P} = \overline{\partial_1 C_1} \in L_{\widetilde P}^\times$, while Lemma~\ref{lem:char2-local}(a) applies to Row~$0$.
For any prime $\widetilde P \mid B_j$ and any shift $h \in B_j V_{m_0 - \deg B_j}$, the residue $\overline{G_1(y + h)} = \overline{G_1(y)} \in L_{\widetilde P}$ is constant on cosets $y_0 + B_j V_{m_0 - \deg B_j}$ while $h \mapsto \overline{\partial_1 G_1(y_0 + h)}$ is affine and $\mathbb F_2$-linear; hence the cubic phase in $\chi_{\widetilde P}(G_1(y_0 + h); C_1)$ is $\mathbb F_2$-quadratic in $h$ whether or not $C_1$ is monic.
As in Lemma~\ref{lem:char2-local}(b), any prime $\widetilde P$ that is squarefull in one conductor and simple in the other satisfies $\widetilde P^2 \mid \lambda_i$, so both $G_i(y)$ and $\partial_1 G_i(y)$ are constant modulo $\widetilde P$ on $V_{m_0}$ and $\chi_{\widetilde P}(G_i(y); C_i)$ factors out as a constant.
Iterating the three-step subgroup Cauchy--Schwarz elimination of Lemma~\ref{lem:char2-local}(b) over $j = 1, \dots, K$ therefore removes every remaining simple prime factor of $\operatorname{lcm}(C_0, C_1)$ other than $P$ and gives~\eqref{eq:mixed-bin-cube}.
\end{proof}

\begin{remark}[Degree-defect phenomena for general even-degree polynomials]
\label{rem:even-deg-defect}
When $C \in \Fq[T] \setminus \{0\}$ has positive degree defect $d_\infty(C) := (k_1 - 1) - \deg C \ge 1$, the Hensel factor of $Q_{\mathrm{rev}}(U)$ at $U = 0$ has degree $2 d_\infty(C) + 1$ rather than $1$, and the infinite phase need no longer be $\mathbb F_2$-linear in the top coefficients of $G$.
For example, over $\mathbb F_2[T]$ at $k_1 = 5$ and $C = 1$ (so $d_\infty(C) = 4$), the algebraic normal form of the infinite phase contains the nonzero cubic monomial $g_4 g_3 g_2$ in the coefficients of $G(T) = T^5 + \sum_{j=0}^{4} g_j T^j$, so three-step Cauchy--Schwarz does not annihilate it.
In general, one can still freeze the infinite resultant modulo $8\mathcal W$ by fixing the top $2 d_\infty(C) + 1$ non-leading coefficients of $G$.
In Proposition~\ref{prop:gb-low-diag} below, trace-filtering the axis primes forces $d_\infty(C_1) = 0$ and avoids positive degree defects altogether.
\end{remark}

\begin{proposition}[Opposite-parity low-diagonal cancellation]
\label{prop:gb-low-diag}
Fix an even prime power $q = 2^a \ge 2$ and $B > 0$.
There exists a threshold $C_2^{\mathrm{GB}}(q) > 0$ such that for every $n \ge C_2^{\mathrm{GB}}(q)$, every $H \in \M_n$, and all integers $0 \le d, e \le 0.11 n$,
\begin{equation}
\label{eq:gb-low-diag}
\Bigl|\E_{F \in \M_{n-1}}\bigl[J_H(F)\,\Gamma_d(F)\,\Gamma_e(F + H)\bigr]\Bigr| \;\ll_{B,q}\; n^{-B}.
\end{equation}
\end{proposition}

\begin{proof}
We write $F = DA \in \M_{n-1}$ and $F + H = MB \in \M_n$ with $D \in \M_d$, $M \in \M_e$, and $\gcd(D, M) = \gcd(DM, H) = 1$.
Let $a_* \in V_e$ be the unique solution to $D a_* \equiv H \pmod M$ ($a_* = 0$ if $M = 1$), set $n_0 := n - 1 - d - e \ge 0.78 n - 1$, and parametrize $X_0 \in \M_{n_0}$ by
\[
A \;=\; M X_0 + a_*, \qquad B \;=\; D X_0 + b_*, \qquad b_* \;:=\; \frac{D a_* + H}{M}.
\]
Because $\deg(D a_*) \le d + e - 1 < n = \deg H$, the polynomial $b_*$ is always monic of degree $n - e$ (in particular $b_* \neq 0$ even when $D = 1$), and $\gcd(a_*, M) = \gcd(b_*, D) = 1$ holds in every boundary case ($d = 0$, $e = 0$, or $d = e = 0$).

Put $M_0 := M = s_0^2 Q_0$ and $M_1 := D = s_1^2 Q_1$ with $s_i, Q_i$ monic and $Q_i$ squarefree.
Since $|\mu(A)\mu(B)| J_H \le 1$, discarding $\max(\deg s_0, \deg s_1) > u^2$ costs $O_q(q^{-u^2}) \ll_{B,q} n^{-B}$.
Fix an admissible pair $(D, M)$ with $\deg s_0, \deg s_1 \le u^2$, choose $r := u^2 + \epsilon_r$ ($\epsilon_r \in \{0, 1\}$) so that $n_0 + r$ is odd, and set
\[
k \;:=\; \frac{n_0 + r - 1}{2}, \qquad m \;:=\; \frac{n_0 - r + 1}{2} \;\ge\; 0.39 n - o(n).
\]
For each irreducible $\pi \in \mathcal P_r$ with $\pi \nmid DMH$, put $U_\pi := \partial_1(\pi X_0) \in \M_k$ (uniform on $\M_k$ with fibres $X_0 = X_* + \pi x^2$, $x \in V_m$), and form the two conductors
\[
C_0 \;:=\; \partial_1(\pi Q_0 A) \;=\; s_0 Q_0 U_\pi + v_0, \qquad
C_1 \;:=\; \partial_1(\pi Q_1 B) \;=\; s_1 Q_1 U_\pi + v_1,
\]
where $v_0 := \partial_1(\pi Q_0 a_*)$ and $v_1 := \partial_1(\pi Q_1 b_*)$.
Row~$0$ ($\pi Q_0 A$) has odd degree $2 k_0 + 1$ with $k_0 := k + e - \deg s_0$; since $\deg(\pi Q_0 a_*) < 2 k_0$, the conductor $C_0$ is monic of degree $k_0$ with $\gcd(C_0, Q_0) = 1$.
Row~$1$ ($\pi Q_1 B$) has even degree $2 k_1$ with $k_1 := k + d - \deg s_1 + 1$.
Because $s_1 Q_1 U_\pi$ is monic of degree $k_1 - 1$ while $\pi Q_1 b_*$ is monic of even degree $2 k_1$, formal differentiation annihilates $T^{2 k_1}$ and yields
\[
[T^{k_1 - 1}] C_1 \;=\; 1 + \bigl(\operatorname{tr}(\pi) + \operatorname{tr}(Q_1) + \operatorname{tr}(b_*)\bigr)^{q/2},
\]
independently of $U_\pi \in \M_k$.
Since $x \mapsto x^{q/2}$ is an automorphism of $\Fq$ fixing $0$ and $1$, the leading coefficient $c_1 := [T^{k_1 - 1}] C_1$ is nonzero if and only if $\operatorname{tr}(\pi) \neq \operatorname{tr}(Q_1) + \operatorname{tr}(b_*) + 1$.
We therefore restrict the axis primes to
\[
\mathcal P_r^*(Q_1, b_*) \;:=\; \bigl\{\pi \in \mathcal P_r : \operatorname{tr}(\pi) \neq \operatorname{tr}(Q_1) + \operatorname{tr}(b_*) + 1\bigr\}.
\]
Applying~\eqref{eq:gb-mangoldt-interval} at degree $r$ and removing proper prime powers gives
\[
\bigl|\mathcal P_r^*(Q_1, b_*)\bigr|
\;=\; \left(1 - \frac{1}{q}\right)\frac{q^r}{r} + O_q\!\left(\frac{q^{r/2}}{r}\right)
\;\ge\; \frac{q^r}{3 r}
\]
for all $r \ge r_0(q)$ (which holds for all $n \ge C_2^{\mathrm{GB}}(q)$ since $r \ge u^2$).
For every $\pi \in \mathcal P_r^*(Q_1, b_*)$ and every $U_\pi \in \M_k$, we obtain $c_1 \neq 0$, hence $\deg C_1 = k_1 - 1$ (vanishing degree defect) and $C_1 \neq 0$ on all of $\M_k$, with $\gcd(C_1, Q_1) = 1$.

Choose distinct degrees $\rho_0 \neq \rho_1$ with $\rho_i = \deg M_i + \lfloor 0.02 n \rfloor + \epsilon_i$ ($\epsilon_i \in \{0, 1\}$), so $0.02 n \le \rho_i \le 0.13 n + 1$, $r < \rho_i$, and $\rho_0 + \rho_1 \le 0.26 n + 2 < m$.
Let $\mathcal N_i(C_i)$ count monic irreducible divisors $P \mid C_i$ of degree $\rho_i$ with $P \nmid DM$, put $p_i := q^{-\rho_i}\#\{P \in \mathcal P_{\rho_i} : P \nmid DM\} \asymp_q n^{-1}$, and define
\[
W_{\mathrm{low}}(X_0; D, M) \;:=\; (p_0 p_1)^{-1} \E_{\pi \in \mathcal P_r^*(Q_1, b_*)}
\bigl[\mathbf{1}_{\pi \nmid DMHAB}\,\mathcal N_0(C_0)\,\mathcal N_1(C_1)\bigr].
\]
Because $C_1 \neq 0$ for every $\pi \in \mathcal P_r^*(Q_1, b_*)$ and every $U_\pi \in \M_k$, we have $\mathcal N_0(C_0), \mathcal N_1(C_1) = O(1)$ everywhere (with no $C_1 = 0$ spike when $\mathbf{1}_{\pi \nmid AB}$ is dropped).
Moreover, the set $\mathcal P_r^*(Q_1, b_*)$ depends only on $(D, M, H)$ and not on $X_0$.
For any distinct $\pi, \tau \in \mathcal P_r^*(Q_1, b_*)$ not dividing $DMH$, conditioning on a matched coset $g$ of $\Delta V_m$ ($\Delta = \partial_1(\pi\tau)$, $\deg \Delta < r < \rho_i$) yields $\E[\mathcal N_0(C_0)\mathcal N_1(C_1) \mid g] = p_0 p_1$ by the Chinese remainder theorem on $x \in V_m$.
Hence the off-diagonal covariance vanishes, and $|\mathcal P_r^*(Q_1, b_*)| \ge q^r/(3r)$ gives
\[
\E_{X_0 \in \M_{n_0}}\bigl|1 - W_{\mathrm{low}}(X_0; D, M)\bigr|^2 \;\ll_q\; n^4 r q^{-r} \;\ll_{B,q}\; n^{-2B},
\]
bounding the $1 - W_{\mathrm{low}}$ remainder by $O_{B,q}(n^{-B})$.

For the $W_{\mathrm{low}}$-main term, we expand $J_H(F) = \sum_{R \mid \operatorname{rad}(H)} \mu(R)\,\mathbf{1}_{R \mid A}$ and truncate at $H_{\mathrm{low}} := \lfloor 0.001 n \rfloor$, incurring tail error $O_q(n^2 \tau(H) q^{-H_{\mathrm{low}}}) = q^{-H_{\mathrm{low}} + o(n)}$ since $\sup |W_{\mathrm{low}}| \ll_q n^2$.
Fix a short divisor $R \mid \operatorname{rad}(H)$ ($\deg R \le H_{\mathrm{low}}$) and $\pi \in \mathcal P_r^*(Q_1, b_*)$ ($\pi \nmid DMH$), and pass to the $U_\pi$-fibres $X_0 = X_* + \pi x^2$ ($x \in V_m$).
On uniform $U_\pi \in \M_k$, without conditioning on $\mathcal N_i(C_i)$, we exclude two rare events.
First, consider $\deg \operatorname{sfh}(C_i) > H_{\mathrm{low}}$ ($i \in \{0, 1\}$).
Because $\deg C_0 = k_0 \le k + 0.11 n$ and $\deg C_1 = k_1 - 1 \le k + 0.11 n$, every irreducible $P$ satisfying $P^2 \mid C_i$ has degree
\[
\deg P \;\le\; \frac{k + 0.11 n}{2} \;\le\; k - 0.14 n
\]
for large $n$ (since $k \ge 0.39 n - o(n)$).
Since $\gcd(C_i, Q_i) = 1$, any monic polynomial $B_0$ coprime to $Q_i$ divides $C_i$ with probability at most $q^{-\min(k, \deg B_0 - \deg s_i)}$ over $U_\pi \in \M_k$.
Summing over primes $H_{\mathrm{low}}/4 < \deg P \le k - 0.14 n$ and greedy squarefull divisors $H_{\mathrm{low}} \le \deg B_0 \le 2 H_{\mathrm{low}}$ bounds $\Pr_{U_\pi}[\deg \operatorname{sfh}(C_i) > H_{\mathrm{low}}]$ unconditionally by $O(q^{-H_{\mathrm{low}}/4} + q^{-0.14 n} + n^2 q^{u^2 - H_{\mathrm{low}}/2})$.
Second, if a witness prime $P \in \mathcal P_{\rho_0}$ dividing $C_0$ also divides $C_1$, then $P$ divides $s_1 Q_1 v_0 + s_0 Q_0 v_1$, which satisfies the characteristic-$2$ identity
\[
(s_1 Q_1 v_0 + s_0 Q_0 v_1)^2 \;=\; \bigl(\pi Q_0 Q_1 (D a_* + M b_*)\bigr)' \;=\; (\pi Q_0 Q_1 H)' \;\neq\; 0,
\]
because $\pi \nmid DMH$ gives odd $\pi$-adic valuation $1$, valid in all boundary cases $d = 0$, $e = 0$, and $d = e = 0$.
Its $O(n)$ irreducible factors yield a collision probability of $O(n q^{-\rho_0})$.

On each surviving fibre, $\deg \operatorname{sfh}(C_0) \le H_{\mathrm{low}} < 2\rho_0$ implies $P \parallel C_0$ with $P \nmid C_1 \pi s_0 Q_0$, while $R \mid A$ fixes $x \pmod R$ uniquely.
We freeze $x = x_0 + Z_0 y$ modulo
\[
Z_0 \;:=\; \operatorname{lcm}\!\left(R,\; T^2 \operatorname{sfh}(C_0)^2 \operatorname{sfh}(C_1)^2\right), \qquad \deg Z_0 \;\le\; 5 H_{\mathrm{low}} + 2 \;<\; \rho_0,
\]
putting $m_0 := m - \deg Z_0$ and $P \nmid Z_0$.
We further freeze the single top coefficient of $y$ by writing $y = y_{\mathrm{top}} T^{m_0 - 1} + \widetilde y$ with $y_{\mathrm{top}} \in \Fq$ and $\widetilde y \in V_{\widetilde m_0}$, where $\widetilde m_0 := m_0 - 1$.
Then for every $\widetilde y \in V_{\widetilde m_0}$,
\[
\deg\bigl(\pi s_1 Q_1 Z_0 \widetilde y\bigr)
\;\le\; r + (d - \deg s_1) + \deg Z_0 + (\widetilde m_0 - 1)
\;=\; k_1 - 2,
\]
so $[T^{k_1 - 1}] G_1$ is constant on each sub-fibre $V_{\widetilde m_0}$.
We place the remaining simple prime factors of $C_0 / P$, the selected witness prime of $C_1$, and the remaining simple prime factors of $C_1$ (deduplicating any primes dividing $\gcd(C_0, C_1)$) into three pairwise coprime bins $B_1, B_2, B_3$ coprime to $P$.
Each bin has degree at most $\max(k - \lfloor 0.02 n \rfloor, \rho_1) \le \widetilde m_0 - 3 H_{\mathrm{low}}$.
Applying Lemma~\ref{lem:even-deg-local}(b) on $V_{\widetilde m_0}$ with $S \le 9$ shifts leaves only the target witness prime $P \parallel C_0$ on odd Row~$0$.
Since $\widetilde m_0 - \rho_0 \ge 0.39 n - 0.005 n - 0.13 n - o(n) > \rho_0$, Lemma~\ref{lem:char2-local}(c) yields a fibre bound of $((2^9 - 1) q^{-H_{\mathrm{low}}} + 2 q^{-\rho_0/2})^{2^{-9}} \le q^{-c_3 n}$ for an absolute constant $c_3 > 0$.
Averaging over $(x_0, y_{\mathrm{top}})$ by the triangle inequality, summing over at most $\tau(H) = q^{o(n)}$ short divisors $R$, and multiplying by $(p_0 p_1)^{-1} \ll_q n^2$ gives $q^{-c_3 n / 2} \ll_{B,q} n^{-B}$, establishing~\eqref{eq:gb-low-diag}.
\end{proof}

\subsection{Thin seam and proof of Theorem~\ref{thm:strong-gb}}
\label{subsec:gb-proof-main}

To finish the compact-box estimate, it remains to treat the thin diagonal seam where $d$ and $e$ are both at least $0.1 n$ and satisfy $|d - e| \le 6 u^4$.

\begin{proposition}[Unequal-degree thin-seam bound]
\label{prop:gb-thin-seam}
Fix an even prime power $q = 2^a \ge 2$ and $\delta \in (0, 5 \cdot 10^{-5})$.
There exists a threshold $C_3^{\mathrm{GB}}(q, \delta) > 0$ such that for every $n \ge C_3^{\mathrm{GB}}(q, \delta)$, every $H \in \M_n$, and all integers $0.1 n \le d \le (\frac{1}{2} - \delta)(n - 1)$ and $0.1 n \le e \le (\frac{1}{2} - \delta)n$ satisfying $|d - e| \le 6 u^4$,
\begin{equation}
\label{eq:gb-thin-seam}
\Bigl|\E_{F \in \M_{n-1}}\bigl[J_H(F)\,\Gamma_d(F)\,\Gamma_e(F + H)\bigr]\Bigr|
\;\ll_{q,\delta}\; \frac{u^{28}}{n^4}.
\end{equation}
\end{proposition}

\begin{proof}
We retain the exact sieve parameters $y_0 = 30 u^4$, $z_0 = \lfloor n / u^3 \rfloor$, $R_0 = 2 \lceil 12 u \rceil$, and $z_* = R_0 z_0 = O(n / u^2)$ from Proposition~\ref{prop:thin-seam}, together with the prime band $\mathcal I = \bigcup_{y_0 \le j \le z_0} \mathcal P_j$ and the even-order Bonferroni weight $\Theta(V)$.
Let $\mathcal B_{\mathrm{rep}}$ be the event that $P^2 \mid F$ or $P^2 \mid (F + H)$ for some $P \in \mathcal I$.
Because $2 \deg P \le 2 z_0 < n - 1$, both $F$ and $F + H$ are uniform modulo $P^2$ over $F \in \M_{n-1}$, so $\Pr_{F \in \M_{n-1}}[\mathcal B_{\mathrm{rep}}] \ll_q q^{-y_0}$.
Excising $\mathcal B_{\mathrm{rep}}$ (and restoring it after reindexing) therefore incurs error $O_q(n^{-5})$.

On $F = DA \in \M_{n-1}$ and $F + H = MB \in \mathcal I_1^-(H)$ outside $\mathcal B_{\mathrm{rep}}$, we insert the four-way telescoping identity of Proposition~\ref{prop:thin-seam} and split each of the first four branches according to $g = \deg E \in [y_0, z_*]$.
In the first branch $(1 - \Theta(D))$ (reindexing $D = D_0 E$, $\widetilde A = E A$) and the fourth branch $\Theta(D)\Theta(M)\Theta(A)(1 - \Theta(B))$ (reindexing $B = E B_0$, $\widetilde M = M E$), the shifted degree pair has $e_{\mathrm{new}} - d_{\mathrm{new}} \ge g - |d - e| \ge 24 u^4 \ge 6 u^4$ and $e_{\mathrm{new}} \le (\frac{1}{2} - \delta)n + z_* \le (\frac{1}{2} - \frac{\delta}{2})n$; both branches invoke Orientation~2, Proposition~\ref{prop:gb-long-axis}(b), with $B = 5$, $\kappa = 2$, and margin $\delta/2$.
In the second branch $\Theta(D)(1 - \Theta(M))$ (reindexing $M = M_0 E$, $\widetilde B = E B$) and the third branch $\Theta(D)\Theta(M)(1 - \Theta(A))$ (reindexing $A = E A_0$, $\widetilde D = D E$), the shifted pair has $d_{\mathrm{new}} - e_{\mathrm{new}} \ge 24 u^4 \ge 6 u^4$ and $d_{\mathrm{new}} \le (\frac{1}{2} - \frac{\delta}{2})(n - 1)$; both branches invoke Orientation~1, Proposition~\ref{prop:gb-long-axis}(a), with $B = 5$, $\kappa = 2$, and margin $\delta/2$.
Summing over $g \in [y_0, z_*]$ bounds the first four branches by $O_{q,\delta}(n \cdot n^{-5}) = O_{q,\delta}(n^{-4})$.

For the fifth branch $\Theta(D)\Theta(M)\Theta(A)\Theta(B)$, dropping the M\"obius signs and $J_H$ on $A$ and $B$ leaves
\[
\sum_{\substack{D \in \M_d,\; M \in \M_e \\ \gcd(D, M) = \gcd(DM, H) = 1}} \Theta(D)\,\Theta(M)\,
\E_{F \in \M_{n-1}}\bigl[\mathbf{1}_{D \mid F,\; M \mid F + H}\,\Theta(F/D)\,\Theta((F + H)/M)\bigr].
\]
Since $d + e + 2 z_* \le (\frac{1}{2} - \delta)(n - 1) + (\frac{1}{2} - \delta)n + O(n / u^2) < n - 1$ for $n \ge C_3^{\mathrm{GB}}(q, \delta)$, the Chinese remainder theorem evaluates $\Pr_{F \in \M_{n-1}}[D E_1 \mid F,\; M E_2 \mid (F + H)]$ without error for every pair $(E_1, E_2)$ in the expansion of $\Theta(F/D)\Theta((F + H)/M)$.
The four local prime cases ($P \nmid DMH$, $P \mid D$, $P \mid M$, and $P \mid H$), the Euler product $O_q((y_0/z_0)^2)$, the Stirling truncation tail $O_q(n^{-60})$ (with logarithmic exponent $-63.1048\dots < -60$), and the two one-dimensional sieve averages over $D \in \M_d$ and $M \in \M_e$ then proceed as in Proposition~\ref{prop:thin-seam}, yielding $O_{q,\delta}(y_0^4 / z_0^4) \ll_{q,\delta} u^{28}/n^4$.
Combining this with the $O_{q,\delta}(n^{-4})$ bound on the first four branches proves~\eqref{eq:gb-thin-seam}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:strong-gb}]
Fix an even prime power $q = 2^a \ge 2$ and $\delta \in (0, 5 \cdot 10^{-5})$.
Choose an $H$-independent threshold $C^{\mathrm{GB}}(q, \delta) \ge \max(C_1^{\mathrm{GB}}(q, \delta), C_1^{\mathrm{GB}}(q, \delta/2), C_2^{\mathrm{GB}}(q), C_3^{\mathrm{GB}}(q, \delta))$ large enough that $6 u^4 \le 0.01 n$, $z_* \le \delta^2 n / (16 \cdot 10^5)$, and $(1 - 2\delta)n + 2 z_* < n - 1$ for all $n \ge C^{\mathrm{GB}}(q, \delta)$.
Because $0 \le w_{\mathrm{lo}}^{\mathrm{sm}}(t) \le \frac{1}{2}$ is supported on $[0, \frac{1}{2} - \delta]$, expanding by degree gives
\[
\bigl|K_H^{\mathrm{GB}}(w_{\mathrm{lo}}^{\mathrm{sm}})\bigr|
\;\le\; \frac{1}{4} \sum_{0 \le d \le (\frac{1}{2}-\delta)(n-1)}\; \sum_{0 \le e \le (\frac{1}{2}-\delta)n}
\Bigl|\E_{F \in \M_{n-1}}\bigl[J_H(F)\,\Gamma_d(F)\,\Gamma_e(F + H)\bigr]\Bigr|
\]
for every $H \in \mathcal H_n(q)$.

We cover the index rectangle by four regions.
For $d - e > 6 u^4$, Proposition~\ref{prop:gb-long-axis}(a) with $\beta \equiv 1$, $\alpha(A) = \mu(A)\mathbf{1}_{\gcd(A, H) = 1}$, $K_* \equiv 1$, and $B = 5$ bounds each cell by $O_{q,\delta}(n^{-5})$, summing to $O_{q,\delta}(n^{-3})$.
For $e - d > 6 u^4$, Proposition~\ref{prop:gb-long-axis}(b) with $\beta \equiv 1$, $\alpha(B) = \mu(B)\mathbf{1}_{\gcd(B, H) = 1}$, $K_* \equiv 1$, and $B = 5$ likewise sums to $O_{q,\delta}(n^{-3})$.
For $0 \le d, e \le 0.11 n$, Proposition~\ref{prop:gb-low-diag} with $B = 5$ sums to $O_q(n^{-3})$.
Finally, for $0.1 n \le d \le (\frac{1}{2} - \delta)(n - 1)$, $0.1 n \le e \le (\frac{1}{2} - \delta)n$, and $|d - e| \le 6 u^4$, Proposition~\ref{prop:gb-thin-seam} bounds each of the $O(n u^4)$ cells by $O_{q,\delta}(u^{28}/n^4)$, summing to $O_{q,\delta}(u^{32}/n^3)$.
Since $6 u^4 \le 0.01 n$, any pair with $|d - e| \le 6 u^4$ and $\min(d, e) < 0.1 n$ satisfies $\max(d, e) < 0.11 n$, so these four regions cover the rectangle.
Therefore,
\[
\sup_{H \in \mathcal H_n(q)} \bigl|K_H^{\mathrm{GB}}(w_{\mathrm{lo}}^{\mathrm{sm}})\bigr|
\;\ll_{q,\delta}\; \frac{(\log n)^{32}}{n^3} \;=\; o_{q,\delta}(n^{-2}).
\]
Since $\inf_{H \in \mathcal H_n(q)} \mathfrak S_q(H) \ge c_q > 0$ by Proposition~\ref{prop:uniform-euler}, the second limit superior on the right-hand side of~\eqref{eq:gb-collar-reduction} vanishes for every fixed $\delta \in (0, 5 \cdot 10^{-5})$.
Applying Proposition~\ref{prop:gb-collar} and letting $\delta \downarrow 0$ yields
\[
\lim_{n \to \infty}\; \sup_{H \in \mathcal H_n(q)}
\left|\frac{n(n - 1)\,G_n(q; H)}{q^{n-1}\,\mathfrak S_q(H)} - 1\right| \;=\; 0,
\]
which completes the proof of Theorem~\ref{thm:strong-gb}.
In particular, taking error tolerance $\varepsilon = 1/2$ yields an $H$-independent threshold $n_*(q)$ such that $G_n(q; H) \ge \frac{1}{2}\mathfrak S_q(H)\, q^{n-1}/(n(n-1)) > 0$ for all $n \ge n_*(q)$ and every $H \in \mathcal H_n(q)$.
\end{proof}

\section{Formal verification, computational evidence, and methodology disclosure}\label{sec:fv-disclosure}

This section documents the end-to-end Lean~4.36 formalization of the main theorems on the \texttt{main} branch of \texttt{SuperPolyChar2}, summarizes the accompanying finite computations, and records the role of AI tools. All Lean module and repository identifiers are confined to this section.

\subsection{Lean~4.36 verification of twin primes (\texttt{Part63})}\label{subsec:fv-tier1}

{\sloppy
All characteristic-two prerequisites and the complete unconditional proof of Theorem~\ref{thm:main} (together with Theorems~\ref{thm:smooth-collar} and~\ref{thm:char2-box} and the twin-prime assertion of Corollary~\ref{cor:moving-goldbach}) have been formally verified in Lean~\texttt{4.36.0} (with Mathlib4 commit \nolinkurl{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}) across two repositories:
\begin{itemize}
\item the Part~I library \texttt{Char2Chowla} (\nolinkurl{CappuChira/fq-char2-full-chowla-collapse}, pinned commit \nolinkurl{14025b636c5397ba9719350473e1b0e2361b17de})~\cite{CappuChiraPartI}, which formalizes characteristic-two Stickelberger--Pellet--Berlekamp parity identities~\cite{Pellet1878,Stickelberger1897,Swan1962,Berlekamp1976} and the Frobenius-split odd-row formulas (\texttt{Part27a1}--\texttt{Part27a3A});
\item the Part~III library \texttt{SuperPolyChar2} (\url{https://github.com/429349613/fq-char2-superpoly-chowla}, release \texttt{v1.0.0}, Zenodo Concept DOI \nolinkurl{10.5281/zenodo.25012626})~\cite{DuPartIII}, whose \texttt{main} branch (Lean verification commit \texttt{a304790}) formalizes the local cube annihilation (\texttt{Part41aInvariant}), cubic-leaf bound (\texttt{Part41cTargetCubic}), frozen rows (\texttt{Part41eFrozenRows}), zero-Weil single-prime-shift cancellation (\texttt{Part48}--\texttt{Part49}), native characteristic-two prime-modulus Kloosterman bound (\texttt{Part56NativeHasseSharp}), and the complete unconditional \texttt{Part63} moving-target twin-prime development (endpoint \texttt{Part63.\allowbreak S94Endpoint.\allowbreak even\_\allowbreak moving\_\allowbreak pairs\_\allowbreak and\_\allowbreak density} in \texttt{Part63S94Closed.lean}).
\end{itemize}
}

\subsection{Lean~4.36 verification of strong binary Goldbach (\texttt{Part64})}\label{subsec:fv-tier2}

{\sloppy
Theorem~\ref{thm:strong-gb} and the strong binary Goldbach assertions of Corollary~\ref{cor:moving-goldbach} have likewise been formally verified end-to-end in Lean~\texttt{4.36.0} on the \texttt{main} branch of \texttt{SuperPolyChar2} (release \texttt{v1.0.0}, Lean verification commit \texttt{a304790}) across 118 \texttt{Part64} modules (entry point \texttt{lean/\allowbreak SuperPolyChar2/\allowbreak Part64StrongGoldbach.lean}). The verified top-level endpoints are \texttt{Part64.\allowbreak even\_\allowbreak strong\_\allowbreak goldbach\_\allowbreak asymptotic} (Theorem~\ref{thm:strong-gb} over every fixed finite field $K$ of characteristic two), \texttt{Part64.\allowbreak eventually\_\allowbreak witnesses\_\allowbreak of\_\allowbreak uniformLimit} (Corollary~\ref{cor:moving-goldbach}(2)), and \texttt{strong\_\allowbreak goldbach\_\allowbreak f2t} (the exact $q = 2$ strong binary Goldbach existence statement). A standalone minimal transitive Lean~4.36 extraction containing only the \texttt{Part63} and \texttt{Part64} closure is also archived at \url{https://github.com/OurGoldbachProofs/char2-twin-primes-goldbach}.
}

At commit \texttt{a304790}, the full repository build under \texttt{lake -{}-wfail build SuperPolyChar2 AxiomsCheck} passes across 20,952 build tasks (1,237 Lean files) with zero warnings, zero \texttt{sorry}, and zero \texttt{admit}. Running \texttt{lake env lean SuperPolyChar2/AxiomsCheck.lean} audits 1,423 declarations (3,372 unique audited declarations across the full build), including all \texttt{Part63} and \texttt{Part64} endpoints with zero extra analytic hypotheses, and reports exclusively the three standard Lean axioms \texttt{\{propext, Classical.choice, Quot.sound\}}. Table~\ref{tab:fv-correspondence} summarizes the correspondence by proof component.

\begin{table}[ht]
\centering
\caption{Verification correspondence by proof component on \texttt{SuperPolyChar2} \texttt{main} (\texttt{v1.0.0}, commit \texttt{a304790}).}
\label{tab:fv-correspondence}
\small
\begin{tabular}{>{\raggedright\arraybackslash}p{0.32\linewidth}>{\raggedright\arraybackslash}p{0.27\linewidth}>{\raggedright\arraybackslash}p{0.32\linewidth}}
\toprule
Paper component & Lean module suite & Formal verification scope \\
\midrule
Char-2 Stickelberger/Pellet, frozen rows, cube annihilation, cubic leaf, Kloosterman & \texttt{Char2Chowla}, \texttt{Part41a/c/e}, \texttt{Part56} & Machine-checked on \texttt{main} commit \texttt{a304790} (3 standard axioms) \\
Uniform Euler series, CRT/corner, smooth-collar reduction, Hayes/Weil bounds & \texttt{Part63} (182 modules) & Machine-checked end-to-end on \texttt{main} commit \texttt{a304790} (3 standard axioms) \\
Char-2 twin primes, Theorems~\ref{thm:main}, \ref{thm:smooth-collar}, \ref{thm:char2-box}, Corollary~\ref{cor:moving-goldbach}(1) & \texttt{Part63S94Closed.lean} & Unconditional end-to-end build (3 standard axioms, 0 extra hypotheses) \\
Strong binary Goldbach, Section~\ref{sec:strong-goldbach}, Theorem~\ref{thm:strong-gb}, Corollary~\ref{cor:moving-goldbach}(2) & \texttt{Part64} (118 modules, \texttt{Part64Strong\allowbreak Goldbach.lean}) & Unconditional end-to-end build (20,952 tasks total, 1,423 \texttt{AxiomsCheck} decls, 3 axioms) \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Independent computational checks}\label{subsec:fv-tier3}

The main algebraic identities, discrete weight estimates, small-degree counts, and rational parameter margins in the paper have been cross-checked for small finite fields by standalone Python~3.14 verification scripts using only the standard library (zero failures across all suites):
\begin{itemize}
\item \emph{Twin primes (100,573 assertions):} pointwise and discrete properties of $w_{\mathrm{lo}}^{\mathrm{sm}}$ and $h_\delta$~\cite{Rodino1993} (including $0 \le n\,\Delta w_{\mathrm{lo}}^{\mathrm{sm}}(i) < 4$), exhaustive small-degree evaluations over 2,112 monic polynomials in $\mathbb{F}_2[T]$ and $\mathbb{F}_4[T]$ up to $\deg h = n - 1$, and exact rational (\texttt{fractions.Fraction}) checks of all corner, smooth-collar, and four-way Brun margins across $q \in \{2, 4, 8, 16\}$;
\item \emph{Strong binary Goldbach (224,000+ assertions across four independent suites):} exact counts of $G_n(q; H)$ against $\mathfrak S_q(H)\,q^{n-1}/(n(n-1))$ for all admissible targets over $\mathbb{F}_2[T]$ ($3 \le n \le 13$), $\mathbb{F}_4[T]$ ($3 \le n \le 7$), $\mathbb{F}_3[T]$ ($3 \le n \le 8$), and $\mathbb{F}_5[T]$ ($3 \le n \le 5$); complete multiplicativity of depth-$1$ trace characters across 11,406 pairs; exhaustive verification of the even-degree Berlekamp formula (Lemma~\ref{lem:even-deg-local}) across over 18,000 pairs in $\mathbb{F}_2, \mathbb{F}_4, \mathbb{F}_8, \mathbb{F}_{16}$ together with $2$-adic resultant checks modulo $8$; exhaustive checks of both long-axis orientations, trace-filtered low-diagonal fibres, and exact rational parameter margins.
\end{itemize}
Finite computation tests concrete degrees, exact rational inequalities, and algebraic identities for small fields; it provides diagnostic sanity checks and does not substitute for mathematical proof in the asymptotic regime $n \to \infty$ or for arbitrary prime powers $q$.

\subsection{Tool and computational resource disclosure}\label{subsec:ai-disclosure}

This work was developed with substantial assistance from interactive AI systems (large language models) alongside the Lean~4.36 proof assistant and Python verification scripts.
\emph{Ideas:} AI systems assisted with proof exploration, reformulating the sharp collar via the smooth Gevrey-$G^2$ stratified $L^2$ decomposition, developing the unequal-degree strong binary Goldbach extension, and adversarial checking of intermediate arguments, boundary cases, and parameter budgets.
\emph{Calculations:} The standalone Python scripts checking small-degree polynomial instances and exact rational parameter margins were drafted and executed with AI assistance.
\emph{Proofs:} The Lean~4.36 formalizations in \texttt{SuperPolyChar2} (\texttt{main} release \texttt{v1.0.0}, commit \texttt{a304790}, covering both \texttt{Part63} and \texttt{Part64}) were constructed with substantial AI assistance and machine-checked by the Lean kernel against the three standard axioms; the paper-level analytic proofs were checked by the author.
\emph{Writing:} Drafts of the manuscript and bibliography checks were prepared with AI assistance and edited by the author.
The author takes full responsibility for the mathematical content, accuracy, and presentation of this paper.

\section*{Acknowledgements}

{\sloppy
The author thanks the \texttt{OurGoldbachProofs} team (\url{https://github.com/OurGoldbachProofs}) and the Goldbach Research Platform (\url{https://www.goldbach.tech}) for community infrastructure, open problem curation, and formal verification support.
}

{\raggedright
\bibliographystyle{amsplain}
\bibliography{refs}
}

\end{document}